\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\definecolor{linkblue}{RGB}{0,0,114}
\usepackage[colorlinks=true,allcolors=linkblue,bookmarksdepth=2]{hyperref}
\hypersetup{pdfauthor={Yexu Xing},
 pdftitle={Motivic Donaldson--Thomas series and topological recursion for symmetric quivers}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\dd}{\mathrm d}
\newcommand{\Res}{\operatorname*{Res}}
\newcommand{\CC}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\cS}{\mathcal S}
\newcommand{\cW}{\mathfrak W}
\newcommand{\cD}{\mathcal D}
\newcommand{\cA}{\mathcal A}
\newcommand{\wt}{\boldsymbol\alpha}
\newcommand{\zz}{\boldsymbol z}
\newcommand{\h}{\hbar}
\newcommand{\Om}{\omega}
\newcommand{\xx}{\mathsf{x}}
\newcommand{\zext}{z_0}
\newcommand{\shift}{\mathsf T}
\newcommand{\cand}{\widehat{\omega}}

\title{Motivic Donaldson--Thomas series and\\
topological recursion for symmetric quivers}
\author{Yexu Xing}
\date{}
\begin{document}
\makeatletter
{\centering{\LARGE\@title\par}\medskip{\large\@author\par}}
\makeatother
\smallskip
\begin{abstract}
For a quiver with $m$ vertices and $f$ arrows per ordered pair, we prove that the wave function of topological recursion recovers the motivic Donaldson--Thomas series to all orders, for all positive integers $m$ and $f$. When $r\ge2$ simple zeros of the second coordinate coalesce, the recursion uses a local root of the projection to select $r$ of the $fr$ sheets at the resulting pole. We determine the change of integration endpoint and extend the construction to rational second coordinates, including the residue at infinity at resonance. For a general symmetric quiver we construct connected multipoint functions by cutting and joining colored cyclic words. A quartic identity in the vertex weights characterizes when generalized topological recursion on a sphere recovers these functions at generic weights. We also obtain residue formulas on the Nahm discriminant, sharp pole bounds and meromorphic continuation of the stable functions on a logarithmic cover for every symmetric quiver. Adding two loops at each vertex of the uniform two-vertex quiver produces a pole at an unramified point of the equal-weight branch. For every integer $\chi>0$, the coefficient of $\hbar^\chi$ in the logarithm of the wave has pole order $2\chi$ there, with leading coefficient invariant under independent formal shifts.
\end{abstract}
\medskip

\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}
\setlength{\abovedisplayshortskip}{2pt plus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 2pt}

\section{Introduction and main results}\label{sec:main}

The uniform quiver on $m\ge1$ vertices has $f\ge1$ arrows from each vertex to each vertex, including itself. Larragu\'ivel, Noshchenko, Panfil and Su\l kowski~\cite[Section 5.3]{LNPS} proposed a formula for its motivic Donaldson--Thomas (DT) series in terms of the wave function of a spectral curve. Theorem~\ref{thm:main} recovers this series to all orders from the wave function normalized at zero. For $mf>1$ it also gives the exact shift produced by moving the lower endpoint of integration from zero to infinity.

In this range, the Schur expansion for generic distinct vertex weights satisfies the recursion of~\cite[Theorem 5.5]{BDKS} and~\cite[Corollary 6.10]{Sym}. As the weights coalesce, critical points can merge with a pole of the projection. We identify the contributing sheets by constructing local covers of fixed degree and applying the limit theorem of~\cite[Theorem 5.9]{BBC}. At a repeated factor the degree of the local cover equals the multiplicity of the factor, even when the pole has higher order. We compute the endpoint shift using rational primitives. For a single vertex with a single loop, the genus-one primitive diverges at infinity.

A wave identifies all the marked points. This operation loses information already in the two-point function. The prediction of~\cite[Section 1]{LNPS} and the comparison for strip geometries in~\cite[Section 3.1]{BH} concern specialized waves. For an arbitrary symmetric quiver we first specify the functions of independent points by a cut-and-join operation on colored cyclic words. A single sphere yields all these functions at generic weights precisely when a quartic polynomial in the weights vanishes identically. This condition forces an ordering of the vertices. This order gives a sequence of elementary coordinate changes, and regularity before and after exchanging the coordinates gives recursion on the final sphere. The proof uses the dualities of~\cite{Log,Sym} and the local characterization in~\cite{GTR}. For arbitrary symmetric matrices we retain the independent vertex variables and take residues on the critical divisor of their projection.

Consider a uniform quiver on two vertices with two extra loops at each vertex and equal weights. The full projection then has a transverse critical direction at an ordinary point of the normalized scalar branch. Theorem~\ref{thm:shiftpole} detects this direction in the wave itself. Its proof counts connected pairings and shows that independent shifts leave the leading poles unchanged.

Sections~\ref{sec:wordproof}--\ref{sec:global} treat the word construction and sphere criterion. Sections~\ref{sec:bridge} and~\ref{sec:rat} prove the uniform and rational results together. Sections~\ref{sec:general} and~\ref{sec:local} give the general recursion and pole estimates. Appendices~\ref{sec:matrix} and~\ref{sec:tests} contain the matrix proofs and computational checks. Numbering in cited works refers to the listed preprint versions unless a journal page is specified.

\paragraph{Conventions.}
For an integer $k\ge0$ set $[k]=\{1,\ldots,k\}$, with $[0]=\varnothing$. A symmetric quiver on $[m]$ has adjacency matrix $C=C^{\mathsf T}\in\ZZ_{\ge0}^{m\times m}$, where $C_{ij}$ counts arrows from $i$ to $j$ and $C_{ii}$ counts loops. Vertex indices range over $[m]$. Vectors are columns, $\boldsymbol1=(1,\ldots,1)^{\mathsf T}$, and $\mathbf1_E$ is one or zero according as $E$ holds or fails. For $\boldsymbol d\in\ZZ_{\ge0}^m$ and commuting $\boldsymbol\xi=(\xi_i)_{i=1}^m$ write
\[
 |\boldsymbol d|=\sum_{i=1}^m d_i,\qquad
 \boldsymbol\xi^{\boldsymbol d}=\prod_{i=1}^m \xi_i^{d_i},\qquad
 (q;q)_k=\prod_{j=1}^k(1-q^j),\qquad q^c=e^{c\h}\quad(c\in\CC).
\]
Here $\h$ is formal. Empty products equal one. We use the same multi-index convention in every dimension and write $[s^j]F$ for the coefficient of $s^j$ in $F$. Vertex series belong to $\CC((\h))[[\xi_1,\ldots,\xi_m]]$, completed in total vertex degree. In the normalization of~\cite[(2.1)]{LNPS} the motivic DT series is
\begin{equation}\label{eq:dtall}
 P_C(\boldsymbol\xi)=\sum_{\boldsymbol d\ge0}
 \frac{(-q^{1/2})^{\boldsymbol d^{\mathsf T}C\boldsymbol d}\boldsymbol\xi^{\boldsymbol d}}
 {\prod_i(q;q)_{d_i}} .
\end{equation}

For integers $g\ge0$ and $n\ge1$ set $\chi=\chi(g,n)=2g-2+n$. A type is \emph{stable} if $\chi>0$. The remaining types $(0,1)$ and $(0,2)$ are the disk and annulus. A form in $n$ points is a one-form in each variable. Products in distinct variables are tensor products, and $\dd_i$ differentiates only variable $i$. For a local coordinate $t$ put
\begin{equation}\label{eq:stdkernel}
 K_t(t_1,t_2)=\frac{\dd t_1\,\dd t_2}{(t_1-t_2)^2}.
\end{equation}
This is the standard bidifferential on $\PP^1$ for any affine sphere coordinate $t$. For a nonzero meromorphic function or one-form, $\operatorname{ord}_b$ is the least exponent in its Laurent expansion in a local coordinate $s$ vanishing at $b$, with $\dd s$ factored out for a one-form. For the zero function or form we put $\operatorname{ord}_b=+\infty$. For a one-form $\sum_j c_j s^j\dd s$ the residue is $c_{-1}$ and the principal part consists of the terms with $j<0$. We use $x=\log X$ and $p=\log Z$ for the logarithms of the spectral coordinates. The scalar DT variable is $\xx$.

\subsection{Uniform quivers and the local sheet rule}\label{sec:uniformstatements}
Let $f\ge1$ be integral, $C_{ij}=f$ and $\wt=(\alpha_1,\dots,\alpha_m)\in\CC^m$. Set
\begin{equation}\label{eq:dt}
 P_{\wt}(\xx)=P_C\big((\alpha_i\xx)_{i=1}^m\big),\qquad X=(-1)^f\xx,\qquad
 M=\#\{i:\alpha_i\ne0\},\qquad N=Mf .
\end{equation}
The exponent in~\eqref{eq:dtall} is $f|\boldsymbol d|^2$. A zero weight forces $d_i=0$ at that vertex. The diagonal case has $\wt=\boldsymbol1$~\cite[(3.61)--(3.68)]{LNPS}.

\paragraph{The local projection.}
On the sphere with affine coordinate $z$ use primes for $z$-derivatives. Set
\begin{equation}\label{eq:curve}
 R(z)=\prod_i(1-\alpha_i z)\,,\qquad Q(z)=R(z)-fzR'(z)\,,\qquad
 X(z)=\frac{z}{R(z)^f}\,,\qquad Z=R(z)\,.
\end{equation}
Then $Z=R(XZ^f)$. Since $X'(0)=1$, there is a unique inverse germ $z=z(X)$ with $z(0)=0$. We always expand at this branch and take $p(0)=0$. At zero we need only the differential of $x$, namely
\begin{equation}\label{eq:du}
 \dd x=\frac{Q(z)}{zR(z)}\,\dd z\,.
\end{equation}

Suppose first that~$N>1$. Then~$Q$ has degree~$M$ and~$Q(0)=1$. Let~$\cA$ be the set of its distinct roots. For each~$b\in\cA$ choose a branch of~$\log z$ near~$b$, write~$z^{-1/f}=\exp(-(\log z)/f)$ and define the local projection~$L$ and one-form~$\eta$ by
\begin{equation}\label{eq:data}
 L=Rz^{-1/f}\,,\qquad \eta=-\log z\,\frac{\dd L}{L}\,,\qquad
 L'=-\frac{z^{-1/f}}{fz}Q\,,\qquad r_b=1+\operatorname{ord}_b Q\,.
\end{equation}
The local degree of a nonconstant holomorphic map $h$ at $b$ is $\operatorname{ord}_b(h-h(b))$. The derivative formula gives local degree~$r_b$ for~$L$. On changing the logarithm, $L$ is rescaled by a constant and~$\eta$ changes by a pullback from the base, leaving differences on a common fiber unchanged.

If~$R(b)\ne0$, then~$\dd x$ has a zero of order~$r_b-1$ and~$p'(b)=1/(fb)$. Locally~$X=L^{-f}$ and~$p\,\dd x=\eta-f\log L\,\dd L/L$ for compatible logarithms. Thus one can equally use the projection~$x$ and the form~$p\,\dd x$ at this point. If~$R(b)=0$, a zero of multiplicity~$r$ in~$R$ gives multiplicity~$r-1$ in~$Q$, so~$r=r_b\ge2$. The pole of~$X$ has order~$fr_b$. We use the $r_b$ sheets with common $L$ among these $fr_b$ sheets. This prescription only involves meromorphic germs. Section~\ref{sec:collision} derives it by varying the coefficients of~$R$. At~$z=\infty$ the form~$\dd x$ has a simple pole and there is no recursion term.

In the diagonal case~$Q=(1-z)^{m-1}(1+(mf-1)z)$. For~$mf>1$ one has a simple critical point at~$1/(1-mf)$ and, if~$m>1$, a degree~$m$ local projection at~$1$. The variable in~\cite[(5.45)]{LNPS} is~$t=1-z$. For~$mf>1$ and distinct positive weights approaching~$\boldsymbol 1$, exactly~$m-1$ roots of~$Q$ approach~$1$ by this factorization and continuity of roots. For~$m>1$ the corresponding zeros of~$\dd x$ disappear into a pole. This is why a recursion using just the limiting zeros of~$\dd x$ misses a contribution, as quantified in Appendix~\ref{sec:check}. Both types of points can have higher multiplicity in the weighted problem. For example, at~$f=1$ and~$\wt=(1,1,-1/8)$ one has~$Q=(1-z)(1+z/2)^2$, with local degrees two at the pole~$1$ and three at~$-2$.

\paragraph{The recursion.}
Use the initial forms $\Om_{0,1}=p\,\dd x$ and $\Om_{0,2}=B=K_z$.

For each $b\in\cA$ choose a coordinate~$\xi$ with~$L-L(b)=\xi^{r_b}$ near~$b$. For small nonzero~$\xi(w)$ set
\[
 w_j=\xi^{-1}\!\left(e^{2\pi\mathrm i j/r_b}\xi(w)\right)
 \quad(0\le j<r_b)\,,\qquad F_b(w)=\{w_1,\ldots,w_{r_b-1}\}\,.
\]
In particular~$w_0=w$. Order the internal labels by~$j$. For~$n\ge0$ put~$\zz=(z_1,\ldots,z_n)$. For a set~$S$ of~$k\ge2$ internal labels, let~$\pi$ run over unordered set partitions of~$S$, each counted once. Assign the external indices disjointly to the blocks~$J\in\pi$ in sets~$I_J$, possibly empty. In the argument list, $J$ denotes the points with those labels. Take the arguments in~$J$ first, then the sublist~$\zz_{I_J}$, both in increasing label order. Take nonnegative integer genera~$g_J$. A prime on the sum excludes every term containing a factor of type~$(0,1)$. Put
\begin{equation}\label{eq:partition}
 \cW_g(S;\zz)=\sum_\pi
 \sum_{\substack{\bigsqcup_{J\in\pi} I_J=[n]\\
                 \sum_{J\in\pi}g_J=g+|\pi|-k}}^{\prime}
 \prod_{J\in\pi}\Om_{g_J,\,|J|+|I_J|}(J,\zz_{I_J})\,.
\end{equation}
An impossible assignment gives zero. For the first external point $\zext$ set~$\mathcal K_b(\zext,w)=\int_b^w B(\zext,\cdot)=\dd \zext\,((\zext-w)^{-1}-(\zext-b)^{-1})$. The nonempty subset sum goes back to~\cite[Definition 3.6, (3.17)]{BHLMR} and~\cite[Definitions 4--6, (2.15)--(2.19)]{BE}. For stable~$(g,n+1)$ we use the Bouchard--Eynard recursion with the primitive and difference order of~\cite[Definitions 2.9--2.12, (9)--(12)]{BBC},
\begin{equation}\label{eq:rec}
 \Om_{g,n+1}(\zext,\zz)=
 -\sum_{b\in\cA}\Res_{w=b}
 \sum_{\varnothing\ne\mathcal U\subseteq F_b(w)}
 \frac{\mathcal K_b(\zext,w)\,\cW_g(\{w\}\cup\mathcal U;\zz)}
 {\prod_{w'\in\mathcal U}\big(\eta(w')-\eta(w)\big)}\,.
\end{equation}
Before taking the residue, pull each internal slot back along its sheet map $w\mapsto w_j(w)$, including the factor $\dd w_j=w_j^\prime(w)\dd w$. There are~$k=1+|\mathcal U|$ internal differentials in the numerator and $k-1$ in the denominator. Each logarithmic difference~$\log w'-\log w$ has nonzero linear term in~$\xi(w)$, so every denominator factor is a nonzero meromorphic germ. Take external points generic at this stage. The sum of the input complexities in~\eqref{eq:partition} is~$2g+n-k<\chi(g,n+1)$. Each is nonnegative. This starts the induction at~$B$, and Section~\ref{sec:collision} proves symmetry and independence of the ordering.

\paragraph{Small degrees.}
On series in $X$ put $D=X\partial_X$ and~$\cS(s)=(e^{s/2}-e^{-s/2})/s$, with~$\cS(0)=1$. An inverse such as~$\cS(\h D)^{-1}$ means substitution in the reciprocal formal series. It acts on~$X^k$ by multiplication by~$1/\cS(k\h)$. For~$N=1$ let~$a$ denote the unique nonzero weight. Then~$f=1$, $X=z/(1-az)$ and~$p=-\log(1+aX)$. There are no zeros of~$\dd x$. Use logarithmic topological recursion, introduced in~\cite[Definitions 2.4--2.5]{Log}. Here the disk sign and one-point projection follow~\cite[Definitions 2.6--2.8]{Sym}. Section~\ref{sec:poly} justifies the rule
\begin{equation}\label{eq:log}
 \Om_{g,1}=\big([\h^{2g}]\cS(\h D)^{-1}p\big)\,\dd x
 \quad(g\ge1)\,,\qquad \Om_{g,n}=0\quad(n\ge2,\ \chi(g,n)>0)\,.
\end{equation}
For~$M=0$ we have~$X=z$, $p=0$ and all stable forms are defined to vanish.

\paragraph{Integration conventions.}
Put~$X_i=X(z_i)$. Write~$\widetilde\Om_{g,n}=\Om_{g,n}$ except for
\begin{equation}\label{eq:unst}
 \widetilde\Om_{0,2}=B(z_1,z_2)-\frac{\dd X_1\,\dd X_2}{(X_1-X_2)^2}\,.
\end{equation}
Since $X'(0)=1$, this difference is regular near $(0,0)$. For a one-form $\varphi=h(z)\dd z$ regular at zero, put
\[
 (A\varphi)(X)=\int_0^{z(X)}h(w)\,\dd w.
\]
We integrate Taylor series term by term. The notation $A^n$ means integration in all $n$ variables followed by restriction to a common value of $X$. Set
\begin{equation}\label{eq:wave}
 H_{g,n}=A^n\widetilde\Om_{g,n}\,,\qquad
 \log\Psi_{\wt}(X)=\sum_{g\ge0,\,n\ge1}\frac{\h^{\chi(g,n)}}{n!}H_{g,n}\,.
\end{equation}
The differential~$p\,\dd x$ is regular at zero, as are all stable forms by the results below. Hence~$H_{g,n}=O(X^n)$. At fixed~$X$-degree the logarithm has powers of~$\h$ bounded below by~$-1$, so its exponential is well defined in~$\CC((\h))[[X]]$ with constant term one.

For $N>1$ the stable forms have rational primitives regular at $0$ and $\infty$ in each variable. On such one-forms put $E(\dd h)=h(0)-h(\infty)$. For stable $(g,n)$ define
\[
 K_{g,n}=\big((A+E)^n-E^n\big)\Om_{g,n}.
\]
Thus $A+E$ integrates from infinity to $z(X)$, and the subtraction removes the constant term. In the next expression and Theorem~\ref{thm:main} we use $X=(-1)^f\xx$ and $z=z(X)$. The series $\log X'(z)$ has constant term zero. Define the half-density wave in $\xx^{1/2}\CC((\h))[[\xx]]$ by
\begin{equation}\label{eq:inf}
 \Phi_{\wt}(\xx)=\xx^{1/2}\exp\left(\frac{H_{0,1}}{\h}
   -\frac12\log X'(z)
   +\sum_{\chi(g,n)>0}\frac{\h^{\chi(g,n)}}{n!}K_{g,n}\right).
\end{equation}
For~$t=1-z$ the prefactor~$\xx^{1/2}/\sqrt{X'(z)}$ is proportional to~$(\dd x/\dd t)^{-1/2}$, with~$\Phi_{\wt}/\xx^{1/2}$ normalized to have constant term one as in~\cite[(4.7)--(4.9), (5.47)--(5.48)]{LNPS}.

\begin{theorem}[Uniform waves at both endpoints]\label{thm:main}
Let $m,f\ge1$ be integers and $\wt\in\CC^m$. With~\eqref{eq:dt}--\eqref{eq:inf}, the stable forms are symmetric rational differentials with zero residues in each variable. At every order in~$\h$ the wave from zero satisfies
\begin{equation}\label{eq:main}
 \Psi_{\wt}(X)=P_{\wt}\big(q^{(1-f)/2}\xx\big)\,.
\end{equation}
For~$N>1$ the wave from infinity satisfies
\begin{equation}\label{eq:lnps}
 \Phi_{\wt}(\xx)=\xx^{1/2}\Psi_{\wt}(q^f X)
 =\xx^{1/2}P_{\wt}\big(q^{(f+1)/2}\xx\big)\,.
\end{equation}
\end{theorem}

For~$\wt=\boldsymbol 1$ and~$mf>1$, equation~\eqref{eq:lnps} proves the formula proposed in~\cite[(5.48)]{LNPS} with the stated endpoint and scalar. Proposition~\ref{prop:s3} computes the second stable coefficient directly from the DT series and supplies a missing term in~\cite[(5.65)]{LNPS}. For arbitrary~$\wt$ each coefficient at fixed~$\xx$-degree in~\eqref{eq:main} is polynomial in the weights. Taking them as indeterminates recovers every multivariate coefficient,
\begin{equation}\label{eq:multi}
 [\boldsymbol\xi^{\boldsymbol d}]P_C
 =[\wt^{\boldsymbol d}\xx^{|\boldsymbol d|}]\,
 \Psi_{\wt}\big((-1)^f q^{(f-1)/2}\xx\big)\,.
\end{equation}

\begin{theorem}[Finite reconstruction]\label{thm:poly}
Fix positive integers $m,f$ in~\eqref{eq:curve}. For each stable $(g,n)$ put~$b_{g,n}=6g-4+2n$. There is a polynomial~$A_{g,n}\in\mathbb Q[\wt,\zz]$, symmetric separately in the weights and in the arguments, such that for every~$\wt\in\CC^m$
\begin{equation}\label{eq:bound}
 \Om_{g,n}=A_{g,n}(\wt;\zz)\prod_{i=1}^n\frac{\dd z_i}{Q(z_i)^{b_{g,n}}}\,,\qquad
 \deg_{z_i} A_{g,n}\le m b_{g,n}-2\,.
\end{equation}
For every~$\boldsymbol\ell\in\ZZ_{\ge0}^n$ the coefficient~$[\zz^{\boldsymbol\ell}]A_{g,n}$ is homogeneous in~$\wt$ of total degree~$n+|\boldsymbol\ell|$.
\end{theorem}

In particular the expansion at zero through exponent~$m b_{g,n}-2$ in each variable determines the entire stable form. The uniform denominator in~\eqref{eq:bound} requires no division by a discriminant. It applies even when the degree of~$R$ drops.

Section~\ref{sec:bridge} proves Theorems~\ref{thm:main} and~\ref{thm:poly} by allowing logarithmic factors of either sign. The signed version sometimes requires a further residue at infinity. We specify exactly when it occurs below.

\subsection{Generalized recursion and rational second coordinates}\label{sec:rule}

We use generalized topological recursion (GTR) in the convention of~\cite[Definitions 2.1--2.4 and 2.8, Remark 2.11]{GTR}. On a parameter sphere with coordinate $t$ let $\dd x,\dd p$ be nonzero meromorphic differentials with local primitives $x,p$. At a point $Q$ put $r_Q=1+\operatorname{ord}_Q\dd x$ and $s_Q=1+\operatorname{ord}_Q\dd p$. Call $Q$ special if $r_Q+s_Q>0$ and $(r_Q,s_Q)\ne(1,1)$. Choose a set $\mathcal Q$ of special points, called key points. The two input forms are $p\,\dd x$ and $K_t$. We explain how they determine the stable differentials.

Set $\beta_j=[v^{2j}]\cS(v)^{-1}$ for $j\ge0$. Write $\partial_x f=\dd f/\dd x$ and $\mathcal D_p\alpha=\dd(\alpha/\dd p)$ for a function $f$ and a one-form $\alpha$ in the indicated slot. For $l\ge1$ write
$\Omega_l^\circ=\sum_{g\ge0,\,(g,l)\ne(0,1)}\h^{\chi(g,l)}\Om_{g,l}$.
Let $u$ be a formal variable. For $k\ge1$ internal points $\boldsymbol w=(w_1,\ldots,w_k)$ put $x_i=x(w_i)$ and let $\mathcal L_i F=u\h\,\cS(u\h\partial_{x_i})(F/\dd x_i)$ act in slot $i$. Let $\Pi_r$ denote the set of partitions of $[r]$, with $\Pi_0=\{\varnothing\}$. For $r\ge0$ external points $\boldsymbol t$ use $\boldsymbol t_J$ for the sublist indexed by $J\subseteq[r]$ in increasing order. Define
\begin{align}
 \mathcal T_r(w,u;\boldsymbol t)
 &=\sum_{k\ge1}\frac1{k!}
 \left.\left(\prod_{i=1}^k\mathcal L_i\right)
 \left(\Omega^\circ_{k+r}(\boldsymbol w,\boldsymbol t)
 -\mathbf1_{(k,r)=(2,0)}\frac{\dd x_1\dd x_2}{(x_1-x_2)^2}\right)\right|_{w_i=w}
 \notag\\[-2pt]
 &\quad+\mathbf1_{r=0}u(\cS(u\h\partial_x)-1)p(w),\label{eq:localT}\\
 \mathcal W_r(w,u;\boldsymbol t)
 &=\frac{\dd x(w)}{u\h}\exp(\mathcal T_0(w,u))
 \sum_{\pi\in\Pi_r}\prod_{J\in\pi}\mathcal T_{|J|}(w,u;\boldsymbol t_J).\label{eq:localJ}
\end{align}
Use the additive coordinate $x$ in the internal subtraction. Differentiate first and then set $w_i=w$ where $\dd x$ is regular and nonzero. The result continues meromorphically because only derivatives of the primitives occur. For stable $(g,n)$ put $\boldsymbol t=(t_2,\ldots,t_n)$ and define the following one-form in the first slot, with $\mathcal D_p$ acting on $w$.
\begin{equation}\label{eq:gtrI}
 \mathcal I_{g,n}(x,p;\Om)(w,\boldsymbol t)=-\sum_{j\ge1}(-\mathcal D_p)^j
 [u^j\h^\chi]\mathcal W_{n-1}(w,u;\boldsymbol t).
\end{equation}
Only smaller complexities enter. Each internal leg contributes $u\h$, and the prefactor removes one. An input of the same complexity as the output could occur only alone with one leg and no correction. This term has power $u^0$ and is discarded by $j\ge1$. Fixed orders use finitely many terms. The global rule is
\begin{equation}\label{eq:gtr}
 \Om_{g,n}(t_1,\boldsymbol t)=
 \sum_{Q\in\mathcal Q}\Res_{w=Q}
 \left(\int_Q^w K_t(t_1,\cdot)\right)
 \mathcal I_{g,n}(x,p;\Om)(w,\boldsymbol t).
\end{equation}
The primitive in the second slot is determined by vanishing at $Q$. At a key point that is a simple zero of $\dd x$ with $\dd p$ regular and nonzero the principal part agrees with ordinary topological recursion~\cite[Theorem 2.15]{GTR}.

\paragraph{Rational functions and extra loops.}
In the extension each vertex may carry one additional loop. We allow a complex framing parameter~$\kappa$. For the quiver specialization we take a positive integral framing. Choose a sign vector~$\epsilon=(\epsilon_1,\ldots,\epsilon_m)\in\{1,-1\}^m$, set~$\delta_i=(1-\epsilon_i)/2$ and put
\begin{equation}\label{eq:sign}
 R_\pm(z)=\prod_{\epsilon_i=\pm1}(1-\alpha_i z)\,,\qquad
 R=R_+/R_-\,,\qquad
 Q=R_+R_--\kappa z(R_+'R_--R_+R_-')\,.
\end{equation}
Use this unreduced $Q$ in polynomial identities. For the local geometry let $P=\gcd(R_+,R_-)$ with $P(0)=1$. Set
\begin{equation}\label{eq:reduced}
 U=R_+/P,\qquad V=R_-/P,\qquad Q_0=UV-\kappa z(U'V-UV'),\qquad
 d_\infty=\deg U-\deg V .
\end{equation}
Then $Q=P^2Q_0$. The spectral coordinates satisfy
\[
 p=\log R\,,\qquad x=\log z-\kappa p\,,\qquad
 X=z\exp(-\kappa p)\,,\qquad \dd x=\frac{Q_0}{zUV}\dd z\,.
\]
Use~$p(0)=0$ and take~$X$ as an independent formal argument at the origin. Although~$X$ need not be globally single-valued, $\dd x$ is rational. Call the parameters \emph{resonant} when~$\kappa d_\infty=1$, so the pole of~$\dd x$ at infinity disappears.

For~$\kappa\ne0$ let $\cA$ now denote the distinct roots of $Q_0$. Use~\eqref{eq:partition}--\eqref{eq:rec} at every $b\in\cA$ with~$r_b=1+\operatorname{ord}_b Q_0$. Set~$L=Rz^{-1/\kappa}$ and~$\eta=-\log z\,\dd L/L$ as before. At a pole of $L$ choose the local coordinate by $1/L=\xi^{r_b}$ and retain the same $\eta$. Call~$b$ \emph{ordinary} if~$U(b)V(b)\ne0$, and \emph{logarithmic} otherwise. Indeed~$\dd L/L=-\dd x/\kappa$, and at a zero of either reduced polynomial of multiplicity~$r$ the order of~$Q_0$ is~$r-1$. All powers of~$z$ here are local as in~\eqref{eq:data}. If~$R=1$ all stable forms vanish. At~$\kappa=0$ use~\eqref{eq:log} with~$X=z$ and the present~$p$. This amounts to adding the signed unit logarithms separately. In every case the disk is $p\,\dd x$ and the annulus is $K_z$.

\paragraph{The extra residue at resonance.}
When $\kappa d_\infty=1$, the coefficient of $\dd s/s$ in $\dd x$ at $s=1/z=0$ vanishes. In this case evaluate~\eqref{eq:localT}--\eqref{eq:gtrI} on these $x,p$, with $\Omega^\circ$ formed from $B$ and the lower stable outputs. In particular we subtract $K_x$ before merging internal slots, whereas for the wave in~\eqref{eq:unst}--\eqref{eq:wave} we subtract $K_X$ before integration. Add to~\eqref{eq:rec} the term
\begin{equation}\label{eq:inftyrec}
 \Res_{w=\infty}\left(\int_\infty^w B(\zext,\cdot)\right)\mathcal I_{g,n+1}(x,p;\Om)(w,\zz)\,.
\end{equation}
This projection to the principal part in $1/w$ requires no primitive finite at infinity.

\begin{theorem}[Rational second coordinate and complex framing]\label{thm:rat}
Fix $\epsilon\in\{1,-1\}^m$, $\wt\in\CC^m$ and $\kappa\in\CC$. For~\eqref{eq:sign} the finite rule with the correction~\eqref{eq:inftyrec} at resonance gives symmetric rational stable forms with zero residues. They satisfy~\eqref{eq:bound} with~$A_{g,n}\in\mathbb Q[\kappa,\wt,\zz]$ for each choice of signs, with the same homogeneity and with symmetry in weights of equal sign. Moreover
\begin{equation}\label{eq:kdegree}
 \deg_\kappa[\zz^{\boldsymbol\ell}]A_{g,n}\le \chi(g,n)+n+|\boldsymbol\ell|\,.
\end{equation}
Write $\Psi_{\epsilon,\kappa}$ for the wave~\eqref{eq:wave}, suppressing $\wt$. On~$\CC((\h))[[X]]$ let~$(\shift^cF)(X)=F(q^cX)$ for~$c\in\CC$. Set~$\shift=\shift^1$ and~$J=q^{1/2}X\shift^\kappa$, composing from right to left. Evaluating the polynomials~$R_\pm$ at this operator gives
\begin{equation}\label{eq:oprat}
 \big(R_+(J)-R_-(J)\shift\big)\Psi_{\epsilon,\kappa}=0\,,
 \qquad \Psi_{\epsilon,\kappa}(0)=1\,,
\end{equation}
and these two conditions characterize the wave. Off resonance use the integrals~$E$ and~$K_{g,n}$ as in~\eqref{eq:inf}. Then
\[
 \exp\left(\frac{H_{0,1}}{\h}-\frac12\log X^\prime(z)
   +\sum_{\chi(g,n)>0}\frac{\h^{\chi(g,n)}}{n!}K_{g,n}\right)
 =\Psi_{\epsilon,\kappa}(q^\kappa X).
\]
At every resonance~$\Om_{1,1}$ has a pole with a divergent primitive at infinity.

In particular, for~$\kappa=f$ a positive integer let~$C^\delta_{ij}=f+\delta_i\mathbf 1_{i=j}$. Define~$P_{C^\delta}$ by~\eqref{eq:dtall} with exponent~$f|\boldsymbol d|^2+\sum_i\delta_i d_i^2$ on~$-q^{1/2}$. Then
\begin{equation}\label{eq:extra}
 \Psi_{\epsilon,f}\big((-1)^f \xx\big)
 =P_{C^\delta}\big((\alpha_i q^{(1-f-\delta_i)/2}\xx)_{i=1}^m\big)\,.
\end{equation}
\end{theorem}

\begin{theorem}[Joint pole bound]\label{thm:local}
For~\eqref{eq:sign} assume $\kappa\ne0$ and $\kappa d_\infty\ne1$. For stable $(g,n)$ use the unique partial fraction expansion in products~$\prod_i\dd z_i/(z_i-b_i)^{j_i}$ with~$Q_0(b_i)=0$, $j_i\ge2$. For a set~$S$ of roots of~$Q_0$, let~$\rho_S$ be the largest~$r_b$ among ordinary points in~$S$, or zero if there are none. In each nonzero term let~$m_S=\#(S\cap\{b_1,\ldots,b_n\})$ count distinct represented centers. Then
\begin{equation}\label{eq:joint}
 \sum_{i:b_i\in S}(j_i-2)+2m_S\le \rho_S\chi(g,n)+2g\,.
\end{equation}
Thus each term involves at most~$g$ distinct logarithmic sites. None occurs in genus zero. In positive genus the order at each such point is at most~$2g$, independently of~$n$ and the multiplicity.
\end{theorem}

On the original diagonal for~$m>1$, the two finite sites are~$b=1/(1-mf)$ and~$1$. Thus in each variable the denominator in~\eqref{eq:bound} can be replaced after specialization by~$(z-b)^{b_{g,n}}(z-1)^{2g}$. This removes all dependence on~$m$ from the degree of this denominator.

Sections~\ref{sec:bridge} and~\ref{sec:rat} prove Theorem~\ref{thm:rat}. Section~\ref{sec:local} proves Theorem~\ref{thm:local}.

\subsection{The prescribed multipoint functions}\label{sec:definitions}

A cyclic word is a nonempty sequence of letters in $[m]$ modulo cyclic rotation. For each cyclic word $w$ take a commuting variable $P_w$ of weight $|w|$, its length. We use the completed algebra
\[
 \mathfrak R=\prod_{D\ge0}\CC((\h))[P_w:w\text{ cyclic}]_D,
\]
where the subscript denotes weight $D$. For a permutation $\sigma$ of $[D]$ and a coloring $c\colon[D]\to[m]$ put
\[
 P(\sigma,c)=\prod_{(i_1\,\ldots\,i_k)\text{ cycle of }\sigma}
 P_{[c(i_1)\,\ldots\,c(i_k)]}.
\]
Brackets in this subscript mean cyclic equivalence. Thus $[i^k]$ is the word of $k$ copies of $i$. Permutations act from right to left. For $k\ge1$ set $\mathfrak b_k(\h)=q^{k/2}/(1-q^k)$. Define the weight-preserving linear operator $W(C)$ on $\mathfrak R$ and its partition function by
\begin{equation}\label{eq:words}
\begin{aligned}
 W(C)P(\sigma,c)&=\sum_{1\le i<j\le D} C_{c(i)c(j)}P((i\,j)\sigma,c),\\
 \mathcal Z_C&=\exp(\h W(C))\exp\left(\sum_{i=1}^m\sum_{k\ge1}
 \frac{\mathfrak b_k(\h)}k P_{[i^k]}\right).
\end{aligned}
\end{equation}
Two realizations of the same monomial differ by relabeling the cycles and choosing their starting points. This relabeling conjugates the transpositions in the sum, so $W(C)$ is well defined even for repeated letters or cycles. It annihilates $1$. The exponential of the operator is taken separately on each finite-dimensional weight space.

For $n$ independent vertex vectors $\boldsymbol X^{(a)}=(X_i^{(a)})_{i=1}^m$ and formal variables $u_1,\ldots,u_n$ define the \emph{cyclic-word lift} by
\begin{equation}\label{eq:polarize}
 F^C_{g,n}(\boldsymbol X^{(1)},\ldots,\boldsymbol X^{(n)})
 =[\h^\chi u_1\cdots u_n]\,
 \left.\log\mathcal Z_C\right|_{P_w=\sum_{a=1}^n u_a\prod_{i\in w}X_i^{(a)}} .
\end{equation}
Every letter contributes once per occurrence. The coefficient in~\eqref{eq:polarize} is the $n$th differential at $P=0$ in the indicated directions, with no division by $n!$. For fixed vertex weights $\boldsymbol b=(b_i)_{i=1}^m\in\CC^m$ and independent scalar arguments $T_a$ put
\[
 F_{g,n}(T_1,\ldots,T_n)=F^C_{g,n}(\boldsymbol bT_1,\ldots,\boldsymbol bT_n).
\]
The associated forms in the variables $T_a$ are
\begin{equation}\label{eq:forms}
 \Om_{g,n}=\dd_1\cdots\dd_n F_{g,n}+\mathbf1_{(g,n)=(0,2)}K_T .
\end{equation}

To recover $F_{g,n}$ integrate from zero in each slot, subtracting $K_T$ first in the annulus. The constants are fixed by vanishing on every coordinate hyperplane.

\begin{theorem}[Wave identity]\label{thm:wave}
For every symmetric quiver, the wave from zero of the cyclic-word lift satisfies
\begin{equation}\label{eq:allwave}
 \Psi_C(T;\boldsymbol b):=
 \exp\left(\sum_{g\ge0,n\ge1}\frac{\h^{2g-2+n}}{n!}
 F_{g,n}(T,\ldots,T)\right)
 =P_C\!\left(\big((-1)^{C_{ii}}q^{(1-C_{ii})/2}b_i T\big)_{i=1}^m\right).
\end{equation}
\end{theorem}
Section~\ref{sec:wordproof} proves this identity, including the genus grading. Treating the weights as indeterminates, a coefficient in $\boldsymbol b$ isolates one multidegree. The inverse shift is made after assembly, since it mixes powers of~$\h$.

\subsection{The degree-four test and the final curve}

A \emph{sphere realization} of~\eqref{eq:forms} consists of a sphere with the data in Section~\ref{sec:rule}, a marked point $o$ and a local parameter $T$ with $T(o)=0$ and $\dd x=\dd T/T$. We require equality as germs in independent slots with the two initial forms and all outputs of~\eqref{eq:gtr}. In particular, at the marked point
\[
 p=T\partial_T F_{0,1},\qquad
 K_t=K_T+\dd_1\dd_2F_{0,2}.
\]
The first identity fixes the additive constant in $p$. The second is an identity of bidifferentials after pulling $K_t$ back by the local change of parameter $T\mapsto t(T)$.

To test the second identity, write
\begin{equation}\label{eq:quartic}
 F_{0,2}(T,S)=\sum_{i,j\ge1}f_{ij}(\boldsymbol b)T^i S^j,\qquad
 H_C(\boldsymbol b)=f_{22}-f_{13}+\tfrac12 f_{11}^2 .
\end{equation}
Each $f_{ij}$ is homogeneous of degree $i+j$ in the weights. In particular $H_C$ has degree four unless it vanishes. By generic weights we mean weights in a nonempty Zariski open subset of $\CC^m$.

\begin{theorem}[Sphere criterion]\label{thm:criterion}
For any symmetric nonnegative integral $C$ the following are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\rm(\roman{enumi})}
\item For generic weights the entire system \eqref{eq:forms} admits a sphere realization.
\item For a Zariski dense set of weights the annulus equals $K_t$ locally in some coordinate $t=t(T)$ with $t(0)=0$, $t'(0)=1$.
\item $H_C$ vanishes identically as a polynomial in $\boldsymbol b$.
\item After simultaneous permutation of rows and columns one can write
\begin{equation}\label{eq:ordered}
 C_{ij}=a_{\min(i,j)}+\delta_i\mathbf1_{i=j},\qquad
 a_i\in\ZZ_{\ge0},\quad \delta_i\in\{0,1\},\quad \delta_m=0 .
\end{equation}
\end{enumerate}
In this case the local annulus identity in \textup{(ii)} holds for every weight vector.
\end{theorem}
The last convention absorbs a possible final loop into $a_m$. There is no monotonicity condition on the $a_i$. Section~\ref{sec:four} proves the necessity by looking at two, three and four colors. Sections~\ref{sec:duality} and~\ref{sec:global} prove sufficiency. The word lift is essential. Section~\ref{sec:limitscope} shows why a wave does not determine the annulus in independent variables and why testing a single weight vector can fail.

Here are the spectral data for~\eqref{eq:ordered} in the corresponding vertex order. Put $a_0=0$, $s_i=a_i-a_{i-1}$ and $\epsilon_i=1-2\delta_i$. Starting with $X_{m+1}=t$, $Z_{m+1}=1$, set, for $i=m,\ldots,1$,
\begin{equation}\label{eq:tower}
 z_i=(1-\epsilon_i b_i X_{i+1})^{\epsilon_i},\qquad
 Z_i=z_i Z_{i+1},\qquad X_i=X_{i+1}Z_i^{-s_i}.
\end{equation}
The subscripts on $X_i,Z_i$ now label the layers of this construction. Set $X=X_1$, $Z=Z_1$, $x=\log X$, $p=\log Z$, $T=X(t)$ and use $p(0)=0$. Thus $X=t+O(t^2)$ and $Z=1+O(t)$. For a nonzero meromorphic differential $\alpha$ put
\[
 \mathcal Z(\alpha)=\{Q:\operatorname{ord}_Q\alpha>0\},\qquad
 \mathcal P(\alpha)=\{Q:\operatorname{ord}_Q\alpha<0\}.
\]
We also put $\mathcal P(0)=\varnothing$, as needed at the initial step $Z_{m+1}=1$. For $b_i\ne0$ let $\mathcal F_i=\{Q\in\PP^1:X_{i+1}(Q)=(\epsilon_i b_i)^{-1}\}$. Require
\begin{equation}\label{eq:clean}
 b_i\ne0,\qquad
 \mathcal F_i\cap\mathcal P(\dd\log Z_{i+1})=\varnothing,\qquad
 \operatorname{ord}_Q\!\left(X_{i+1}-(\epsilon_i b_i)^{-1}\right)=1
 \quad(Q\in\mathcal F_i)
\end{equation}
for each $i$, including the point at infinity in the test. The proposed set of key points is
\begin{equation}\label{eq:keys}
 \mathcal Q=\mathcal Z(\dd x)\cup
 \big(\mathcal P(\dd p)\setminus\mathcal P(\dd x)\big).
\end{equation}

\begin{theorem}[Realization and specialization]\label{thm:realization}
Let $C$ satisfy~\eqref{eq:ordered}. The parameter sphere in~\eqref{eq:tower} normalizes the projective closure of the image $(X,Z)$ of the branch at $z_i(0)=1$ of
\begin{equation}\label{eq:principal}
 1-z_i=b_i X\prod_{j=1}^m z_j^{C_{ij}},\qquad Z=\prod_{i=1}^m z_i.
\end{equation}
Under~\eqref{eq:clean}, the inputs $p\,\dd x,K_t$ and the rule~\eqref{eq:gtr} at~\eqref{eq:keys} recover~\eqref{eq:forms} in every type. No simplicity condition on the zeros of $\dd x$ is needed. The weights satisfying~\eqref{eq:clean} contain a nonempty Zariski open set. At arbitrary weights the generic answer specializes coefficientwise at zero, and the stable forms have a rational limit at generic points of the parameter sphere. The normalized wave is~\eqref{eq:allwave} in all cases.
\end{theorem}

The normalization is proved in Section~\ref{sec:four}. Section~\ref{sec:global} proves the recursion and specialization statements.

The distinction between a limit and a recursion on the limit curve is substantive. For a boundary point $Q$ where $X$ or $Z$ has a zero or pole, its vector is $(\operatorname{ord}_Q X,\operatorname{ord}_Q Z)$. Already for the two-by-two all-ones matrix at equal unit weights the vector at $t=1$ is $(-2,2)$. Both logarithmic differentials have a pole there. Formula~\eqref{eq:keys} omits the point, but the actual genus-one differential has principal part $\dd t/(16(1-t)^2)$. Theorem~\ref{thm:boundary} gives two local corrections, and Corollary~\ref{cor:twovertices} covers every specialization with two vertices in~\eqref{eq:ordered}. Appendix~\ref{sec:example} treats an example with a ramified collision.

\subsection{Results for unrestricted symmetric matrices}

Use independent vertex variables for a general matrix $C$. Here $X_i$ denotes the $i$th vertex coordinate. For $y=(y_i)_{i=1}^m$ near zero, write $\boldsymbol X(y)=(X_i(y))_{i=1}^m$ and $p=(p_i)_{i=1}^m$. We use the projection
\begin{equation}\label{eq:nahm}
\begin{aligned}
 z_i&=1-y_i,\quad p_i=\log z_i,\quad X_i(y)=y_i\exp(-(Cp)_i),\\
 Y&=\operatorname{diag}(y_i),\quad Z=\operatorname{diag}(z_i),\quad
 \Delta_C(y)=\det(Z+YC),\\
 B^C_{g,n}(y)&=\frac1{n!}F^C_{g,n}(\boldsymbol X(y),\ldots,\boldsymbol X(y)).
\end{aligned}
\end{equation}
Here $Z$ denotes a diagonal matrix and $p_i(0)=0$. The derivative of the projection at zero is the identity. Where all $y_i z_i\ne0$, its critical locus is given by $\Delta_C=0$, since
\[
 \frac{\partial\log\boldsymbol X}{\partial p}=-Y^{-1}(Z+YC).
\]
We call $B^C_{g,n}$ the unmarked diagonal primitive. A mark means applying $\Delta_C\sum_i X_i\partial_{X_i}$ in a chosen slot before identification, with the discriminant evaluated in that slot. Section~\ref{sec:marks} gives its polynomial expression in $y$. The vector of coordinates $\boldsymbol X$ restricts to $\boldsymbol b X$ in~\eqref{eq:principal}.

\begin{theorem}[General quivers]\label{thm:unrestricted}
For every symmetric nonnegative integral $C$ and stable $(g,n)$,
\[
 B^C_{g,n}(y)=\frac{N_{g,n}(y)}{\Delta_C(y)^{3\chi}},
 \qquad N_{g,n}\in\mathbb Q[y_1,\ldots,y_m],
 \qquad\deg_{y_i}N_{g,n}\le 3\chi.
\]
For $C=(2)$ a pole of order $3\chi$ occurs at $y=-1$ for every stable type. The unmarked diagonal value at $\Delta_C\ne0$ is determined by residues of a finite differential expression in strictly lower complexities for the family $C+s\boldsymbol1\boldsymbol1^{\mathsf T}$ at $s=0$. Here and below, the word construction extends to complex symmetric transposition weights by~\eqref{eq:words}. With independent arguments $\boldsymbol X(y^{(\alpha)})$ the stable primitives extend meromorphically to the entire logarithmic cover with coordinates $p_i^{(\alpha)}\in\CC$, $y_i^{(\alpha)}=1-\exp(p_i^{(\alpha)})$.
\end{theorem}

The proof combines Proposition~\ref{prop:jets}, Proposition~\ref{prop:logs}, Theorem~\ref{thm:discres} and Theorem~\ref{thm:sharppoles}. The marked version of the residue formula has a finite initial term. For algebraicity in independent vertex coordinates see Proposition~\ref{prop:indalg}. We give an algebraicity test for the annulus in Section~\ref{sec:annalgebra} and prove local loop equations at transverse points in Section~\ref{sec:slices}. These statements do not require a global sphere realization.

\paragraph{Poles of the wave function.}
A critical point of~\eqref{eq:nahm} can disappear upon restriction to equal weights. Take $m=2$ and an integer $f\ge1$. Write $I_2$ for the identity matrix of size two. On the line $y_1=y_2=t$ set
\begin{equation}\label{eq:scalarbranch}
 C=f\boldsymbol1\boldsymbol1^{\mathsf T}+2I_2,\qquad
 X=X_1=X_2=\frac{t}{(1-t)^{2f+2}},\qquad
 Z_*=z_1z_2=(1-t)^2.
\end{equation}
At $t=-1$ the scalar projection is unramified, yet the DT wave detects a critical direction transverse to this branch.

For $\chi\ge1$ let $Q^{(4)}_\chi$ count pairings of the $4\chi$ distinct half-edges of $\chi$ labeled four-valent vertices that give a connected graph. Loops and multiple edges are allowed. For $\boldsymbol u=(u_1,u_2)$ with $u_i\in1+\h\CC[[\h]]$, write
\[
 \mathcal W_{\boldsymbol u}(t)=
 P_C\big((-1)^f u_1X,(-1)^f u_2X\big).
\]
We take the formal logarithm at $t=0$. The following limit holds on every local branch obtained by continuation from zero.

\begin{theorem}[Poles under independent shifts]\label{thm:shiftpole}
On the branch~\eqref{eq:scalarbranch}, for every such $\boldsymbol u$ and every integer $\chi\ge1$, the coefficient $[\h^\chi]\log\mathcal W_{\boldsymbol u}$ has a pole of order $2\chi$ at $t=-1$, with
\begin{equation}\label{eq:shiftpole}
 \lim_{t\to-1}(1+t)^{2\chi}[\h^\chi]\log\mathcal W_{\boldsymbol u}(t)
 =\frac{Q^{(4)}_\chi}{\chi!}\left(-\frac{f+1}{8f}\right)^\chi .
\end{equation}
\end{theorem}

Section~\ref{sec:sharppoles} proves the theorem by counting transverse Gaussian pairings. It applies in particular to $u_i=q^{d_i}$ with arbitrary $d_i\in\CC$. Corollary~\ref{cor:scalarwave} rules out recovery of the wave on this scalar sphere by stable forms with poles confined to ramification points and logarithmic singularities. This conclusion requires no choice of multipoint lift.

\section{Cyclic words and motivic DT series}\label{sec:wordproof}
The logarithm selects transitive sequences of transpositions. Counting their joins determines the genus grading. We then evaluate the series in scalar variables to prove Theorem~\ref{thm:wave} and recover the disk equation. A one-color calculation will let us add a loop before evolving the other transposition weights.

\subsection{Transitivity and the formal grading}

Allow $C$ to be any complex symmetric matrix. The weight of a word monomial is the sum of its word lengths. Its ordinary degree counts the words with multiplicity. On each weight space $W(C)$ is a finite matrix. The initial coefficients at weight $D$ have $\h$-order at least $-D$, since
\begin{equation*}
 \mathfrak b_k(\h)=-\frac{1}{2\sinh(k\h/2)}
         =-\frac{1}{k\h\,\cS(k\h)}\qquad(k\ge1)\,.
\end{equation*}
Thus only finitely many powers of $W(C)$ enter each coefficient at fixed weight and fixed $\h$-degree.

Fix $D\ge1$ and a coloring $c\colon[D]\to[m]$ with $d_i$ labels of color $i$. A history starts with a permutation $\sigma_0$ of $[D]$ whose cycles are monochromatic. For $r\ge0$ choose transpositions $\tau_h=(u_h\,v_h)$ with $1\le u_h<v_h\le D$ for $1\le h\le r$, and put $\sigma_h=\tau_h\sigma_{h-1}$. Writing $\gamma$ for an initial cycle, the contribution to~\eqref{eq:words} is
\begin{equation*}
 \frac{\h^r}{r!\prod_{i=1}^m d_i!}
 \left(\prod_{\gamma} \mathfrak b_{|\gamma|}(\h)\right)
 \left(\prod_{h=1}^r C_{c(u_h)c(v_h)}\right)P(\sigma_r,c)\,.
\end{equation*}
Indeed a cycle of length $k$ has $(k-1)!$ cyclic orders on a prescribed set of labels. Dividing by $k!$ gives the factor $1/k$ in the initial exponent, and the factorials in its expansion account for unordered collections of cycles.

Call a history transitive if the group $\langle\sigma_0,\tau_1,\ldots,\tau_r\rangle$ acts transitively on $[D]$. Each orbit carries a transitive history. Conversely, distributing the labels of each color and interleaving the transposition lists give exactly the multinomial factors for the $d_i!$ and $r!$ above. As the orbits form an unordered collection, exponentiating the transitive sum gives $\mathcal Z_C$, including the empty collection at weight zero. This is the connected factorization argument of Hurwitz counting, here with colors and cycle weights. Compare~\cite[\S1.4.1, Proposition 1.1 and the discussion following (8)]{GJV}.

In a transitive history let $l$ be the number of initial cycles and $j$ the number of transpositions joining distinct current cycles. Each of the other $r-j$ transpositions cuts a cycle in two. Thus $n=l+r-2j$ cycles remain. Each merge of two orbits of the group generated so far is a join, so $j\ge l-1$. For each initial cycle $\gamma$ choose a term of degree $2a_\gamma-1$ in $\h$ with $a_\gamma\ge0$. The resulting exponent is
\[
 r-l+2\sum_\gamma a_\gamma=2g-2+n,\qquad
 g=j-l+1+\sum_\gamma a_\gamma\ge0 .
\]
This proves that the polarizations in Section~\ref{sec:definitions} account for the whole logarithm.

For fixed $C$ split $W(C)=K+L$ on $P(\sigma,c)$ by using only pairs in the same cycle for $K$ and only pairs in distinct cycles for $L$. Thus $K$ is a derivation. For word polynomials $U,V$ set
\begin{equation*}
 J(U,V)=L(UV)-U L(V)-V L(U)\,.
\end{equation*}
This is a symmetric biderivation since each remaining pair has one endpoint in each factor. The operators extend by weight to completed series. For a parameter $s$ write $\mathcal H=\log\mathcal Z_{sC}$ and let $\mathcal H_{g,n}(s)$ be the part of $[\h^\chi]\mathcal H$ of ordinary degree $n$. Differentiating the exponential gives
\begin{equation*}
 \partial_s\mathcal H
 =\h e^{-\mathcal H}(K+L)e^{\mathcal H}
 =\h\big(K\mathcal H+L\mathcal H+\tfrac12 J(\mathcal H,\mathcal H)\big)\,.
\end{equation*}
The cut raises the degree by one, and the join lowers it by one. Hence
\begin{equation}\label{eq:wordflow}
 \partial_s \mathcal H_{g,n}=K \mathcal H_{g,n-1}+L \mathcal H_{g-1,n+1}
 +\frac12\!\!\sum_{\substack{g_1+g_2=g\\ n_1+n_2=n+1}}
 J(\mathcal H_{g_1,n_1},\mathcal H_{g_2,n_2}).
\end{equation}
The sum is over ordered pairs of types with $g_i\ge0$, $n_i\ge1$, and missing types give zero. The initial value is
\begin{equation*}
 \mathcal H_{g,n}(0)
 =\mathbf1_{n=1}\sum_{i=1}^m\sum_{k\ge1}
   \frac{[\h^{2g-1}]\mathfrak b_k(\h)}{k}\,P_{[i^k]}\,.
\end{equation*}
For the disk only the quadratic term survives, and each factor has smaller weight than the output. In every other type the two ordered terms with a disk give $J(\mathcal H_{0,1},\mathcal H_{g,n})$. This operator in the second argument strictly raises weight because $\mathcal H_{0,1}$ has positive weight. All other inputs have smaller complexity. Thus one can solve~\eqref{eq:wordflow} by increasing complexity and, at a given complexity, by increasing weight.

\subsection{The scalar sum and its classical branch}

Substitute $P_w=\prod_{i\in w}X_i$ for independent vertex variables $X_1,\ldots,X_m$. All cycle decompositions of a fixed content $\boldsymbol d$ then have the same image $\boldsymbol X^{\boldsymbol d}$. On this image the action of $W(C)$ is multiplication by the sum over unordered pairs of distinct positions,
$(\boldsymbol d^{\mathsf T}C\boldsymbol d-\sum_i C_{ii}d_i)/2$.
For a single color put $G(v)=\exp(\sum_{k\ge1}v^k/(k(1-q^k)))$. Subtracting the two logarithms gives $G(qv)=(1-v)G(v)$. Hence $(1-q^d)[v^d]G(v)=[v^{d-1}]G(v)$ for $d\ge1$, with $G(0)=1$. The specialized initial series is $\prod_{i=1}^m G(q^{1/2}X_i)$. Multiplication in each content by the exponential of $\h$ times the pair sum gives
\begin{equation}\label{eq:shifted}
 \mathcal P_C(\boldsymbol X)=
 \sum_{\boldsymbol d\ge0}
 q^{(\boldsymbol d^{\mathsf T}C\boldsymbol d+\sum_i(1-C_{ii})d_i)/2}
 \prod_i\frac{X_i^{d_i}}{(q;q)_{d_i}} .
\end{equation}
For integral $C$ one has $\boldsymbol d^{\mathsf T}C\boldsymbol d\equiv\sum_i C_{ii}d_i\bmod 2$. Hence the sign in~\eqref{eq:dtall} cancels upon replacing $\xi_i$ by $(-1)^{C_{ii}}q^{(1-C_{ii})/2}X_i$, giving~\eqref{eq:shifted}. Set $\boldsymbol X=\boldsymbol b T$. Taylor expansion of $\log\mathcal Z_C$ at zero on $n$ identical directions contributes $\h^{2g-2+n}F_{g,n}(T,\ldots,T)/n!$ in type $(g,n)$. This proves~\eqref{eq:allwave}.

For $i\in[m]$ let $e_i$ be the $i$th unit vector and $\theta_i=X_i\partial_{X_i}$. For $D=\sum_{j=1}^m u_j\theta_j$ with $u_j\in\CC$, define the shift $q^D$ on series by $q^D\boldsymbol X^{\boldsymbol d}=q^{\sum_j u_jd_j}\boldsymbol X^{\boldsymbol d}$. Put $E_i=q^{\theta_i}$. Comparing degrees $\boldsymbol d$ and $\boldsymbol d-e_i$ with $d_i\ge1$ in~\eqref{eq:shifted} gives
\[
 (1-E_i)\mathcal P_C=q^{1/2}X_i q^{\sum_j C_{ij}\theta_j}\mathcal P_C .
\]
To take the constant term in $\h$ first divide by $\mathcal P_C$. In fact $\log\mathcal P_C=\h^{-1}F^C_{0,1}+O(1)$ by the grading, so
\begin{equation*}
 \log\frac{q^D\mathcal P_C}{\mathcal P_C}
 =(e^{\h D}-1)\log\mathcal P_C=D F^C_{0,1}+O(\h)\,.
\end{equation*}
Thus $z_i=\exp(\theta_i F^C_{0,1})$ satisfies $1-z_i=X_i\prod_{j=1}^m z_j^{C_{ij}}$. The factor $X_i$ determines each positive degree from lower degrees once $z_i(0)=1$. In the notation of~\eqref{eq:nahm} we obtain
\begin{equation}\label{eq:diskslope}
 \theta_i F^C_{0,1}=\log z_i=p_i .
\end{equation}
This argument includes complex symmetric $C$, interpreting powers of units by their formal logarithms.

\subsection{An extra loop on one color}

For a single color identify the cyclic word of length $k$ with a power sum $P_k$ of weight $k\ge1$. The operator $W((1))$ of~\eqref{eq:words} becomes ordinary cut-and-join,
\begin{equation}\label{eq:ordinaryW}
 W=\frac12\sum_{k,l\ge1}
 \left((k+l)P_kP_l\partial_{P_{k+l}}
             +klP_{k+l}\partial_{P_k}\partial_{P_l}\right).
\end{equation}
Here $\partial_{P_k}$ differentiates the indicated power sum. A cut of a cycle of length $k+l$ has $k+l$ possible starting positions at oriented distance $k$, while joining cycles of lengths $k,l$ gives $kl$ choices of endpoints. Ordering the endpoints counts each transposition twice. This gives the formula also for repeated lengths.

For $\boldsymbol P=(P_k)_{k\ge1}$ define $h_j(\boldsymbol P)=0$ for $j<0$ and $\sum_{j\ge0}h_j(\boldsymbol P)v^j=\exp(\sum_{k\ge1}P_k v^k/k)$. Let $\lambda=(\lambda_1,\ldots,\lambda_l)$ be a partition with $\lambda_1\ge\cdots\ge\lambda_l>0$ and $|\lambda|=\sum_{i=1}^l\lambda_i$. Its boxes are $(i,j)$ with $1\le i\le l$ and $1\le j\le\lambda_i$. Its Schur function and content are
\begin{equation*}
 s_\lambda(\boldsymbol P)=\det\big(h_{\lambda_i-i+j}(\boldsymbol P)\big)_{1\le i,j\le l},
 \qquad c(\lambda)=\sum_{(i,j)\in\lambda}(j-i)\,.
\end{equation*}
The empty partition gives $1$ and $0$, respectively.
\begin{lemma}\label{lem:toggle}
For $\delta_i\in\{0,1\}$ and $D=\operatorname{diag}(\delta_i)$, the series $\mathcal Z_D$ equals the initial exponential of~\eqref{eq:words} with the coefficient $\mathfrak b_k(\h)$ in color $i$ multiplied by $(-1)^{(k-1)\delta_i}$. Moreover $W(D)$ commutes with $W(C)$ for every symmetric $C$.
\end{lemma}
\begin{proof}
On a fixed colored label set the transposition sum for $C$ is invariant under conjugation by all permutations preserving the colors. The sum for $D$ is a linear combination of these permutations, proving commutation. For one color we use $Ws_\lambda=c(\lambda)s_\lambda$ from~\cite[\S2.4, (22), and (46) at charge zero]{TakCJ}, with times $P_k/k$. Let $\lambda'$ be the transpose, $\lambda'_j=\#\{i:\lambda_i\ge j\}$, and $h_{ij}=\lambda_i-j+\lambda'_j-i+1$ the hook length of $(i,j)$. Principal specialization at $\mathfrak b_\bullet(\h)=(\mathfrak b_k(\h))_{k\ge1}$ gives
\[
 s_\lambda(\mathfrak b_\bullet(\h))=
 \frac{q^{|\lambda|/2+\sum_i(i-1)\lambda_i}}
 {\prod_{(i,j)\in\lambda}(1-q^{h_{ij}})} .
\]
This is~\cite[(2.1), (2.11)]{Tak} for the alphabet $q^{1/2},q^{3/2},\ldots$, with second Casimir $2c(\lambda)$. Transposition preserves hook lengths and changes the exponent by $\sum_{(i,j)\in\lambda}((j-1)-(i-1))=c(\lambda)$. By the ordinary and dual Cauchy identities~\cite[p.~3, preceding (5)]{Dual},
\begin{align*}
 e^{\h W}\exp\!\left(\sum_{k\ge1}\frac{\mathfrak b_k(\h)}kP_k\right)
 &=\sum_\lambda s_\lambda(\boldsymbol P)q^{c(\lambda)}s_\lambda(\mathfrak b_\bullet(\h))\\
 &=\sum_\lambda s_\lambda(\boldsymbol P)s_{\lambda'}(\mathfrak b_\bullet(\h))\\
 &=\exp\!\left(\sum_{k\ge1}(-1)^{k-1}\frac{\mathfrak b_k(\h)}kP_k\right).
\end{align*}
Both sums range over all partitions. Each weight gives an identity of rational functions of $q^{1/2}$, which we expand at $q=e^\h$. Multiplying the independent color identities proves the claim.
\end{proof}

\section{Cut-and-join and symplectic duality}\label{sec:duality}
Adding a common amount to all entries of $C$ or changing one diagonal entry gives an evolution by~\eqref{eq:ordinaryW}. We identify its action on the differentials by comparing infinitesimal variations. The comparison also gives a finite formula for the change on a fixed parameter sphere.

\subsection{The evolution on a common slice}

Fix a complex symmetric $C$. In this section the vector $a$ is either $\boldsymbol1$ or $e_r$ for $r\in[m]$. Its components $a_i$ replace the integers of~\eqref{eq:ordered} only in this section. A letter of color $i$ is marked when $a_i=1$. For a parameter $s$ let $C_s=C+saa^{\mathsf T}$ and write $z=(z_i)_{i=1}^m$ for the solution of $1-z_i=X_i\prod_{j=1}^m z_j^{(C_s)_{ij}}$ with $z_i(0)=1$. We take the slice
\[
 X_i=b_i T^{a_i},\qquad x=\log T,\qquad p_a=a^{\mathsf T}\log z .
\]
Here $\log z=(\log z_i)_{i=1}^m$ and $T$ varies independently in each slot. The dependence of $p_a$ on $s$ is implicit. When some colors are unmarked, their weights remain formal so the substitution is defined coefficientwise.

Adjoin to the power sums of~\eqref{eq:ordinaryW} a variable $P_0$ of marked length zero. Define the algebra map $\rho_a$ on word variables by
\[
 \rho_a(P_w)=P_{\sum_{i\in w}a_i}\prod_{i\in w}b_i\,,
\]
counting repetitions. In the case $a=\boldsymbol1$ the transposition sum for $aa^{\mathsf T}$ is central on each fixed label set. For $a=e_r$ it commutes with $W(C)$ by Lemma~\ref{lem:toggle}. On either slice,
\begin{equation*}
 \rho_a W(aa^{\mathsf T})=W\rho_a,\qquad
 \rho_a\mathcal Z_{C_s}=\exp(s\h W)\rho_a\mathcal Z_C\,.
\end{equation*}
Indeed only marked endpoints are used. Deleting the unmarked positions of a cycle retains the cyclic order of its marked positions. A cut between marked positions at oriented distance $k$ in this order gives marked lengths $k,l$ on a cycle of marked length $k+l$, with $k,l\ge1$. The counts in~\eqref{eq:ordinaryW} therefore apply and the color factor is unchanged. A join likewise uses two cycles of positive marked length. Thus $W$ neither creates nor differentiates $P_0$. A factor $P_0$ gives a constant in one of the polarized slots, killed by differentiating that slot. For the differentials we may therefore set $P_0=0$ before the evolution. For $a=\boldsymbol1$ this qualification is unnecessary, even for primitives.

We now allow arbitrary graded input. Let $c_{g;k_1,\ldots,k_n}$ be symmetric in the positive integer indices $k_i$, with complex coefficients or coefficients formal in the unmarked weights. Define $\mathcal F^s$ with $\mathcal F^s(\boldsymbol 0)=0$ by
\[
 e^{\mathcal F^s}=\exp(s\h W)\exp\!\left( \sum_{g\ge0,\ n\ge1}\frac{\h^{2g-2+n}}{n!}
 \sum_{k_1,\ldots,k_n\ge1}
  c_{g;k_1,\ldots,k_n}P_{k_1}\cdots P_{k_n}\right).
\]
All series are completed in total marked length. Write $F^s_{g,n}(T_1,\ldots,T_n)$ for the $n$th differential at $\boldsymbol P=0$ of $[\h^\chi]\mathcal F^s$ on the directions $P_k\mapsto T_i^k$, $i\in[n]$. For the quiver input these are the polarized primitives after setting $P_0=0$. There the slope $\partial_x F^s_{0,1}$ is $p_a$ by~\eqref{eq:diskslope} and the chain rule. For arbitrary input let $p_a$ denote this slope.

Put $I_i=[n]\setminus\{i\}$, $T_I=(T_j)_{j\in I}$ in increasing order, and $D_i=T_i\partial_{T_i}$. In sums over slots use $i,j\in[n]$. A decomposition $I\sqcup I'=I_i$ is ordered, and both subsets may be empty. Genus indices in sums are nonnegative. A prime excludes products with a disk factor. Missing types give zero. For a variable $u$ put $D_u=u\partial_u$.

Differentiate $\mathcal F^s$ at fixed power sums. The result is
\begin{equation*}
 \partial_s\mathcal F^s
 =\h W\mathcal F^s+
 \frac{\h}{2}\sum_{k,l\ge1}klP_{k+l}
       (\partial_{P_k}\mathcal F^s)(\partial_{P_l}\mathcal F^s)\,.
\end{equation*}
The factor $\h$ and the changes in ordinary degree preserve the prescribed genus grading, as in~\eqref{eq:wordflow}. The disk obeys $\partial_s F^s_{0,1}=p_a^2/2$ at fixed $T$. For every other type, at fixed $T_1,\ldots,T_n$ we get
\begin{equation}\label{eq:cutsource}
\begin{aligned}
 \partial_s F^s_{g,n}
 &=\sum_i p_a(T_i)D_iF^s_{g,n}+\mathcal R^s_{g,n},\\
 \mathcal R^s_{g,n}
 &=\sum_{i<j}\frac{T_j D_i F^s_{g,n-1}(T_{I_j})
                       -T_i D_j F^s_{g,n-1}(T_{I_i})}{T_i-T_j}\\
 &\quad+\frac12\sum_i
  \left.(D_uD_v F^s_{g-1,n+1})(u,v,T_{I_i})\right|_{u=v=T_i}\\
 &\quad+\frac12\sum_i
   \sum_{\substack{g'+g''=g\\ I\sqcup I'=I_i}}^{\prime}
   D_i F^s_{g',1+|I|}(T_i,T_I)\,
   D_i F^s_{g'',1+|I'|}(T_i,T_{I'}).
\end{aligned}
\end{equation}
In the cut term, a power sum $P_k$ supplies the two output slots $i<j$ with factor $k$ and
$\sum_{l=1}^{k-1}T_i^lT_j^{k-l}=(T_jT_i^k-T_iT_j^k)/(T_i-T_j)$. The quotient is polynomial at each marked length. The linear join term differentiates twice in a single input. In the quadratic term the two orderings with one disk give precisely the transport term $\sum_i p_a(T_i)D_i F^s_{g,n}$. Every input to $\mathcal R^s_{g,n}$ therefore has smaller complexity.

Suppress the superscript $s$ and let $x_i=\log T_i$. In this section $\mathsf A_{g,n}$ denotes a density. Set
\[
 \mathsf A_{g,n}=\Big(\prod_i D_i\Big)F_{g,n},\qquad
 K_{ij}=\frac{T_iT_j}{(T_i-T_j)^2},\qquad
 S_{g,n}=\mathsf A_{g,n}+\mathbf1_{(g,n)=(0,2)}K_{12}.
\]
Write $\Om_{g,n}=S_{g,n}\prod_{i=1}^n\dd x_i$. The correction to the differentiated annulus is $K_T$. In a density, a label denotes its argument and a repeated label means specialization after differentiation. Applying all $D_i$ to the primitive equations, including the disk equation, gives
\begin{equation}\label{eq:cutdensity}
\begin{aligned}
 \partial_s \mathsf A_{g,n}
 &=\frac12\sum_i D_i\left(
 \mathsf A_{g-1,n+1}(i,i,I_i)
 +\sum_{\substack{g'+g''=g\\ I\sqcup I'=I_i}}
 \mathsf A_{g',1+|I|}(i,I)\mathsf A_{g'',1+|I'|}(i,I')\right)\\
 &\quad+\sum_{i\ne j}D_i\big(K_{ij} \mathsf A_{g,n-1}(I_j)\big).
\end{aligned}
\end{equation}
The last line follows from $D_j(T_j/(T_i-T_j))=K_{ij}$. In the first line replace $\mathsf A$ everywhere by $S$, including on the left, and omit the last line. In a coincident $S_{0,2}$ first subtract $(x_i-x_j)^{-2}$. To see that the equations agree, expand the products of the $S$'s. The single extra kernel with labels $i,j$ occurs in two orders and reproduces the summand $D_i(K_{ij}\mathsf A_{g,n-1}(I_j))$. In a self-contraction,
\begin{equation*}
 K_{ij}=\frac{1}{4\sinh^2((x_i-x_j)/2)}
       =\frac{1}{(x_i-x_j)^2}-\frac{1}{12}+O((x_i-x_j)^2)\,.
\end{equation*}
The outer derivative kills the constant difference. Two extra kernels occur only for $(0,3)$ and give, summing over cyclic permutations $(i,j,k)$ of $(1,2,3)$,
\[
 \sum_{\rm cyc}D_i(K_{ij}K_{ik})=0.
\]
These summands are the three residues of $\prod_{i=1}^3(wT_i/(w-T_i)^2)\,\dd w/w$, as seen in the local coordinates $\log(w/T_i)$. There are no other poles.

\subsection{The finite transformation}

We use the extended differentials of~\cite[\S3.1 and Definition~3.2, (8)--(12)]{Sym}. On a parameter sphere take local primitives $\xi,\eta$ of meromorphic differentials, with $\dd\xi$ not identically zero. The disk is $\eta\,\dd\xi$. The other inputs $\Om_{g,n}$ are symmetric meromorphic differentials with no poles along the diagonals except the standard double pole of the annulus. For a function $f$ and a one-form $F$ in one slot set $\partial_\xi f=\dd f/\dd\xi$ and $\mathcal D_\xi F=\dd(F/\dd\xi)$. After the indicated diagonal subtractions we require regularity at generic points of each partial diagonal on which slots will be merged. We work first where the divisors in the formulas below are regular and nonzero. Coincident limits are taken after the indicated subtractions and differentiations.

Fix $n\ge1$. In the graph formulas $z_i$ is a point in slot $i$ with auxiliary variable $u_i$, and $(\xi_i,\eta_i)=(\xi(z_i),\eta(z_i))$. Let $\Gamma$ run over isomorphism classes of finite connected bipartite graphs with vertices labeled by $[n]$ on one side and unlabeled vertices, called hyperedges, on the other. Write $E(\Gamma)$ for the set of hyperedges. A hyperedge $e$ has $k\ge1$ incident legs, whose attachments $i(j)\in[n]$, $j\in[k]$, may repeat. Multiple hyperedges are allowed. Automorphisms fix each label and may permute both hyperedges and legs. Include the graph without edges when $n=1$.

For $k$ arguments $w_j$ put $\xi'_j=\xi(w_j)$. In the next formula alone, the tilde means subtraction of $\dd\xi'_1\dd\xi'_2/(\xi'_1-\xi'_2)^2$ for $(g,k)=(0,2)$ with $i(1)=i(2)$, and no change otherwise. In particular this subtraction uses the additive coordinate $\xi$, whereas~\eqref{eq:unst} uses $X$. Define the edge factor
\[
  A_e=\sum_{\substack{g\ge0\\(g,k)\ne(0,1)}}\h^{2g-2+k}
 \left.\left(\prod_{j=1}^k
 u_{i(j)}\h\,\cS(u_{i(j)}\h\partial_{\xi'_j})\right)
 \frac{\widetilde\Om_{g,k}(w_1,\ldots,w_k)}
      {\prod_{j=1}^k\dd\xi'_j}\right|_{w_j=z_{i(j)}} .
\]
The extended differential is
\[
 \mathbb W_n=
 \left(\prod_{i=1}^n\frac{\dd\xi_i}{\h u_i}
  \exp\!\big(u_i(\cS(u_i\h\partial_{\xi_i})-1)\eta_i\big)\right)
 \sum_\Gamma\frac{\prod_{e\in E(\Gamma)}A_e}{|\operatorname{Aut}\Gamma|}\,.
\]
At fixed $\h$-degree the sum is finite since each leg contributes a power of $\h$ and $2g-2+k\ge0$ on every edge. Only the graph without edges can supply a negative auxiliary power. To recover the one-slot extension in~\eqref{eq:localJ}, extract $[u_j^0]$ at every label $j\ne i$. Each such label then has exactly one leg. By connectivity every hyperedge meets $i$. Those carrying other labels partition $[n]\setminus\{i\}$ into the blocks in~\eqref{eq:localJ}. Permuting the legs at $i$ gives the factorial in~\eqref{eq:localT}, and hyperedges incident only to $i$ exponentiate. Together with the disk exponential these yield $\exp(\mathcal T_0)$.

When neither differential vanishes identically, the exchange $(\xi,\eta)\mapsto(\eta,\xi)$ takes the disk to $\xi\,\dd\eta$ and gives, for the remaining types,
\[
 \Om^\vee_{g,n}=(-1)^n[\h^{2g-2+n}]
 \prod_{i=1}^n\left(\sum_{j\ge0}(-\mathcal D_{\eta_i})^j[u_i^j]\right)\mathbb W_n .
\]
This is an involution by~\cite[Definition~3.9, Theorem~3.10]{Sym}. Symplectic duality changes $\xi$ to $\xi'=\xi+\psi(\eta)$ with $\dd\xi'\not\equiv0$ and keeps $\eta$. It also uses a deformation $\widetilde\psi(\theta,\h)=\psi(\theta)+O(\h^2)$ in even powers of $\h$, where $\theta$ is a scalar argument. We take analytic germs at ordinary points and continue the resulting differentials meromorphically whenever defined. In one slot let $u$ be its auxiliary variable and $v$ a second formal variable. On one-forms $F$ with the auxiliary dependence of $\mathbb W_n$ use the operator of~\cite[Definition~4.1, (41)--(44)]{Sym}
\[
 U F=\sum_{j,r\ge0}\mathcal D_{\xi'}^j
 [v^j]\left.
 \left(e^{v\psi(\theta)}\partial_\theta^r
 e^{-v\cS(v\h\partial_\theta)\widetilde\psi(\theta,\h)}\right)
 \right|_{\theta=\eta}[u^r]F .
\]
Here $\partial_\theta^r$ differentiates the second exponential before evaluation at $\theta=\eta$, and $\mathcal D_{\xi'}^j$ acts on the whole product to its right. The undeformed exponentials cancel after differentiation, so at fixed $\h$-order the relevant series in $v$ are polynomials. The new disk is $\eta\,\dd\xi'$. For all other types take $[\h^{2g-2+n}]\prod_{i=1}^n U_i\,\mathbb W_n$, where $U_i$ acts in slot $i$. For $n=1$ add
\[
 [\h^{2g}]\sum_{j\ge1}\mathcal D_{\xi'}^{j-1}[v^j]
 \left(e^{-v(\cS(v\h\partial_\eta)\widetilde\psi(\eta,\h)-\psi(\eta))}
 \dd\eta\right).
\]
In this expression $\partial_\eta$ acts on the scalar argument of the deformation. Whenever $\dd\eta\not\equiv0$, exchanging the original and transformed systems shows that their exchanged forms differ only by the addition of $[\h^{2g}]\widetilde\psi(\eta,\h)\,\dd\eta$ to each one-point form, including the disk~\cite[Theorem~5.1, (68)]{Sym}.

\begin{proposition}\label{prop:shear}
For arbitrary graded input as above, the evolution $\exp(s\h W)$ induces symplectic duality on the differentiated connected forms with $\xi=x$, $\eta=p_a$ the initial slope and $\psi(\theta)=\widetilde\psi(\theta)=-s\theta$. On the fixed source use the coordinate change $x_s=x-sp_a$, or $T_s=T\exp(-s p_a(T))$. The pulled-back slope and corrected annulus are unchanged. Denote the pulled-back forms by $\Om^s$ and use $z_I=(z_j)_{j\in I}$. In the variation below the prime excludes disk factors, the splittings are ordered and $\mathrm{reg}$ means subtracting $\dd x_s(w)\dd x_s(w')/(x_s(w)-x_s(w'))^2$ from a self-contracted annulus before taking the diagonal. For stable types we have
\begin{equation}\label{eq:variation}
\begin{aligned}
 \partial_s\Om^s_{g,n}
 &=\frac12\sum_{i=1}^n\dd_i\Bigg[
 \frac{1}{(\dd x_s(z_i))^2}
 \bigg(
 \left.\Om^s_{g-1,n+1}(w,w',z_{I_i})\right|_{w=w'=z_i}^{\rm reg}\\
 &\hspace{42mm}+
 \sum_{\substack{g'+g''=g\\ I\sqcup I'=I_i}}^{\prime}
 \Om^s_{g',1+|I|}(z_i,z_I)\,
 \Om^s_{g'',1+|I'|}(z_i,z_{I'})
 \bigg)\Bigg].
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
General graded inputs in the Fock space formulation of ordinary and fully simple duality appear in~\cite[\S\S4.7--4.8, (117)--(118), proof of Theorem~4.14 and Remark~4.15]{FS}. We compare the generators to fix the sign and the two annulus conventions.

Since $\cS$ fixes linear functions, the one-point correction vanishes and
\begin{equation}\label{eq:linearslot}
 U_s=\sum_{j\ge0}s^j\mathcal D_{x_s}^{j}[u^j].
\end{equation}
Indeed the scalar factor defining $U$ reduces to $e^{-sv\theta}\partial_\theta^r e^{sv\theta}=(sv)^r$. For nonconstant $p_a$ exchange turns the shear into the addition of $-s p_a\,\dd p_a$ to the disk alone. Thus the transformations compose by addition of the parameters, as in~\cite[Proposition~5.4]{Sym}. We can compare infinitesimal generators at zero for arbitrary initial data. The passage to formal input, including the constant slope, is justified below.

On the fixed source the derivative selects $u_i^1$ at one vertex and $u_j^0$ at all others, then applies $\mathcal D_{x_i}$ and sums over $i$. After the factor $1/u_j$ at each vertex, each incident leg contributes at least one $u_j$, with its next correction two powers higher. The disk exponential starts with $1+O(u_j^3)$. Thus $i$ has two legs and each other vertex has one. Connectivity forces either a single hyperedge with two slots identified at $i$, or two hyperedges meeting there. In the first case the two legs can be interchanged, giving a factor $1/2$. In the second use ordered splittings divided by two. The legs and vertex prefactors together contribute one power of $\h$. Hence the first case has genus $g-1$ and the second has genera summing to $g$. These are precisely the terms in the first line of~\eqref{eq:cutdensity} with $S$ in place of $\mathsf A$ and with disks omitted. The conversion to a density divides the two legs at $i$ by two copies of $\dd x_s(z_i)$. In particular the expression inside $\dd_i$ in~\eqref{eq:variation} is scalar in that slot.

For a given type write $S^s$ for the density in the target coordinates and put $x_{s,i}=x_s(z_i)$. To convert the derivative to fixed target coordinates, differentiate the pullback of $S^s\prod_i\dd x_{s,i}$ at $s=0$. The arguments contribute $-p_a(T_i)D_i S^0$ in slot $i$ and its Jacobian contributes $-(D_i p_a(T_i)) S^0$. Hence the derivative relative to $\prod_i\dd x_i$ is
\[
 \left.\partial_s S^s\right|_{s=0,\,x\ {\rm fixed}}
             -\sum_i D_i\big(p_a(T_i) S^0\big).
\]
Restoring the last sum on the target gives exactly the omitted disk products. Write $p_a^s$ for the slope at fixed target and $p_a^0=p_a$. Differentiating $p_a^s(T\exp(-s p_a^0(T)))=p_a^0(T)$ gives $\partial_s p_a^s=p_a^s\partial_x p_a^s$ at fixed target, as prescribed by the disk equation. This proves equality of the generators. For the annulus the source variation is zero. For the stable forms it is~\eqref{eq:variation} at every $s$ by the group law.

For precision, the group law can first be used on the sphere with $x=\log T$, polynomial initial slope and polynomial regular primitives, including the regular part of the annulus. These give the meromorphic data of~\cite[\S3.1]{Sym}. Choose a nonconstant slope initially. The resulting identities for the linear shear use no division by $\dd p_a$ and extend to a constant slope by polynomial approximation. Formal uniqueness in $s$ now identifies the two evolutions. To pass to completed input, dilate all $T_i$ by the same parameter. The kernel $K_{ij}$ has degree zero and Euler derivatives preserve total degree. After subtracting the prescribed diagonal term, restriction and differentiation at a diagonal use only finite Taylor coefficients at each total degree. The inverse of $1-s\partial_xp_a^0$ has constant term one in marked length. Thus every fixed total degree is obtained from polynomial truncations, and its coefficients are polynomial in $s$. This also allows specialization of $s$.
\end{proof}

\section{The sphere classification}\label{sec:four}
We derive the ordering of Theorem~\ref{thm:criterion} from the first coefficients of the annulus. First, a sphere coordinate finite at the marked point can be translated and scaled to fulfill (ii), proving (i)$\Rightarrow$(ii). For (ii)$\Rightarrow$(iii), translate the reciprocal of this normalized coordinate to obtain $v(T)=1/T+\sum_{j\ge1}c_jT^j$. Fractional linear transformations preserve the sphere kernel. Thus $\dd_T\dd_S F_{0,2}=K_v-K_T$, where $\dd_T,\dd_S$ denote exterior differentiation in the two slots. Integration with both axis values zero gives
\begin{equation}\label{eq:anncoord}
 F_{0,2}(T,S)=\log\frac{v(T)-v(S)}{1/T-1/S}.
\end{equation}
Indeed the quotient inside the logarithm is the unit
\begin{equation*}
 1-\sum_{j\ge1}c_j\sum_{k=1}^j T^k S^{j+1-k}\,.
\end{equation*}
Equation~\eqref{eq:anncoord} is the Grunsky expansion~\cite[(2.3)]{Teo} with $g(z)=v(1/z)$ and Grunsky coefficients $b_{ij}=-f_{ij}$, used as a formal identity. We obtain $f_{11}=-c_1$, $f_{12}=-c_2$, $f_{13}=-c_3$ and $f_{22}=-c_3-c_1^2/2$. Consequently $H_C=0$ on the specified Zariski dense set, hence identically.

\subsection{The necessary coefficients}
For any symmetric primitive $F$ vanishing on the axes put $f_{ij}=[T^i S^j]F$ and $H=f_{22}-f_{13}+f_{11}^2/2$. Choose $c_1,c_2,c_3$ so the model $F^{\rm mod}$ in~\eqref{eq:anncoord} matches $f_{11},f_{12},f_{13}$. Then
\begin{equation*}
 F-F^{\rm mod}=H T^2 S^2+O((T,S)^5)\,,
\end{equation*}
where the error has total degree at least five. Apply a common reparametrization tangent to the identity to both \emph{corrected} bidifferentials. The model remains a sphere kernel. In the difference of the new primitives the two kernel corrections cancel, and the zero axis values fix the integration constants. Thus the difference is obtained by substitution, preserving its degree-four part. This proves invariance of $H$. In particular, Proposition~\ref{prop:shear} for $a=\boldsymbol1$ gives
\begin{equation*}
 H_{C+s\boldsymbol1\boldsymbol1^{\mathsf T}}=H_C\qquad(s\in\CC)
\end{equation*}
because $T\mapsto T\exp(-s p_a(T))$ is tangent to the identity. This allows us to subtract a constant even when the resulting entries are negative.

Setting a weight to zero deletes its vertex. Blocks with zero entries between them give additive connected series by transitivity. In this section $d_i=C_{ii}$ denotes the diagonal entry. For distinct vertices $i,j$ put $u=C_{ij}$. When a third vertex $k$ is present put $v=C_{ik}$ and $w=C_{jk}$. We claim
\begin{align}
 [b_i^2b_j^2]H_C&=\tfrac14(d_i-u)(d_i-u-1)(d_j-u)(d_j-u-1),\label{eq:hpair}\\
 [b_i^2b_jb_k]H_C&=\tfrac14(u-w)(v-w)
 \big(2(d_i-u)(d_i-v)-(d_i-u)-(d_i-v)\big).\label{eq:htriple}
\end{align}
In degree two a single initial cycle contributes $-d_i/2$ to $[b_i^2]f_{11}$ after a cut, and two initial cycles contribute $d_i^2/2$ after a join and a cut. For distinct colors $[b_i b_j]f_{11}=C_{ij}^2$. Subtract $u$ from every entry on the pair to get two independent vertices. Only the product in $f_{11}^2/2$ mixes colors, proving~\eqref{eq:hpair}. Likewise, on two disjoint pairs with internal weights $g,h$ and all four crossing weights $f$, subtract $f$ throughout. The coefficient for four distinct colors is then $(g-f)^2(h-f)^2$.

For~\eqref{eq:htriple} subtract $w$ from every entry, writing $C'=C-w\boldsymbol1\boldsymbol1^{\mathsf T}$, $A=d_i-w$, $U=u-w$ and $V=v-w$. With $l$ initial cycles, a transitive genus-zero history ending with two cycles needs $l-1$ joins and one cut by Section~\ref{sec:wordproof}. Each initial cycle $\gamma$ contributes $-1/|\gamma|$ from $\mathfrak b_{|\gamma|}(\h)$. Write $n_i$ for the color multiplicities. For a coloring $c$ and an ordered list $\tau_h=(u_h\,v_h)$, $1\le h\le l$, the weight is
\[
 \frac{(-1)^l\prod_{h=1}^l C'_{c(u_h)c(v_h)}}
  {l!\,\big(\prod_\gamma|\gamma|\big)\big(\prod_{i=1}^m n_i!\big)}\,.
\]
Multiply by $2$ for terminal lengths $(2,2)$ and by $-1$ for $(1,3)$ to obtain $f_{22}-f_{13}$. The factor two counts the two assignments of cycles to equal-length slots.

Color labels $1,2,3,4$ by $i,i,j,k$, respectively. The only possible initial permutations are the identity and $(1\,2)$. The table lists counts of transitive histories, showing rows related by $U\leftrightarrow V$ only once.
\[
\begin{array}{c|c|rr}
 \text{initial permutation}&\text{transposition product}&(1,3)&(2,2)\\ \hline
 \mathrm{id}&A^2 UV&24&24\\
 \mathrm{id}&A U^2V&72&24\\
 \mathrm{id}&U^3V&32&16\\
 \mathrm{id}&U^2V^2&56&16\\
 (1\,2)&AUV&12&12\\
 (1\,2)&U^2V&18&6
\end{array}
\]
To reproduce the table, start with the indicated permutation and its partition into cycles. At each of $l$ steps choose one of $12,13,23,14,24$, with respective weights $A,U,U,V,V$. Left multiply by this transposition and merge the two endpoint blocks if different. Retain final states with a single block and sort by cycle lengths. For instance the first row uses $12$ twice and one edge to each of $3,4$. There are $2\cdot2$ choices of those two edges and $4!/2$ orders for each, all transitive. Of the six possible pairs of positions of $12$, two are nonadjacent in cyclic order. The terminal permutation is a double transposition precisely when the edges to $3,4$ have the same endpoint in $\{1,2\}$ and the two copies of $12$ are nonadjacent, or when those endpoints differ and the two copies are adjacent. Indeed, cyclic rotation preserves the cycle type, and conjugating by $12$ exchanges the endpoints $1,2$. This gives $2\cdot2\cdot2+2\cdot4\cdot2=24$ double transpositions.

The prefactors for the identity and $(1\,2)$ are $1/48$ and $-1/24$, respectively. Their contributions to $f_{22}-f_{13}$, followed by the square term, give
\begin{equation*}
 \frac{24UV(A^2-AU-AV-UV)}{48}
 -\frac{UV(12A-6U-6V)}{24}+U^2V^2\,.
\end{equation*}
Here $U^2V^2$ comes from pairing $b_ib_j$ with $b_i b_k$ in $f_{11}^2/2$, since $C'_{jk}=0$. Factoring gives~\eqref{eq:htriple}.

One further coefficient is needed. Suppose the edges $12,23,34$ among four distinct colors have weight $g$ and the other three have weight $f$. Subtract $f$ throughout. The initial permutation must be the identity. Transitivity forces every path edge to occur, so one edge repeats. Of the twelve orders repeating the middle edge, eight end at $(2,2)$. For either repeated end edge all twelve orders end at $(1,3)$ by the same multiplication rule. Only the disjoint pair $12,34$ survives in the square term. The coefficient of the product of the four weights is therefore
\[
 \left(\frac{2\cdot8-28}{24}+1\right)(g-f)^4=\tfrac12(g-f)^4 .
\]

\subsection{Extracting the order}
View the off-diagonal entries as colors of the edges of a complete graph. Call vertex $i$ compatible with color $f$ if $d_i-f\in\{0,1\}$. Suppose $H_C=0$ identically. Each edge has a compatible endpoint by~\eqref{eq:hpair}. If $w$ differs from both $u$ and $v$, then~\eqref{eq:htriple} gives
\[
 (2(d_i-u)-1)(2(d_i-v)-1)=1 .
\]
The two integer factors are both $1$ or both $-1$. Thus $u=v$ and $i$ is compatible with that color. In particular no triangle has three colors.

Let $G_f$ have all vertices and precisely the edges of color $f$. An induced four-cycle would contradict the two-pair coefficient, taking its diagonals as the two internal edges. For an induced path $12,23,34$, the triangles $124$ and $134$ force the three nonpath edges to have one common color different from $f$. This contradicts the path coefficient.

On at least two vertices some $G_f$ is connected. Indeed this is clear for two. Delete one vertex and choose a connected color on the remainder by induction. An edge of this color from the deleted vertex suffices. Otherwise the deleted vertex sees the endpoints of each edge of that color in the same color, by the triangle condition. By connectedness all its incident edges have a common color, which connects the whole graph.

We use the universal-vertex property attributed to Wolk in~\cite[Appendix A.1]{TV}. For completeness, in a connected $G_f$ let $N[i]=\{i\}\cup\{j\ne i:C_{ij}=f\}$. If $i,j$ are adjacent, then $N[i]$ and $N[j]$ are comparable by inclusion. Otherwise a vertex in each difference together with $i,j$ would induce a four-cycle or a four-vertex path, according as those two vertices are adjacent or not. Thus the closed neighborhood of a vertex of maximum degree contains those of all its neighbors. No edge leaves this neighborhood, so connectedness makes that vertex universal. If another color occurs, an edge of that color forms a triangle with the universal vertex, forcing compatibility there. In the monochromatic case choose any compatible endpoint.

Place the chosen vertex first and remove it. All conditions pass to the remaining vertices. At step $i<m$ take $a_i$ to be the common incident color in the remaining graph and $\delta_i=d_i-a_i$ in the new order. For the last vertex, also when $m=1$, take $a_m=C_{mm}$ and $\delta_m=0$. This proves (iii)$\Rightarrow$(iv).

For $m\ge2$, reversing the order in~\eqref{eq:ordered} gives a special Gallai coloring in the sense of~\cite[\S1.1]{GPPW}. Indeed, the edges from each vertex to all earlier vertices then have a single color. Here~\eqref{eq:hpair} and~\eqref{eq:htriple} also impose the restrictions on the diagonal.

As a finite check, range over the $3^{10}=59049$ symmetric matrices of size four with entries in $\{0,1,2\}$. Testing the pair, triple and two four-vertex exclusions on every ordered list of distinct indices retains $4057$ matrices. Testing~\eqref{eq:ordered} over all $24$ permutations gives the same subset.

\subsection{Two limits of the test}\label{sec:limitscope}
For $\lambda\in\CC$, adding $\lambda TS(T-S)^2$ to the annulus primitive preserves both axis values and the entire diagonal wave. It changes $f_{22}$ by $-2\lambda$ and $f_{13}$ by $\lambda$, so $H$ changes by $-3\lambda$. In fact for any prescribed diagonal $G(T)=O(T^2)$ the Laurent series
\[
 v(T)=\frac1T-\int_0^T\frac{\exp G(u)-1}{u^2}\,\dd u
\]
has $-T^2v'(T)=\exp G(T)$. Formula~\eqref{eq:anncoord} then has the prescribed diagonal. Such a choice imposes no word evolution on higher types.

Also, vanishing for one weight vector is insufficient. Formula~\eqref{eq:anncoord} forces $f_{23}-f_{14}+f_{11}f_{12}=0$ by expansion to degree five. Let $C=2I_3$, twice the identity of size three. For one nonzero weight $b$ the one-vertex shear sends $t$ to $bT=t/(1-t)^2$, so $v=b/t-2b=1/T-bt$ gives $f_{11}=b^2$, $f_{12}=-2b^3$. Each summand satisfies both identities. By additivity of the annulus primitive $F_{0,2}$ across the three blocks, $H_C=\sum_{i<j}b_i^2 b_j^2$, which vanishes at $(1,1,a)$ with $a^2=-1/2$. Yet the degree-five expression is $\sum_{i\ne j}b_i^2(-2b_j^3)=-2(1-a)\ne0$.

\begin{proof}[Proof of the normalization in Theorem~\ref{thm:realization}]
For the $m$ equations in~\eqref{eq:principal} the Jacobian in $z_1,\ldots,z_m$ at $X=0$, $z_i=1$ is minus the identity. In~\eqref{eq:tower} we have, for $1\le i\le m$,
\[
 Z_i=\prod_{j=i}^m z_j,\qquad
 X_{i+1}=X\prod_{j=1}^m z_j^{a_{\min(i,j)}} .
\]
Indeed $X_{i+1}/X=\prod_{k=1}^i Z_k^{s_k}$, in which the exponent of $z_j$ is $\sum_{k=1}^{\min(i,j)}s_k=a_{\min(i,j)}$. Both signs give $1-z_i=b_i X_{i+1}z_i^{\delta_i}$, proving the equations on the unique branch. Conversely, starting from $(X_1,Z_1)=(X,Z)$ recover $X_{i+1}=X_i Z_i^{s_i}$, then $z_i$ by~\eqref{eq:tower} and finally $Z_{i+1}=Z_i/z_i$. All divisions are legal in the rational function field since the $z_i$ have constant term one. This recovers $t=X_{m+1}$, so $\CC(X,Z)=\CC(t)$. The nonconstant map of the smooth projective parameter sphere to the projective image is therefore birational and gives its normalization. The remaining assertions are proved in Section~\ref{sec:global}.
\end{proof}

\section{Global recursion and boundary collisions}\label{sec:global}

We construct the word differentials on the sphere of~\eqref{eq:tower}. To recover them from the final spectral data, we track regularity before and after exchanging the two coordinates. At a collision we first choose coordinates in which the incoming logarithms have equal residues.

\subsection{Construction and regularity on the sphere}

Return to the integers $a_i$ and signs $\epsilon_i$ of~\eqref{eq:tower}. For $i\in[m]$ let $(J_{[i,m]})_{jk}=\mathbf1_{\min(j,k)\ge i}$ for $j,k\in[m]$. Telescoping gives, for $C$ in~\eqref{eq:ordered},
\[
 C=\operatorname{diag}(\delta_i)+\sum_{i=1}^m s_iJ_{[i,m]},\qquad s_i=a_i-a_{i-1}.
\]
The $s_i$ may have either sign. For $j,k\in[m]$ the sum of the increments affecting entry $(j,k)$ is $\sum_{i\le\min(j,k)}s_i=a_{\min(j,k)}$. Write $T$ for the current scalar argument, $Z_*$ for the current product of Nahm variables and $(\xi,\eta)=(\log T,\log Z_*)$. Start with $T=t$, $Z_*=1$, kernel $K_t$ and zero stable forms.

For $i=m,\ldots,1$ perform the following two operations in order. First add an independent vertex $i$ with $\delta_i$ loops. This is a vertical change, meaning that $\xi$ stays fixed while $\eta$ increases by $\log R_i(T)$ with $R_i(T)=(1-\epsilon_i b_iT)^{\epsilon_i}$. Thus $Z_*$ is multiplied by $R_i(T)$. The only stable increments are
\begin{equation}\label{eq:verticalseed}
 \delta\Om_{g,1}=\beta_g\,\partial_\xi^{2g}\log R_i(T)\,\dd\xi,\qquad
 \beta_g=[w^{2g}]\cS(w)^{-1},\quad g\ge1 .
\end{equation}
Indeed connected logarithms add. By~\eqref{eq:words} and Lemma~\ref{lem:toggle} the new vertex contributes only one-point terms. Their sum, including the disk, is
\begin{equation*}
 \sum_{k\ge1}(-1)^{(k-1)\delta_i} \mathfrak b_k(\h)(b_iT)^k\,\dd\xi
 =\h^{-1}\cS(\h\partial_\xi)^{-1}\log R_i(T)\,\dd\xi\,.
\end{equation*}
The annulus retains one copy of $K_t$.

Next apply the horizontal shear $\xi_s=\xi-s\eta$ of Proposition~\ref{prop:shear} up to $s=s_i$. It replaces $T$ by $T Z_*^{-s_i}$, keeping $\eta$ and $K_t$ fixed. All current vertices are marked. The sum of all transpositions on their labels is central, so it commutes with each preceding transposition sum on a subset of the labels. The product of these evolutions therefore gives~\eqref{eq:forms} for $C$, with $T=X$, $Z_*=Z$ and disk $p\,\dd x$. This proves the annulus assertion of Theorem~\ref{thm:criterion} for every weight vector.

\begin{lemma}\label{lem:towerrational}
At every layer and for all weights, each stable differential is rational on the product of spheres. Its poles are confined to a union of divisors $t_j=c$ with fixed $c\in\PP^1$ and $j\in[n]$. It has zero residues in each slot. Its primitive vanishing whenever any slot is zero is rational.
\end{lemma}
\begin{proof}
The layer endpoints $T,Z_*$ are rational by integrality of the shear amounts. During a shear we need only $\dd\xi_s=\dd\log T-s\,\dd\log Z_*$, of residue one at zero for every $s$. The finite formula~\eqref{eq:linearslot} uses only positive derivatives of $\eta$. In a self-contraction, Taylor division after subtracting the coordinate double pole from $\dd\xi_1\dd\xi_2/(\xi_1-\xi_2)^2$ uses only $\dd\xi$ and its derivatives. Thus the formula solves~\eqref{eq:variation} rationally in $s$ and the sphere coordinates. The vertical increment~\eqref{eq:verticalseed} is rational and exact.

Inductively the only possible new mixed polar divisors are kernel diagonals. The stable output at the origin is a regular series in independent variables by cut-and-join and $T=t+O(t^2)$ after each change. Clearing denominators, the numerator therefore vanishes to the required order on each diagonal near zero, hence identically to that order along it.

Fix the shear amount and a slot $j$. Every positive power of $\mathcal D_{\xi_s}$ in that slot ends in an exterior derivative, hence has zero residue. At power zero in~\eqref{eq:linearslot}, $[u_j^0]$ requires exactly one incident leg. The graph without edges starts with $u_j^{-1}$ and its first correction has degree two. The prefactor $\dd\xi_j/(\h u_j)$ cancels the leading leg factor, leaving dependence on slot $j$ through just one input, possibly of the same type from the preceding layer. In a stable input the poles are fixed, so differentiation and confluence in the other slots preserve zero residues. For $K_t$ the same follows by differentiating its local primitive in slot $j$ with respect to the other argument, even at the moving diagonal. This argument needs no separation of poles during a shear. Partial fractions in each variable now give rational primitives. Fixing each integration constant by the value zero at $t_j=0$ preserves zero residues in the remaining slots.
\end{proof}

\paragraph{Exchange.}
Throughout the regularity argument the annulus is $K_t$ and stable forms have only fixed poles in individual slots. This holds in the tower by Lemma~\ref{lem:towerrational}. Under exchange and symplectic duality the finite graphs can introduce only kernel diagonals as mixed divisors, and these cancel in stable outputs by~\cite[Theorems~3.10(1) and~5.3(1)]{Sym}. Sphere projection and changes confined to one-point forms preserve the restriction.

Call a system regular at $Q$ if every stable form is holomorphic in each slot at $Q$ with the others general. The pole restriction gives joint holomorphy upon merging any number of regular slots. A unit differential has order zero at the point. In a coordinate $z$ vanishing at $Q$, put $\operatorname{PP}_Q(\sum_k a_kz^k\,\dd z)=\sum_{k<0}a_k z^k\,\dd z$ in the indicated slot. Equalities of principal parts mean equality modulo forms holomorphic in that slot. Write $\Om^\vee$ for the exchanged system whenever both coordinate differentials are nonzero in the function field.

When both coordinate differentials are units or both have simple poles, $\Om$ and $\Om^\vee$ are regular simultaneously~\cite[Lemma~3.4]{GTR}. At a key point, regularity of $\Om^\vee$ is equivalent to the principal-part condition of~\eqref{eq:gtrI} by~\cite[Remark~2.11 and Lemma~3.5]{GTR}. These are local statements independent of global projection. In particular, if $\dd\xi$ is a unit and $\dd\eta$ has a simple pole of residue $r\ne0$, regularity of $\Om^\vee$ implies for every stable type
\begin{equation}\label{eq:logunit}
 \operatorname{PP}_Q\Om_{g,n}=
 \mathbf1_{n=1}\operatorname{PP}_Q
 \left(\beta_g r^{-2g}\partial_\xi^{2g}\eta\,\dd\xi\right)
\end{equation}
by~\cite[Lemma~5.2, (39)]{GTR}.

Horizontal shears preserve the stable exchanged forms. A vertical change $\eta\mapsto\eta+L(\xi)$ with increments $\mathbf1_{n=1}\beta_g\partial_\xi^{2g}L\,\dd\xi$ acts on $(\eta,\xi)$ by symplectic duality with
\[
 \psi(\theta)=L(\theta),\qquad
 \widetilde\psi(\theta,\h)=\cS(\h\partial_\theta)^{-1}L(\theta).
\]
Indeed, exchanging back gives exactly the disk and one-point increments by~\cite[Theorem~5.1, (68)]{Sym}. This identity also holds for analytic germs $L$. At ordinary points a fixed order uses only finitely many Taylor coefficients of the two local primitives, the transformation and its deformation. Match these coefficients simultaneously at the finitely many arguments by polynomial interpolation, keeping the standard kernel separate. The resulting identities continue across punctured neighborhoods wherever the differential expressions are meromorphic.

\begin{lemma}\label{lem:shearregular}
Under the pole restriction above, suppose the original system is regular at $Q$, $\eta$ is holomorphic there and $\psi$ and all coefficients of $\widetilde\psi$ are analytic at $\eta(Q)$. If $\dd\xi$ and $\dd\xi'$ for $\xi'=\xi+\psi(\eta)$ are both units or both have simple poles, the transformed system is regular at $Q$.
\end{lemma}
\begin{proof}
For units all operations in~\cite[Definition~4.1]{Sym} are regular in this slot. At a pole choose a coordinate $z$ with $\xi=c\log z+\mathrm{const}$, $c\ne0$. Then $\partial_\xi=(z/c)\partial_z$ preserves analytic functions and their vanishing ideal. Every regular leg in $\mathbb W_n$ vanishes after division by $\dd\xi$. For a self-contraction the regularized kernel density is
\[
 \frac{1}{4c^2\sinh^2((\xi_1-\xi_2)/(2c))}
 -\frac{1}{(\xi_1-\xi_2)^2}+z_1z_2 H(z_1,z_2)
\]
with $H$ analytic. The first two terms together are analytic in $\xi_1-\xi_2$ at zero. All finite $\partial_{\xi_j}$ derivatives remain bounded upon confluence, including those of the last term. Thus each coefficient of the extension has at most the simple pole of the prefactor. If $F$ has at most a simple pole, $F/\dd\xi'$ is holomorphic, so every positive power of $\mathcal D_{\xi'}$ gives a holomorphic form. At order $[v^0]$ in~\cite[(43)]{Sym} the scalar factor vanishes unless $r=0$, leaving only the single-leg extraction $[u^0]$, which inherits regularity. The extra term in~\cite[(44)]{Sym} starts with a regular multiple of $\dd\eta$. The scalar derivatives of the change are taken before evaluation at $\eta$, so zeros of $\dd\eta$ cause no division.
\end{proof}

\subsection{Projection and specialization}

Assume~\eqref{eq:clean}. We prove inductively that $\dd\xi,\dd\eta$ have no common zero after each layer and that at every point the following regularity holds.
\begin{equation}\label{eq:regtable}
 \begin{array}{ll}
 \toprule
 \text{Local condition}&\text{Regular system}\\
 \midrule
 \dd\xi\text{ has a pole}&\Om\\
 \dd\xi\text{ is a unit and }\dd\eta\text{ is holomorphic}&\Om\\
 \dd\xi\text{ has a zero}&\Om^\vee\\
 \dd\xi\text{ is a unit and }\dd\eta\text{ has a pole}&\Om^\vee\\
 \bottomrule
 \end{array}
\end{equation}
Both systems are regular in the two cases of~\cite[Lemma~3.4]{GTR}. Initially $\eta=0$ and we need only the original system with zero stable terms. Each addition creates poles of $\dd\eta$ on the new fiber. The differential $\dd\xi$ retains a simple pole at the origin.

\paragraph{Vertical change away from the new fiber.}
Write $\epsilon,b$ for the current sign and weight and $L(\xi)=\epsilon\log(1-\epsilon b e^\xi)$. At a zero of $e^\xi$ we have $L=O(e^\xi)$, and at a pole $L=\epsilon\xi+\mathrm{const}+O(e^{-\xi})$. Hence~\eqref{eq:verticalseed} is holomorphic wherever $\dd\xi$ has a pole, even if the residue of $\dd\eta$ cancels. If $\dd\xi$ is a unit and $\eta$ holomorphic, regularity follows directly. At a zero of $\dd\xi$, the differential $\dd\eta$ is a unit or has a simple pole and $\dd\eta+L'(\xi)\dd\xi$ has the same behavior. A pole of $\dd\eta$ also persists when $\dd\xi$ is a unit. In both latter cases Lemma~\ref{lem:shearregular} applies on the exchanged side.

\paragraph{Vertical change on the new fiber.}
At a point of the new fiber $e^\xi=(\epsilon b)^{-1}$, the differential $\dd\xi$ is a unit, $\eta$ is holomorphic and $\Om$ is regular by~\eqref{eq:clean} and induction. Write $\eta'=\eta+L$, so $\dd\eta'$ has residue $\epsilon$. In~\eqref{eq:localJ} take $r\ge0$ external arguments and use a prime for the changed inputs. Set $D=\partial_\xi$ in this computation. The new stable one-point terms enter $\mathcal T_0$ through a single leg, contributing $u\cS(u\h D)(\cS(\h D)^{-1}-1)L$. Together with the disk increment $u(\cS(u\h D)-1)L$ and the outer $uL$ they give
\begin{equation}\label{eq:logmultiplier}
 e^{u\eta'}\mathcal W'_r
 =e^{u\eta}\mathcal W_r
 \exp\!\left(u\,\frac{\cS(u\h\partial_\xi)}
                      {\cS(\h\partial_\xi)} L\right).
\end{equation}
In the local coordinate $z=e^{\eta'/\epsilon}$ we have $\dd\eta'=\epsilon\,\dd z/z$, so $-\mathcal D_{\eta'}$ acts on $z^{-k}\dd z/z$ by $k/\epsilon$. For stable $(g,r+1)$ and $k\ge1$ the coefficient of this monomial in
\[
 \sum_{j\ge0}(-\mathcal D_{\eta'})^j
       [u^j\h^{2g-1+r}]\mathcal W'_r
 \quad\text{equals}\quad
 \Res_{z=0}\left(\left.[\h^{2g-1+r}]e^{u\eta'}\mathcal W'_r\right|_{u=k/\epsilon}\right).
\]
Indeed the extracted extension is polynomial in $u$ and the substituted exponential is $z^k$. For a formal variable $h$ we have
\begin{equation*}
 \frac{k\,\cS(kh)}{\cS(h)}
 =\frac{\sinh(kh/2)}{\sinh(h/2)}
 =\sum_{\ell=0}^{k-1}\exp((k-1-2\ell)h/2)\,.
\end{equation*}
Use $h=\h\partial_\xi$, $u=k/\epsilon$ and $\epsilon^2=1$. The last factor of~\eqref{eq:logmultiplier} becomes
\[
 \prod_{\ell=0}^{k-1}
 \left(1-\epsilon b\exp(\xi+(k-1-2\ell)\h/2)\right)
\]
because the exponential of a derivative translates its argument. This product and $e^{u\eta}\mathcal W_r$ are holomorphic coefficientwise, so all these residues vanish. At $k=0$ only $j=0$ contributes, giving the residue of the changed stable form, zero by Lemma~\ref{lem:towerrational}. Together the modes $k\ge0$ exhaust the polar part. This proves regularity after exchange by~\cite[Remark~2.11 and Lemma~3.5]{GTR}, including at the first addition.

\paragraph{Horizontal change.}
The formula $\dd\xi_s=\dd\xi-s\,\dd\eta$ excludes a new common zero. If $\dd\eta$ has a pole, the exchanged system is regular by~\eqref{eq:regtable} and the common-pole equivalence. It stays regular, even if cancellation makes $\dd\xi_s$ vanish to high order. When $\dd\xi_s$ has a pole the equivalence gives original regularity as well. If $\dd\eta$ is a unit and $\dd\xi$ holomorphic, exchanged regularity again persists and gives original regularity whenever $\dd\xi_s$ is a unit. The remaining cases are a pole of $\dd\xi$ with $\eta$ holomorphic and a unit $\dd\xi$ with $\dd\eta$ vanishing. Apply Lemma~\ref{lem:shearregular} in the original coordinates.

At the last layer~\eqref{eq:regtable} gives the principal parts~\eqref{eq:gtrI} at~\eqref{eq:keys} and regularity elsewhere. Integration against the primitive of $K_t$ reproduces each principal part by Lemma~\ref{lem:towerrational} and the Cauchy formula. There are no holomorphic one-forms on the sphere. Induction on $\chi$ therefore gives~\eqref{eq:gtr} uniquely. Subtracting $K_X$ in the annulus and integrating from zero in each slot recovers the prescribed primitives and wave~\eqref{eq:allwave}.

\paragraph{Generic weights.}
Choose nonzero weights from the innermost layer out. At each step the new fiber value must avoid the finitely many critical values and images of poles of the preceding logarithmic differential. Over the field of the preceding independent weights, reduce the maps and retain their generic degrees. Nonvanishing of leading coefficients, resultants and fiber discriminants in homogeneous coordinates gives a nonempty Zariski open set satisfying~\eqref{eq:clean}, including the test at infinity. This proves (iv) implies (i) in Theorem~\ref{thm:criterion}.

For the current functions $(T,Z_*)$ let $(A,B)=(\operatorname{ord}_Q T,\operatorname{ord}_Q Z_*)$ at a point $Q$. Here the letter $B$ denotes an integer. Call $Q$ a \emph{boundary point} if $(A,B)\ne(0,0)$ and an \emph{interior point} otherwise. A vector is primitive if $\gcd(|A|,|B|)=1$. Under~\eqref{eq:clean} every boundary vector is primitive. Initially they are $(\pm1,0)$. New points have vector $(0,\epsilon)$, while at old points vertical changes send $B$ to $B+\epsilon\min(A,0)$ and horizontal changes send $A$ to $A-s_i B$. Both operations preserve the greatest common divisor.

On a possibly smaller nonempty open set each differential has only simple zeros, with the other a unit there. At a boundary point write
\[
 \xi=A\log z+c+\alpha z+\cdots,\qquad
 \eta=B\log z+d_0+\gamma z+\cdots
\]
in a local parameter $z$. The determinant $A\gamma-B\alpha$ is nonzero at a new point since $B=\epsilon$ and $\dd\xi$ is a unit. A horizontal step preserves the determinant. In a vertical step with $A=0$ only $\gamma$ can change among these four entries. For $|A|>1$ the changes to $B,\gamma$ are either zero or the addition of $\epsilon(A,\alpha)$. If $A=1$, the linear term of $L$ is $-be^c z$. For $A=-1$ the expansion of $L-\epsilon\xi$ has linear term $-b^{-1}e^{-c}z$. These nonzero coefficients let us avoid vanishing of the determinant by excluding finitely many weights, including at zero and infinity in the first step. In particular if either logarithmic differential has no pole at a boundary point, it is a unit there.

At interior points with $\dd\xi$ a unit put $D=\dd\eta/\dd\xi$. Zeros of the new $\dd\eta$ or of the projection differential after $s_i\ne0$ correspond respectively to $c=0$ or $c=1/s_i$ in
\[
 D-\frac{be^\xi}{1-\epsilon b e^\xi}=c,\qquad
 b=\frac{D-c}{e^\xi(1+\epsilon(D-c))}.
\]
A generic value of the rational function on the right is regular. We exclude a constant value, and an identically zero denominator gives no finite solution. At old interior zeros of $\dd\xi$ the other differential stays a unit and these simple zeros persist only for $s_i=0$. This proves the assertion by induction. Thus one may generically use ordinary simple-branch residues at zeros of $\dd x$ by~\cite[Theorem~2.15 and its proof]{GTR} and~\eqref{eq:logunit} at the remaining key points.

\paragraph{Specialization.}
At fixed degree and type the word coefficients, the expansions of~\eqref{eq:tower} at zero and the inverse series are polynomial in the weights. Thus the combined answer specializes coefficientwise along every path, including at zero weights. At generic sphere arguments the stable forms also specialize rationally. The finite formulas in Lemma~\ref{lem:towerrational} divide only by functions with nonzero specialization in the function field, since $T=t+O(t^2)$ and $R_i(0)=1$ at every layer. They involve only positive derivatives of logarithms and require no inversion of $\dd p$. This completes the proof of Theorem~\ref{thm:realization}.

\subsection{Direct recursion at boundary collisions}

We next give sufficient conditions for computing the specialization directly on the limiting sphere. Consider a holomorphic family of weights $\boldsymbol b(\lambda)$ for $|\lambda|<\lambda_0$, with $\lambda_0>0$, satisfying~\eqref{eq:clean} for $0<|\lambda|<\lambda_0$. Use subscript $\lambda$ for the family and none for its limit. The boundary and interior now refer to the final pair $(X,Z)$. Assume $Z$ is nonconstant and $\dd x,\dd p$ have no common zero in the interior. Include infinity in all tests, using $1/t$ there. At each boundary point $Q$ put
\[
 (A,B)=(\operatorname{ord}_Q X,\operatorname{ord}_Q Z),\qquad
 d=\gcd(|A|,|B|),\qquad U=X^{B/d}Z^{-A/d}.
\]
The \emph{direction condition} requires that, for disjoint sufficiently small disks about the limiting boundary points, the disk about each $Q$ contain exactly $d$ boundary points of $(X_\lambda,Z_\lambda)$, each with vector $(A/d,B/d)$, for all sufficiently small $\lambda\ne0$. No boundary points may lie outside these disks. In particular none may tend to an interior point.

A sufficient test is preservation of the degrees of the reduced maps $X,Z$ and of $U$ for every limiting boundary vector. Here preservation means equality of the degree for all sufficiently small nonzero $\lambda$ with that of the limit. Indeed, for integers $j,k$, summing over all points of the sphere,
\[
 \deg(X^jZ^k)=\tfrac12\sum_Q |j\operatorname{ord}_Q X+k\operatorname{ord}_Q Z|.
\]
The argument principle gives the limiting vector as the sum of incoming vectors in each small disk. Equality of the first two degrees forces equality in both componentwise triangle inequalities and leaves no contributions outside the disks. Thus a given component cannot have opposite signs in the same disk. The order of $U$ at $Q$ is zero. Preservation of its degree forces the order of the corresponding monomial to vanish at every incoming point there. Hence all incoming vectors are collinear and point in the same direction. Primitivity gives exactly $d$ copies of $(A/d,B/d)$.

Assume the direction condition. For $d>1$ use the auxiliary coordinates
\begin{equation}\label{eq:chart}
 \begin{array}{c|ccc}
   &p_*&x_*&\rho\\ \hline
  B\ne0&p&x-(A/B)p&B/d\\
  B=0&p+x&x-(p+x)&A/d
 \end{array}
 \qquad u=\rho x_*,\qquad v=p_*/\rho .
\end{equation}
Then $e^u=U$, $\dd u$ is holomorphic at $Q$ and $\dd v$ has residue $d$. With the same combinations on the family, $\dd v_\lambda$ has residue one at each incoming point. For $B=0$ first add $x$ to $p$, preserving all stable forms. Shear horizontally by $A/B$ or $1$ according to the row of~\eqref{eq:chart}. The final rescaling preserves $p_*\,\dd x_*=v\,\dd u$ and the stable forms. Indeed for auxiliary variable $w$ in~\eqref{eq:gtrI} the new extension is the old one at $w/\rho$, and $\mathcal D_v=\rho\mathcal D_{p_*}$.

Write $\Om^*$ for the transformed system and set
\begin{equation}\label{eq:sheardiff}
 D_{Q;g,n}=\Om^*_{g,n}-\Om_{g,n}.
\end{equation}
The auxiliary change uses the finite differential transformation of Section~\ref{sec:duality} and its composition law. It requires no Taylor expansion of $p+x$ at the marked point. For stable types this difference uses only smaller complexities. In~\eqref{eq:linearslot} the term of auxiliary degree zero in every slot is the original differential. The empty graph uses only the disk. In a nonempty graph with $N$ legs on $n$ labels, positive auxiliary degree requires $N>n$ or a correction of order at least $\h^2$. Legs and prefactors supply $\h^{N-n}$ and all edge complexities are nonnegative. Equivalently, integrate~\eqref{eq:variation} from shear amount zero, computing the lower types along the shear by induction. The finite formula supplies a rational primitive, so no path through singular parameters is needed. The terminal $\dd u$ is not identically zero, by the simple zero of $X$ and $Z(0)=1$ when $B\ne0$, and by nonconstancy of $Z$ otherwise.

\begin{theorem}[Boundary collisions]\label{thm:boundary}
Let $C$ satisfy~\eqref{eq:ordered} and take a family as above satisfying~\eqref{eq:clean} away from the limit and the direction condition. Assume that $Z$ is nonconstant, that $\dd x,\dd p$ have no common zero in the interior and that every boundary point with $d>1$ satisfies (a) or (b) below. For each stable type retain~\eqref{eq:gtr} at the points of~\eqref{eq:keys} in the interior or on the primitive boundary. At each $Q$ with $d>1$, whether or not in $\mathcal Q$, prescribe the principal part as follows.

\smallskip
\noindent\textup{(a)} If $\dd u$ is a unit at $Q$, take
\begin{equation}\label{eq:unitpp}
 \operatorname{PP}_Q\Om_{g,n}
 =\operatorname{PP}_Q\left(
 \mathbf1_{n=1}\beta_g\partial_u^{2g}v\,\dd u-D_{Q;g,n}\right).
\end{equation}

\smallskip
\noindent\textup{(b)} Let $k=\operatorname{ord}_Q(U-U(Q))>1$. Require that for all sufficiently small $\lambda\ne0$ the $d$ incoming points in a disk about $Q$ be the disjoint union of $l$ complete local fibers $U_\lambda=c_j(\lambda)$, $1\le j\le l$, each with $k$ distinct points, so $d=lk$. Put
\[
 L=l\log(U-U(Q)),\qquad v^\circ=v-L
\]
and require $\dd v^\circ$ to be a unit at $Q$. For the known lower stable types set
\[
 \Om^\circ_{g,n}=\Om_{g,n}+D_{Q;g,n}
      -\mathbf1_{n=1}\beta_g\partial_u^{2g}L\,\dd u .
\]
With unstable inputs $v^\circ\dd u,K_t$, take
\begin{equation}\label{eq:fiberpp}
 \operatorname{PP}_Q\Om_{g,n}
 =\operatorname{PP}_Q\left(
 \mathcal I_{g,n}(u,v^\circ;\Om^\circ)-D_{Q;g,n}
       +\mathbf1_{n=1}\beta_g\partial_u^{2g}L\,\dd u\right).
\end{equation}

Sum the projections of these principal parts using the kernel in~\eqref{eq:gtr}, including every prescribed multiple point once. The result is the specialization in Theorem~\ref{thm:realization}. Once the family conditions have been checked, the calculation uses only limiting data.
\end{theorem}

\begin{proof}
Fix a stable type and take the remaining arguments in general position outside a small disk about the point in question. We will obtain the required principal part by subtracting forms that account for the moving poles, using exchange where the projection ramifies. Choose the boundary circle away from exceptional points of the finitely many rational expressions involved, including zeros of factors canceled upon specialization. By the rational specialization proved above, the expressions and their derivatives converge uniformly near the circle. If a remainder is holomorphic throughout the disk for all sufficiently small nonzero parameters, its limit there is holomorphic by Cauchy's formula. This also applies after exchange when the coordinate differentials used as divisors have nonzero limits in the function field.

In the interior there are no incoming boundary points. If $\dd x$ is a unit, holomorphic convergence keeps $\dd x_\lambda$ a unit on a smaller disk, so~\eqref{eq:regtable} gives original regularity there. At a zero of $\dd x$ use the unit $\dd p$ instead to obtain exchanged regularity and~\eqref{eq:gtrI}. For $d=1$ and $A\ne0$, multiply $\dd x_\lambda$ by the local coordinate difference from its sole moving pole. The product is holomorphic with nonzero limiting coefficient at the center. Thus $\dd x_\lambda$ has no zeros nearby and the original system is regular, including at the pole. For $d=1$ and $A=0$ apply the same argument to $\dd p_\lambda$ for exchanged regularity.

For $d>1$ the nearby systems still satisfy~\eqref{eq:regtable} in coordinates~\eqref{eq:chart}. The horizontal argument allows any shear amount. When $B=0$ the preliminary addition of $x$ leaves the stable forms unchanged, so original regularity persists at poles of $\dd x$ and where $\dd x$ is a unit and $\dd p$ is holomorphic. At zeros of $\dd x$, and at poles of $\dd p$ where $\dd x$ is a unit, use Lemma~\ref{lem:shearregular} on the exchanged side. Rescaling preserves the table. The residues of $\dd u_\lambda$ cancel separately at every incoming point. Thus $\dd u_\lambda$ is holomorphic in the disk, $U_\lambda$ is a holomorphic unit and both converge on smaller disks.

In case (a) shrink the disk so $\dd u_\lambda$ stays a unit. The transformed forms can have poles only at the $d$ incoming logarithms. At each,~\eqref{eq:logunit} applies with residue one. Subtracting $\mathbf1_{n=1}\beta_g\partial_{u_\lambda}^{2g}v_\lambda\,\dd u_\lambda$ leaves a holomorphic remainder throughout the disk. Pass to the limit and undo~\eqref{eq:sheardiff} to obtain~\eqref{eq:unitpp}.

In case (b) put
\[
 L_\lambda=\sum_{j=1}^l\log(U_\lambda-c_j(\lambda)),
 \qquad v^\circ_\lambda=v_\lambda-L_\lambda .
\]
Each level tends to $U(Q)$ by convergence on smaller disks. By the argument principle the number of roots of each level counted with multiplicity in a sufficiently small disk is $k$. Hence the listed roots are simple and exhaustive. At each root $\dd L_\lambda$ has residue one, so the residues in $\dd v^\circ_\lambda$ cancel individually. This differential is holomorphic and, by convergence from the boundary and the assumption on $\dd v^\circ$, a unit on a smaller disk.

At each moving logarithm $\dd u_\lambda$ is a unit. By~\eqref{eq:logunit} subtracting the one-point correction for $L_\lambda$ leaves regular stable forms, whose exchange for $(u_\lambda,v^\circ_\lambda)$ is regular as both differentials are units. At zeros of $\dd u_\lambda$ the function $L_\lambda$ is analytic in $u_\lambda$ since these zeros lie outside the chosen fibers. Thus $\dd L_\lambda$ vanishes there and $\dd v_\lambda=\dd v^\circ_\lambda$ is a unit at each such point. The exchanged system was regular by~\eqref{eq:regtable}, and Lemma~\ref{lem:shearregular} on the exchanged side preserves regularity under subtraction. Elsewhere in the disk the transformed forms and the subtraction are regular and both new differentials are units.

Thus the exchange after subtraction is regular throughout the disk. Pass to the limit by Cauchy's formula. Lemma~3.5 of~\cite{GTR} gives the principal parts before exchange in terms of $\mathcal I_{g,n}(u,v^\circ;\Om^\circ)$. Restoring the one-point correction and undoing the shear gives~\eqref{eq:fiberpp}. Induction on complexity and uniqueness of the sphere projection finish the proof.
\end{proof}

\paragraph{Necessity in case (a).}
Under the direction and interior hypotheses let $\Om^{\rm GTR}$ denote the system obtained from~\eqref{eq:gtr} at~\eqref{eq:keys} without corrections. At each point with $d>1$ satisfying (a),
\begin{equation}\label{eq:genusgap}
 \operatorname{PP}_Q(\Om_{1,1}-\Om^{\rm GTR}_{1,1})
  =\operatorname{PP}_Q\left[
    \beta_1(1-d^{-2})\partial_u^2v\,\dd u\right]\ne0 .
\end{equation}
Indeed the comparison system and its exchange satisfy~\eqref{eq:regtable} by~\cite[Theorem~3.6 and Lemma~3.4]{GTR}. The sphere kernel is canonical and the limiting differentials have no common zero. Applying~\eqref{eq:chart} again gives exchanged regularity at $Q$, now with residue $d$ in $\dd v$. Hence~\eqref{eq:logunit} supplies $d^{-2}$. The two terms $D_{Q;1,1}$ agree since they use only the disk and annulus. Since $v=d\log(u-u(Q))$ plus a holomorphic term, the difference has a double pole. Thus if every multiple point satisfies (a), the unmodified rule is exact precisely when all boundary vectors are primitive.

\paragraph{One common shear.}
We now treat arbitrary weights for $C=a\boldsymbol1\boldsymbol1^{\mathsf T}+\operatorname{diag}(\delta_i)$ with $a\in\ZZ_{\ge0}$ and $\delta_i\in\{0,1\}$, allowing $\delta_m=1$. Put $\epsilon_i=1-2\delta_i$ before absorbing any last loop into $a_m$. Add the independent vertices together and shear once by $a$. In terms of the parameter $t_{\rm old}$ of~\eqref{eq:tower} with the last loop absorbed, this gives
\begin{equation}\label{eq:common}
 t=\frac{t_{\rm old}}{1-\delta_m b_m t_{\rm old}},\qquad
 Z=\prod_{i=1}^m(1-\epsilon_i b_i t)^{\epsilon_i},\qquad X=t Z^{-a}.
\end{equation}
Indeed for $\delta_m=1$ the extra unit shear sends $t_{\rm old}$ to $t$ and $(1+b_m t)^{-1}=1-b_m t_{\rm old}$. The fractional linear change preserves the kernel. Opposite copies of a factor cancel in the disk and every increment~\eqref{eq:verticalseed}. Delete zero weights. If all factors disappear, stable forms vanish and the wave is one.

Otherwise work with the reduced list and separate repeated factors into distinct nearby factors of the same sign. This family satisfies~\eqref{eq:clean}. Indeed each new factor is simple and misses the earlier finite sites. If the last loop was absorbed, the two poles of the first logarithmic differential $\dd\log(1-b_m t_{\rm old})$ are now $\infty$ and $-1/b_m$, also avoided by the other factors. The identity $x+ap=\log t$ gives primitive vectors at zero and infinity and excludes common zeros in the interior. At a finite nonzero site of signed multiplicity $r$ the vector $(-ar,r)$ splits into $|r|$ equal primitive vectors. This verifies the direction condition, and at each multiple site $U=t$ or $1/t$, so (a) applies.

For example, for the two-by-two all-ones matrix with $b_1=b_2=1$, the vector at $t=1$ is $(-2,2)$. Here $u=\log t$, $v=2\log(1-t)$ and~\eqref{eq:keys} omits the point. Formula~\eqref{eq:genusgap} gives
\[
 \operatorname{PP}_{1}\Om_{1,1}=\frac{\dd t}{16(1-t)^2}.
\]

\begin{corollary}\label{cor:twovertices}
For every two-vertex matrix of the form~\eqref{eq:ordered}, the final-curve rules apply at all complex weights after deletion of zero weights and cancellation of opposite factors as above.
\end{corollary}
\begin{proof}
If a weight vanishes the reduced system has at most one vertex and is covered by the common shear. For $b_1 b_2\ne0$ rescale $X$ and $t$ by $b_2$, keeping their names. Put $b=b_1/b_2$ and write
\[
 C=\begin{pmatrix}a+\delta&a\\a&e\end{pmatrix},\qquad
 c=e-a,\qquad\epsilon=1-2\delta .
\]
For $c=0,1$ use~\eqref{eq:common}. Otherwise
\begin{equation}\label{eq:twoparam}
 T=t(1-t)^{-c},\qquad p_0=\log(1-t),\qquad
 Z=(1-t)(1-\epsilon b T)^\epsilon,\qquad X=T Z^{-a}.
\end{equation}
At $1$ and $\infty$ the function $T$ has zeros or poles, so the new fiber misses the old logarithms. The differential
$\dd\log T=(1+(c-1)t)\dd t/(t(1-t))$
has just one simple zero $Q=1/(1-c)$. Hence~\eqref{eq:clean} fails only at $b=\epsilon/T(Q)$, where two new points merge and all others remain simple. The vectors at $1$ and $\infty$ before the last shear are
\[
 (-c,1+\epsilon\min(-c,0)),\qquad
 (c-1,-1+\epsilon\min(c-1,0)).
\]
Both stay primitive under the last shear. No other collision occurs. A common zero in the interior would force both $\dd\log T$ and $\dd p$ to vanish, hence also $\dd p_0=-\dd t/(1-t)$, which has no zeros.

At the collision the vector is $(-2a\epsilon,2\epsilon)$, $d=k=2$, $u=\epsilon\log T$ and $v=\epsilon p$. Varying only $b$ gives a complete local fiber of $U=T^\epsilon$. Removing $\log(U-U(Q))$ gives, up to a constant, $v^\circ=p_0$ for $\epsilon=1$ and $v^\circ=-p_0+\log T$ for $\epsilon=-1$. Thus $\dd v^\circ(Q)=\epsilon\,\dd p_0(Q)\ne0$ and~\eqref{eq:fiberpp} applies.
\end{proof}

\section{Higher ramification for uniform quivers}\label{sec:bridge}
We prove the sheet rule by passing from separated logarithms to local covers of fixed degree. The same argument treats both signs in~\eqref{eq:sign}. We first construct a series whose coefficients can be continued even when a factor disappears.

\subsection{A common Schur series}\label{sec:special}
Use the power sums $\boldsymbol P$ and contents of Section~\ref{sec:wordproof}. For the second set of power sums $\boldsymbol t=(t_k)_{k\ge1}$ and the resulting Schur series we use the convention of~\cite[p.~1122, (2)]{OS}. Define
\begin{align}
 \widehat p(z)&=\cS(\h z\partial_z)^{-1}p(z)=\h\sum_{k\ge1}t_k z^k,\qquad
 \tau(\boldsymbol P)=\sum_{\lambda}s_\lambda(\boldsymbol P)s_\lambda(\boldsymbol t)q^{\kappa c(\lambda)},\label{eq:tau}\\
 t_k&=-\frac{\sum_i\epsilon_i\alpha_i^k}{k\h\,\cS(k\h)}
      =\frac{q^{k/2}}{1-q^k}\sum_i\epsilon_i\alpha_i^k .\label{eq:stimes}
\end{align}
The sum includes the empty partition. At weight $d$ in $\deg P_k=k$, homogeneity restricts the sum to $|\lambda|=d$. For a logarithm of multiplicity $r>1$, applying~\cite[(91)]{Sym} to the combined logarithm would insert $\cS(\h z\partial_z/r)^{-1}$. Keeping the factors separate as in~\eqref{eq:tau} changes the answer already at order $\h^2$. See~\cite[Sections 3.7--3.9, Remarks 3.10 and 3.12]{Log}, where the convention $-y\,\dd x$ corresponds to their coordinates $(-x,p)$ in our notation.

For positive integral $\kappa=f$, take $C=C^\delta$ as in Theorem~\ref{thm:rat}. Formula~\eqref{eq:common} identifies the sphere with~\eqref{eq:sign} under
\begin{equation}\label{eq:dictionary}
 b_i=\epsilon_i\alpha_i,\qquad T=X=(-1)^f\xx,\qquad Z=R(z),\qquad
 z=t_{\rm old}/(1-\delta_m b_m t_{\rm old}).
\end{equation}
Here $t_{\rm old}$ is the coordinate of~\eqref{eq:tower} after absorbing the last loop. We use $X_\alpha=X(z_\alpha)$ for a scalar slot, with vertex vector $\boldsymbol X^{(\alpha)}=\boldsymbol b X_\alpha$.
\begin{proposition}\label{prop:bridge}
Sending $P_w$ to $P_{|w|}\prod_{i\in w} b_i$ carries $\mathcal Z_{C^\delta}$ to $\tau$. Thus the connected derivatives of $\log\tau$ in independent directions $P_k\mapsto X_\alpha^k$ give the specialized word primitives coefficient by coefficient.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:toggle} before the common shear. The coefficient of $P_k/k$ in the projected initial exponent is
$\mathfrak b_k(\h)\sum_i(-1)^{(k-1)\delta_i}b_i^k=t_k$.
The color factor is preserved by every transposition, so the common evolution projects to ordinary cut-and-join~\eqref{eq:ordinaryW}. The Cauchy identity and the content eigenvalues give~\eqref{eq:tau}. Taking logarithms and polarizing proves the second assertion.
\end{proof}

In particular, $(-1)^{C_{ii}}b_i T=\alpha_i\xx$, which accounts for the sign in~\eqref{eq:extra}. We will identify the two constructions on these data by comparing their connected expansions. The local operators need not agree on arbitrary inputs. After cancellation, a finite zero or pole $b$ of $R$ with $r=\operatorname{ord}_b R$ has vector $(-fr,r)$. Using the linear combinations in~\eqref{eq:chart} also for $|r|=1$, its regular first coordinate is $\operatorname{sgn}(r)\log z$ up to a constant. The local-sheet description instead fixes $L$ or $1/L$, of local degree $|r|$. At infinity the vector $(f d_\infty-1,-d_\infty)$ is primitive. Its first component vanishes precisely for $f=d_\infty=1$.

\begin{proposition}\label{lem:kp}
For every $n\ge1$ and all weights and framings the recursion of Section~\ref{sec:rule} for~\eqref{eq:sign}, with the regularization~\eqref{eq:unst}, satisfies the germ identity
\begin{equation}\label{eq:connected}
 \sum_{g\ge0}\h^{\chi(g,n)}\widetilde\Om_{g,n}
 =\sum_{k_1,\ldots,k_n\ge1}
 \left.\frac{\partial^n\log\tau}{\partial P_{k_1}\cdots\partial P_{k_n}}\right|_{\boldsymbol P=0}
 \prod_{i=1}^n\dd(X_i^{k_i})\,.
\end{equation}
\end{proposition}

We call the right side the connected expansion and prove the identity first for generic parameters, then for all nonresonant parameters and finally at resonance in Section~\ref{sec:rat}. Restoring $K_X$ in the annulus will give equality of the two constructions in all independent slots at $\kappa=f$.

Work first with~$U,V$ coprime, of fixed degrees, normalized at zero. Put~$K=\deg U+\deg V$ and assume~$K>0$. We call parameters generic here when the following conditions hold. All finite zeros and poles of~$R$ are simple, $\kappa\ne0$, $\kappa d_\infty\ne1$, all zeros of~$\dd p,\dd x$ are simple, $\dd p$ is nonzero at zero and, when~$d_\infty=0$, also at infinity.

\begin{lemma}\label{lem:generic}
Generic data form a dense open set. There the connected expansion equals the left side of~\eqref{eq:connected} for the simple recursion.
\end{lemma}
\begin{proof}
The tangent map on the polynomial coefficients
\begin{equation}\label{eq:tangent}
 (\dot U,\dot V)\longmapsto V\dot U-U\dot V
\end{equation}
is an isomorphism onto the polynomials of degree at most~$K$ with zero constant term. Indeed the variations vanish at zero and have the original degree bounds. Coprimality forces any element of the kernel to be a common scalar variation, necessarily zero, and both dimensions are~$K$.

Write~$c_i$ for the distinct finite zeros and poles of~$R$, carrying signs~$\epsilon_i$. The condition at zero is~$\sum_i\epsilon_i/c_i\ne0$. At infinity the expansion in~$s=1/z$ is~$\dd p=(-d_\infty/s-\sum_i\epsilon_i c_i+O(s))\dd s$, giving a further nontrivial open condition if~$d_\infty=0$. To see simplicity of its other zeros, fix all but~$c_1$ and write~$p'=\epsilon_1/(z-c_1)+H(z)$. If~$H=0$ there are no finite zeros. Otherwise every finite zero off the poles satisfies~$c_1=z+\epsilon_1/H(z)$. A nonconstant rational function has only finitely many critical values, and a constant one is avoided for generic~$c_1$. This proves the assertion for~$\dd p$. For~$\dd x$ the equation~$zp'=1/\kappa$ is treated by varying~$\kappa$, since~$zp'$ has poles. These exclusions are algebraic after clearing denominators.

Let $x^\dagger=\log z$. For the four pairs $(x,p)$, $(p,x)$, $(p,x^\dagger)$ and $(x^\dagger,p)$ the first differential has simple zeros, and the second is regular and nonzero at those zeros. Indeed at a zero of $\dd x$ we have $p'=1/(\kappa z)$, while at a zero of $\dd p$ we have $\dd x=\dd x^\dagger=\dd z/z$. The generic conditions exclude exceptional zeros at zero and infinity. Every pole of $\dd p$ is also a pole of $\dd x$, including infinity when $d_\infty\ne0$. Thus no extra logarithmic projection occurs for the pair $(x,p)$~\cite[Definitions 2.6--2.8]{Sym}.

Use Family II of~\cite[Theorem 5.5]{BDKS} in the formulation of~\cite[(86)--(87), (91), Theorem 6.9, Corollary 6.10 and Table 1]{Sym}. Take the linear function $\theta\mapsto\kappa\theta$, the logarithm coefficients $\epsilon_i$ and the constant rational part fixed by $p(0)=0$. Both required functions are nonconstant. Evenness of $\cS$ gives~\eqref{eq:stimes} for either sign. Positive orders of $\widehat p$ are rational with possible poles only at the finite logarithms by Euler differentiation, as required in~\cite[Definition 1.4]{BDKS}. At a simple point the external recursion theorem gives symmetric forms. Its kernel is the one in~\eqref{eq:simple} below. To compare it with~\eqref{eq:rec}, proceed by induction on $\chi$. The input forms already agree and are symmetric, beginning with $B$. The two-sheet residue can therefore be averaged under the involution as in~\eqref{eq:simple}. This step uses no symmetry of the output of~\eqref{eq:rec}. Equations (45)--(49) and (93)--(95) of~\cite{Sym} then give the connected expansion. In~\cite[(10)--(13), (17)]{BDKS} the $n$ derivatives of $\log\tau(\boldsymbol P/\h)$ supply $\h^{-n}$, giving grading $2g-2+n$ for the unscaled derivatives. The mixed derivative in~\cite[(46)]{Sym} excludes $K_X$. The full annulus includes it by~\cite[(95)]{Sym} and~\cite[(17)]{BDKS}, so differentiation gives exactly the regularization in~\eqref{eq:connected}. Both $\dd x,\dd p$ are global. We need only the germ of $X$.

In~\cite[(45)]{Sym} and~\cite[(10)]{BDKS} we read $i-j$ as column minus row. For a sign check let $\pi_j=[z^j]p$. The partitions $(2)$ and $(1,1)$ give $[\h^{-1}P_2]\log\tau=(\pi_2+\kappa\pi_1^2)/2$, the coefficient of $X^2$ in $\int_0^z p\,\dd x$ since $z=X+\kappa\pi_1X^2+O(X^3)$.
\end{proof}

For concrete data satisfying these genericity conditions in the uniform case $N>1$, delete zero weights and take the others distinct and positive. Call these data split and order the zeros of $R$ as $0<c_1<\cdots<c_M$.

\begin{lemma}\label{lem:roots}
For split data all~$M$ roots of~$Q$ are simple zeros of~$\dd x$ and~$\dd p$ is regular and nonzero there.
\end{lemma}
\begin{proof}
A simple root of~$R$ cannot be a root of~$Q$. Off these roots the equation is~$\mathcal V(z)=1/f$, where
\[
 \mathcal V(z)=zR'(z)/R(z)=\sum_{i=1}^M\frac{z}{z-c_i}\,,\qquad
 \mathcal V'(z)=-\sum_{i=1}^M\frac{c_i}{(z-c_i)^2}\,.
\]
On the negative half-line~$\mathcal V$ decreases from~$M$ to~$0$, and in each successive interval between roots from~$+\infty$ to~$-\infty$. As~$M>1/f$, this gives~$M$ simple solutions. At each, $\dd p=\dd z/(fz)$.
The derivative $p'=\sum_i(z-c_i)^{-1}$ decreases from $+\infty$ to $-\infty$ on each intervening interval, accounting for all $M-1$ zeros of $\dd p$. Neither differential has a zero at infinity.
\end{proof}

\subsection{Local covers through collisions}\label{sec:collision}
Assume $K>0$, $\kappa\ne0$ and $\kappa d_\infty\ne1$. In the uniform case the splitting proposal of~\cite[Theorem 4.3 and Remark 4.4]{Weller} suggests taking $P_1=z$, $P_2=R^f$, with coordinates $x$ and $\log z=x+fp$. For $f>1$ even separated factors give multiple poles of $P_1/P_2$, outside the simple-pole hypothesis there. We verify the degree and admissibility of the local covers directly.

\begin{proposition}\label{prop:limit}
At fixed reduced degrees the stable outputs of~\eqref{eq:rec} are symmetric rational forms with zero residues and poles only at roots of $Q_0$. They depend jointly holomorphically on the parameters and on the arguments away from these roots, including at infinity.
\end{proposition}
\begin{proof}
Use the coefficients of $U,V$ and $\kappa$ as parameters $\theta$ near a central value $\theta^0$. We verify~\cite[Definitions 5.1 and 5.5, Lemma 5.6 and Theorem 5.9]{BBC}. The degree of $Q_0$ is $K$ throughout. At an ordinary critical point varying~$\kappa$ gives~$\partial_\kappa Q_0=-UV/\kappa\ne0$. At a multiple zero~$b$ of~$U$ vary~$U$ in the direction~$z(z-b)$, permissible because~$\deg U\ge2$. The derivative of~$Q_0(b)$ is~$-\kappa b^2 V(b)\ne0$. At a multiple zero of~$V$ interchange the two polynomials and reverse the sign. This proves smoothness of the relative critical locus.

\emph{Local covers.}
About each central root $b$ take a small disc with fixed $\log z$, with closures disjoint and avoiding zero. Indicate varying maps by a subscript $\theta$. Use the same target $|v|<\delta$ for every disc. The constants $C_+,C_-,C_O\in\CC$ in the relative forms below will be chosen to distinguish points of each fiber.
\begin{equation}\label{eq:atlas}
\begin{array}{c|c|c}
 \text{central site}&v&\eta_\theta\\ \hline
 U(b)=0&L_\theta&(C_+-\log z)\,\dd v/v\\
 V(b)=0&1/L_\theta&(C_-+\log z)\,\dd v/v\\
 U(b)V(b)\ne0&\log L_\theta-\log L_{\theta^0}(b)&(C_O-\log z)\,\dd v
\end{array}
\end{equation}
The maps $v$ are jointly holomorphic after shrinking the discs and the parameter domain. Their derivatives in the first two rows are
\[
 \partial_z L=-\frac{z^{-1/\kappa}Q_0}{\kappa z V^2},\qquad
 \partial_z(1/L)=\frac{z^{1/\kappa}Q_0}{\kappa z U^2}.
\]
In the third row $\dd\log L=-\dd x/\kappa$. Thus the critical points in every row are exactly the nearby roots of $Q_0$ with their multiplicities. The sheet differences agree with~\eqref{eq:rec} by addition of base forms, also when a critical point moves off $v=0$. Use $B$ between all discs.

Restrict each disc to the inverse image in it of~$|v|<\delta$. At~$\theta^0$ the degree at~$b$ is~$r_b$. Choose the discs first so the central maps have no other zeros or critical points on their closures, then take~$2\delta$ smaller than the minimum modulus on their boundaries. For a sufficiently small complex parameter polydisc, Rouch\'e's theorem applied to each map minus any target value fixes the degrees, counted with multiplicity. The boundaries stay outside the target, giving proper maps over it. Each component maps properly and openly onto the disc, so contains a preimage of zero. There are only finitely many components. Applying the same argument to the derivatives confines the critical points to fixed smaller neighborhoods with~$|v|<\delta/2$. This accounts for all~$K$ roots of the varying $Q_0$ with multiplicity. In particular the ramification locus is proper over the parameter polydisc. The total source is open in a disjoint union of products and projects submersively to that polydisc. The relative meromorphic forms have discrete zeros and poles on each fiber and~$B$ has just its prescribed diagonal double pole. This verifies the family conditions in~\cite[Definitions 2.2 and 5.1]{BBC}.

\emph{Admissibility and separation.}
Choose~$C_O,K_0$ so~$0<|C_O-\log z|<K_0$ on the ordinary discs, and choose~$C_\pm$ so the moduli of~$C_+-\log z$ and~$C_-+\log z$ on their respective discs range over disjoint intervals above~$\delta K_0$. This is possible by boundedness. At a point of local degree~$r$ over~$v_0$ write~$v-v_0=\xi^r$ and~$\eta_\theta=\sum_{\ell\ge\bar s}\tau_\ell\xi^\ell\dd\xi/\xi$ with~$\tau_{\bar s}\ne0$. For~$r>1$ let~$s$ be the first exponent not divisible by~$r$ with nonzero coefficient. At ramified points the types~$(r,s,\bar s)$ are
\[
 (r,1,0)\quad\text{in the first two rows over zero},\qquad
 (r,r+1,r)\quad\text{elsewhere}.
\]
Indeed the chosen constant plus or minus~$\log z$ has a nonzero constant and a nonzero linear term in~$\xi$. Both types satisfy~$\gcd(r,s)=1$, $1\le s\le r+1$, $r\equiv\pm1\bmod s$ and~$\bar s\in\{s-1,s\}$, the local conditions of~\cite[Definitions 2.4 and 2.6]{BBC}.

The ratio $\nu=\bar s/r$ is zero or one, also at unramified points. At $\nu=0$ the leading coefficient $\tau_{\bar s}/r$ is $C_\pm\mp\log z$. At $\nu=1$ it is $(C_\pm\mp\log z)/v_0$ or $C_O-\log z$. At fixed ratio in one fiber the bounds separate the rows, and within one row equality implies equality of the points by exponentiation. This proves separation on unramified fibers by~\cite[Lemma 3.15]{BBC}. On branch fibers equal ratios have reduced denominator one, so the same distinction proves nonresonance in~\cite[Definition 3.11]{BBC}. For two distinct points of a fiber ordered by~$\nu_1\le\nu_2$, put~$r_*=\max(r_1,r_2)$ for their local degrees. If~$\nu_1=0$ or~$r_*=1$, then~$\nu_1\le1/r_*$, condition (C-ii) of~\cite[Theorem 3.14]{BBC}. Otherwise both ratios are~$1$ and condition (C-i) holds with the integer~$1$ since~$1\le r_*-1$. Thus the local recursion can be summed over the whole fiber, the remaining requirement of Definition~5.5 there.

\emph{Identification and extension.}
By~\cite[Theorems 2.18 and 5.9]{BBC} the chart recursion gives symmetric stable forms varying holomorphically away from ramification. To identify it with the ordered rule, induct on~$\chi$. The initial~$B$ and its primitive agree, the prime in~\eqref{eq:partition} removes every term containing~$\Om_{0,1}$, and the sheet differences agree by~\eqref{eq:atlas}. Every other input is of lower complexity and agrees by induction, in any ordering. This identifies each residue and proves independence of the chosen ordering.

At simple ordinary points the stable recursion is locally that of Eynard and Orantin~\cite[(4-1), (4-3), (4-7)--(4-9)]{EO} with their coordinates~$(x_{\rm EO},y_{\rm EO})=(x,-p)$. Their zero disk input in the products corresponds to the prime in~\eqref{eq:partition}. Average the summand in~\eqref{eq:rec} with its pullback under the local involution~$\sigma$. The residue is unchanged, the denominator reverses sign and the two primitives subtract. The resulting kernel multiplying~$\cW_g(\{w,\sigma w\};\zz)$ is
\begin{equation}\label{eq:simple}
 \frac{\int_w^{\sigma w} B(\zext,\cdot)}
 {2(p(\sigma w)-p(w))\,\dd x(w)}\,.
\end{equation}

For the pole location compare~\cite[Theorem 4.2]{EO} in the simple case. In each residue only finitely many Taylor coefficients of~$\mathcal K_b$ and of external copies of~$B$ enter. Every block contains an internal point so no copy of~$B$ joins two external slots. In the external variable~$\zext$ the contributing coefficients are multiples of~$\dd \zext/(\zext-b)^j$ with~$j\ge2$. Induction thus extends each stable form to a finite sum of products of such one-forms, allowing all current roots~$b$ of~$Q_0$. They have rational primitives, zero residues, no diagonal poles and are regular at infinity. Symmetry extends by rationality.

Finally, enclose the central critical points in small fixed circles in the chart domains containing all nearby critical points in their interiors. For any one-form~$F$ of the stated kind and finite~$\zext$ outside the circles, the residue theorem gives
\[
 F(\zext)=\sum_\gamma\frac{1}{2\pi\mathrm i}\oint_\gamma
       \frac{\dd \zext}{\zext-w}F(w)
\]
with positive orientations. Near infinity subtract~$\dd \zext/\zext$ from the kernel, which leaves the integral unchanged since the residues vanish. Applying the formula in every variable transfers joint holomorphy on products of circles to their exterior, including infinity. The circles can be arbitrarily small. Locally in parameter space~$E$ can therefore be taken on a fixed path avoiding these discs, and its value is path independent by the rational primitives.
\end{proof}

\subsection{Polynomial continuation and reconstruction}\label{sec:poly}

For simple ramification the numerical pole bounds are classical. In the basis of~\cite[(4.7), Proposition 4.1 and (4.21)]{Eyn} the pole orders are~$2d_i+2$ with~$\sum_i d_i\le3g-3+n$. This gives the total bound below, and the single-variable bound~$6g-4+2n$ is also recorded in~\cite[Proposition 9 and the following remark]{BE}. We include an elementary proof to track what survives when taking a polynomial identity in all the parameters.

\begin{lemma}\label{lem:poles}
For the generic data of Lemma~\ref{lem:generic}, with $\cA$ the root set of $Q_0$, every stable~$\Om_{g,n}$ is a sum of scalar multiples of products
\[
 \prod_{i=1}^n\frac{\dd z_i}{(z_i-b_i)^{j_i}}\,,\qquad
 b_i\in\cA\,,\quad j_i\ge2\,,\quad
 \sum_{i=1}^n j_i\le T_{g,n}:=6g-6+4n\,.
\]
\end{lemma}
\begin{proof}
Use induction on~$\chi$ in~\eqref{eq:rec}, with one distinguished output variable~$\zext$ and~$n-1$ other external variables. At a simple point~$b$ there are just two internal slots~$w,\sigma w$. Before multiplying by the kernel a term is either one form of type~$(g-1,n+1)$ or a product of two forms whose genera sum to~$g$ and arities sum to~$n+1$. Count~$B$ with~$T_{0,2}=2$. In either case the sum of the input bounds is~$T_{g,n}-2$.

Choose a product from the inductive expansion of each stable input. Let~$I$ be the sum of its internal pole exponents over all such inputs and~$J$ the sum of the external ones. If the input is~$B(w,\sigma w)$, which occurs only for~$(g,n)=(1,1)$, take~$I=2$, $J=0$ since this pullback has a double pole. Let~$e$ count the factors~$B$ joining an internal and an external slot. Thus
\[
 I+J+2e\le T_{g,n}-2\,.
\]
In the coordinate~$s=w-b$ the internal pole order apart from those~$e$ factors is at most~$I$, since~$\sigma w-b$ has a simple zero. In each external~$B$, the Taylor term of order~$k_i\ge0$ in~$s$ has external pole order at most~$k_i+2$. This follows by expanding the double pole, also after substituting~$\sigma w$ and its derivative. The term of order~$j\ge1$ in~$\mathcal K_b(\zext,w)$ has pole order~$j+1$ in~$\zext$. All these external exponents are at least two.

The denominator in~\eqref{eq:rec} has a zero of order two, since~$\dd x$ has a simple zero and~$p(\sigma w)-p(w)$ has a nonzero linear term. The residue therefore requires~$j+\sum_i k_i\le I+1$. The sum of the output pole exponents is at most
\[
 J+(j+1)+\sum_{i=1}^e(k_i+2)\le J+I+2+2e\le T_{g,n}\,.
\]
This includes the initial steps with only copies of~$B$.
\end{proof}

Denote the coefficient of $\h^{\chi(g,n)}$ on the right of~\eqref{eq:connected} by $\cand_{g,n}$, adding back $K_X$ only for $(g,n)=(0,2)$. Proposition~\ref{prop:candidate} below shows that $\cand_{0,2}=B$.

\begin{proposition}\label{prop:candidate}
For every parameter the signed connected expansion has the grading and unstable terms of~\eqref{eq:connected}. The stable coefficients $\cand_{g,n}$ are symmetric rational forms with zero residues satisfying the denominator, degree and homogeneity assertions of Theorem~\ref{thm:rat}. They are unchanged by cancellation or deletion of zero weights.
\end{proposition}
\begin{proof}
First treat the original~$m$ weights as independent. Put~$D_0=\sum_i k_i$ for a derivative in~\eqref{eq:connected}. At~$\boldsymbol P=0$ it uses total partition weight~$D_0$ in the logarithm expansion. Every term has at most~$D_0$ factors~$t_k$, each starting at worst with~$\h^{-1}$. The dependence on~$\kappa$ here comes entirely from exponentials~$\exp(\h\kappa c(\lambda))$. Thus the coefficient at~$\h^\chi$ in this derivative has degree at most~$\chi+D_0$ in~$\kappa$, with a negative bound meaning zero. Its weight degree is~$D_0$. In slot~$i$ the remaining factor at~$z_i^{\ell_i}\dd z_i$ is
\[
 (\ell_i+1)[z_i^{\ell_i+1-k_i}]\exp(-\kappa k_i p(z_i))\,.
\]
This expression is zero unless $1\le k_i\le\ell_i+1$, so only finitely many derivatives contribute to any fixed monomial. When nonzero it has weight degree~$\ell_i+1-k_i$ and framing degree at most that number, since~$p(0)=0$. Hence each Taylor and Laurent coefficient is polynomial in the parameters over~$\mathbb Q$. This gives~\eqref{eq:kdegree} even after multiplication by the clearing polynomial, since~$[z^j]Q$ has weight degree~$j$ and framing degree at most~$j$ when nonzero.

The unwanted Laurent powers and discrepancies in the two initial forms vanish identically by Lemma~\ref{lem:generic}. Indeed $p(0)=0$ and the regularized annulus is the mixed derivative of $\log((z_1-z_2)/(X_1-X_2))$, the logarithm of a unit. For the stable types each other pole exponent is at least two, so Lemma~\ref{lem:poles} bounds any one by $T_{g,n}-2(n-1)=b_{g,n}$. On the generic set, multiplication by $\prod_i Q(z_i)^{b_{g,n}}$ removes all finite poles. Regularity of a differential at infinity gives degree at most $m b_{g,n}-2$ in each argument of the remaining numerator. Each Taylor coefficient outside this box is a polynomial in the weights and framing that vanishes on a dense open set. It therefore vanishes identically. Since $Q(0)=1$, division by the clearing polynomial recovers the original germ at every specialization. The weight count above gives degree $n+|\boldsymbol\ell|$ in the weights at exponent $\boldsymbol\ell$. Permuting equal signs preserves the data, and the derivatives are symmetric in the slots.

Both the power sums and~$p$ are unchanged by deleting zero weights and cancelling a positive and a negative factor at the same location. Thus the germs, hence the rational forms, agree with those obtained for the reduced list. When it is empty~$\tau=1$ and the stable forms vanish. In particular no pole at a cancelled factor needs to be retained. For each finite zero of $Q_0$ in the reduced data take a small circle enclosing it and no other zero. If $Q_0$ is constant, there are no finite poles to check. The rational expressions converge uniformly on this circle from generic parameters, with the other arguments fixed and generic. The integral is zero before taking the limit, hence the residue vanishes. The global residue theorem gives the same conclusion at infinity. Off resonance~$\deg Q_0=K$ guarantees regularity there by the reduced numerator bound.
\end{proof}

\begin{lemma}\label{lem:atlasrat}
Off resonance the stable coefficients $\cand_{g,n}$ equal the outputs of the stated recursion at every weight and framing.
\end{lemma}
\begin{proof}
For $\kappa\ne0$ and $K>0$, both sides vary holomorphically off the moving roots at fixed reduced degrees, by Propositions~\ref{prop:limit} and~\ref{prop:candidate}. Agreement on the dense open set of Lemma~\ref{lem:generic} extends by continuity to the entire nonresonant domain. If $K=0$ both vanish.

At~$\kappa=0$, $X=z$ and the ordinary Cauchy identity~\cite[p.~3, before (5)]{Dual} gives~$\log\tau=\sum_{k\ge1}P_k t_k/k$. Hence~\eqref{eq:connected} reduces to~\eqref{eq:log} with the signed~$p$ and vanishing regularized annulus. Its positive-genus primitives are multiples of~$D^{2g-1}p$, regular at both endpoints since~$D p=zR'/R$ is regular there.
\end{proof}

\paragraph{The one-factor exception.} Let~$N=1$ in the uniform family with nonzero weight~$a$. The only simple pole of~$\dd p$ at which~$\dd x$ has no pole is~$X=-1/a$, or~$z=\infty$, and the residue of~$\dd p$ there is~$-1$. The logarithmic projection of~\cite[(5)--(6)]{Sym} therefore takes the principal part of~$\cS(-\h D)^{-1}p\,\dd x$ at positive even orders. Since~$\cS$ is even this yields~\eqref{eq:log}. In detail, for~$g\ge1$ the forms are constant multiples of~$\dd(D^{2g-1}p)$, rational with their only possible pole at~$X=-1/a$. Indeed~$D p=-aX/(1+aX)$ is regular at~$X=0,\infty$ and~$D$ preserves that regularity. These exact forms have no residues and are determined by their principal parts on the sphere. There are no branch residues. In particular~$\Om_{1,1}=a\,\dd z/24$ has no primitive finite at~$z=\infty$. The annulus~\eqref{eq:unst} vanishes since~$X$ is a M\"obius map.

Here $t_k=a^k \mathfrak b_k(\h)$. Lemma~\ref{lem:toggle} and homogeneity give $\log\tau=\sum_{k\ge1}(-1)^{k-1}P_k t_k/k$. Higher derivatives vanish and the first gives
\[
 \sum_{k\ge1}(-1)^{k-1}t_k X^k\dd x
 =\h^{-1}\cS(\h D)^{-1}p\,\dd x .
\]
Thus~\eqref{eq:connected} holds also for $N=1$. The resonance argument in Section~\ref{sec:rat} will show that the same answer comes from~\eqref{eq:inftyrec}.

\begin{proof}[Proof of Theorem~\ref{thm:poly} and the wave from zero]
The preceding cases cover every uniform quiver, including the empty reduced list. Proposition~\ref{prop:candidate} proves Theorem~\ref{thm:poly}. Integrate~\eqref{eq:connected} from zero in the independent slots. Each primitive vanishes on every coordinate hyperplane, so Proposition~\ref{prop:bridge} gives exactly $F_{g,n}$ in~\eqref{eq:forms}. In~\eqref{eq:allwave} put $C_{ij}=f$, $b_i=\alpha_i$ and $T=X=(-1)^f\xx$. This gives~\eqref{eq:main}. Substitution of $q^{(f-1)/2}\xx$ and extraction of the weight monomial give~\eqref{eq:multi}.
\end{proof}

To reconstruct~$\Om_{g,n}$, extract the coefficient of~$\h^{\chi(g,n)}\prod_i\dd z_i$ on the right of~\eqref{eq:connected} and truncate its Taylor series to the box~$0\le\ell_i\le m b_{g,n}-2$. Multiply by the denominator from~\eqref{eq:bound} and discard all terms outside the box. No discarded input term can enter the box under polynomial multiplication. The result is exactly~$A_{g,n}$. In particular the derivatives of~$\log\tau$ with~$k_i\le m b_{g,n}-1$ suffice.

\paragraph{An attained bound.}
Take~$m=1$, $f=2$ and~$\alpha_1=1$. For~$(g,n)=(1,1)$ the bounds are four for the pole order and two for the numerator degree. The only zero of~$\dd x$ is~$-1$, with involution~$w\mapsto1/w$. Substituting in~\eqref{eq:simple} and multiplying by~$B(w,1/w)$ gives
\[
 \frac{\dd \zext\,\dd w}{2(1+w)^2\log(-w)(\zext-1/w)(\zext-w)}\,.
\]
With~$s=1+w$, use~$1/\log(1-s)=-1/s+1/2+s/12+O(s^2)$ and~$(\zext-1/w)(\zext-w)=(\zext+1)^2+\zext s^2+O(s^3)$. The residue gives
\[
 \Om_{1,1}(\zext)=\frac{1+14\zext+\zext^2}{24(1+\zext)^4}\,\dd \zext
 =\frac{1+10\zext-45\zext^2+O(\zext^3)}{24}\,\dd \zext\,.
\]
This recovers the one-form in~\cite[(5.14)]{LNPS} after~$t=1-\zext$. The numerator is nonzero at~$\zext=-1$, so both bounds are attained. Multiplying the displayed Taylor polynomial by~$(1+\zext)^4$ and keeping terms through~$\zext^2$ recovers the numerator.

\subsection{Changing the integration endpoint}\label{sec:shift}

Assume $K>0$ and $\kappa\ne0$ off resonance. A change of primitives can translate a wave function, as in Norbury's string-equation argument~\cite[Proposition 2.4]{Nor}. We compute the translation for~$E=\int_\infty^0$, including the disk and annulus terms. Integrating the mixed derivative used in Section~\ref{sec:poly} gives
\begin{equation}\label{eq:ann}
 \frac12 H_{0,2}=-\frac12\log X'(z)+\log\frac{X}{z}\,.
\end{equation}
Indeed, from~$\log((z_1-z_2)/(X_1-X_2))$ subtract the values on both axes, add the value at the origin and then take the diagonal.

For a differential~$W$ in~$n$ variables define
\begin{equation*}
 \cD_i W=\dd_{z_i}\left(\frac{W}{\dd x(z_i)}\right),\qquad
 \cD^{(n)}=\sum_{i=1}^n\cD_i\,.
\end{equation*}
Division contracts the indicated slot with the vector field dual to~$\dd x$. In the local~$X$-coordinate this field is~$D=X\partial_X$. In the~$z$-coordinate it is~$(zUV/Q_0)\partial_z$. Thus in any coordinate~$s$ where this field is~$v(s)\partial_s$ we have~$\cD_i(h(s)\dd s)=(v(s)h(s))'\dd s$, with the derivative taken in~$s$ and all other slots fixed.

\begin{lemma}\label{lem:string}
For~$(g,n)$ stable or~$(g,n)=(0,2)$ one has
\begin{equation}\label{eq:string}
 E\Om_{g,n+1}=\kappa\cD^{(n)}\Om_{g,n}\,,
\end{equation}
where~$E$ acts in the first slot and the remaining slots are indexed from~$1$ to~$n$.
\end{lemma}

\begin{proof}
First take generic parameters with critical set $\cA$. Fix generic distinct external points~$\zz$. Write~$W(w,w^\prime)=\cW_g(\{w,w^\prime\};\zz)$, symmetric in the two internal slots. At each~$a\in\cA$ use its local involution~$\sigma$. Since~$E B(\cdot,w)=\dd w/w$ and~$\log(\sigma w)-\log w=\kappa(p(\sigma w)-p(w))$ locally, integration of~\eqref{eq:simple} yields
\begin{equation}\label{eq:trace1}
 E\Om_{g,n+1}=\frac{\kappa}{2}\sum_a\Res_{w=a}
                  \frac{W(w,\sigma w)}{\dd x(w)}\,.
\end{equation}
The path can be taken outside small discs about the zeros, so integration commutes with each residue. In the integrated kernel the primitive from $w$ to $\sigma w$ gives $\log(\sigma w)-\log w$. Cancelling the difference of $p$ leaves the factor $\kappa/2$.

In a coordinate~$\xi$ with~$x-x(a)=\xi^2/2$, the sum of a stable form and its pullback by~$\xi\mapsto-\xi$ in one slot is~$O(\xi)\dd\xi$ there. This is the linear loop equation~\cite[Definition 1.2 and Theorem 1.5]{BDKS} for the simple recursion. Indeed, in a coordinate reversed by the involution the primitive difference in~\eqref{eq:simple} selects odd powers $j$ in the internal variable. The standard double pole gives principal parts proportional to $\dd\xi/\xi^{j+1}$ in the output coordinate. These cancel in the invariant sum, whose regular part starts with $\xi\,\dd\xi$. The same estimate holds for~$B$ with the other slot away from the disc by Taylor expansion. No factor~$B(w,w^\prime)$ occurs in~$W$, since that would require~$(g,n)=(1,0)$. In particular there is no pole on the internal diagonal. Taking the sum in both slots and then putting~$w^\prime=w$ gives
\begin{equation*}
 W(w,w)+2W(w,\sigma w)+W(\sigma w,\sigma w)
 =O(\xi^2)(\dd\xi)^2\,.
\end{equation*}
Indeed in the two-variable Laurent series the two sums retain only odd powers in each coefficient of~$\dd\xi_1\,\dd\xi_2$, and the linear equations exclude negative odd powers. Dividing by~$\dd x$ and using invariance of residues under~$\sigma$ replaces~$W(w,\sigma w)$ by~$-W(w,w)$ in~\eqref{eq:trace1}.

The ratio~$W(w,w)/\dd x(w)$ is a global rational one-form in~$w$. Outside the zeros of~$\dd x$, only factors~$B(w,z_i)$ can give poles. For each~$i$ these occur in two assignments of the internal slots, each leaving~$\Om_{g,n}(w,\zz_{\widehat i})$ in the other factor, where~$\widehat i$ means omission of~$z_i$. Each assignment contributes
\begin{equation*}
 \Res_{w=z_i}\frac{B(w,z_i)\Om_{g,n}(w,\zz_{\widehat i})}{\dd x(w)}
 =\cD_i\Om_{g,n}(\zz)\,.
\end{equation*}
The two assignments cancel the factor $1/2$ in~\eqref{eq:trace1}. Moving the residues to $z_i$ changes the sign once more, giving~\eqref{eq:string} with the positive sign.

At fixed reduced degrees the forms vary holomorphically along locally fixed paths for $E$ by Proposition~\ref{prop:limit}. The right side also varies holomorphically near generic external points. Density gives the identity for every parameter under consideration, then rationality extends it in all external slots.
\end{proof}

\begin{lemma}\label{lem:iterate}
Let~$r\ge1$, $k\ge0$ and~$g\ge0$ be integers with~$2g-2+r+k>0$. With~$D=X\partial_X$ on the diagonal,
\begin{equation}\label{eq:iterate}
 A^r E^k\Om_{g,r+k}= \kappa^k D^k H_{g,r}\,.
\end{equation}
\end{lemma}
\begin{proof}
The vector field dual to~$\dd x$ vanishes at~$0$ and~$\infty$ since both are simple poles of~$\dd x$. Consequently~$E\cD_i W=0$ when integrating slot~$i$ of a differential regular at those endpoints. Indeed~$v h$ vanishes there, and~$(v h)^\prime$ remains regular. Thus every positive power of~$\cD_i$ gives zero after integration in that slot. The operators in the other slots commute with~$E$. Repeated application of Lemma~\ref{lem:string} therefore gives~$E^k\Om_{g,r+k}=\kappa^k(\cD^{(r)})^k\Om_{g,r}$ as long as we stop at a stable pair or at~$(0,2)$. At each reduction the integrated slot is regular at both endpoints for generic values of the other arguments, including for~$B$.

For~$(g,r)=(0,2)$ we have~$k\ge1$. The kernel~$\dd X_1\dd X_2/(X_1-X_2)^2$ removed in~\eqref{eq:unst} is invariant under simultaneous scaling of~$X_1,X_2$, so~$\cD^{(2)}$ kills it. Thus we may use the regularized bidifferential in the last expression. For~$(g,r)=(0,1)$ we have~$k\ge2$. Stop first at~$B$ and use
\begin{equation*}
 E B=\frac{\dd z}{z}=\dd x+\kappa\,\dd p\,,\qquad
 \cD^{(1)}\dd x=0\,,\qquad \cD^{(1)}\Om_{0,1}=\dd p\,.
\end{equation*}
Applying the last~$E$ gives~$\kappa^{k-1}(\cD^{(1)})^{k-1}(\dd x+\kappa\,\dd p)=\kappa^k(\cD^{(1)})^k\Om_{0,1}$. These operations on~$B$ use its rational primitive off the diagonal.

It remains to integrate the regular germs in the~$r$ slots. For each slot, integration of~$\cD_i$ gives its upper boundary value, the lower one vanishing by the zero of the vector field. Equivalently this applies~$X_i\partial_{X_i}$ to the primitive in that slot. The sum becomes~$D$ upon restriction to the diagonal by the chain rule. Iteration gives~\eqref{eq:iterate}.
\end{proof}

\begin{proof}[Endpoint transformation and completion of Theorem~\ref{thm:main}]

Expand~$(A+E)^n$ on the stable forms. Symmetry gives the binomial coefficients and the term with no~$A$ is removed by definition of~$K_{g,n}$. By Lemma~\ref{lem:iterate},
\begin{align*}
 \sum_{2g-2+n>0}\frac{\h^{2g-2+n}}{n!}K_{g,n}
 &=\sum_{\substack{g,k\ge0,\ r\ge1\\2g-2+r+k>0}}
 \frac{\h^{2g-2+r}}{r!}\frac{(\kappa\h D)^k}{k!}H_{g,r}\\
 &=\log\Psi_{\epsilon,\kappa}(q^\kappa X)-\frac{H_{0,1}}{\h}-\kappa p-\frac12 H_{0,2}\,.
\end{align*}
The omitted triples $(g,r,k)$ satisfy $2g-2+r+k\le0$ with $r\ge1$. They are $(0,1,0)$, $(0,1,1)$ and $(0,2,0)$, giving the three subtractions in the last line. Here~$DH_{0,1}=p$, and~$\exp(\kappa\h D)$ acts on~$X^j$ by multiplication by~$q^{\kappa j}$. All rearrangements are finite at fixed~$\h$-order. Since~$\log(X/z)=-\kappa p$, equation~\eqref{eq:ann} gives~$\kappa p+H_{0,2}/2=-\frac12\log X'(z)$. The exponential in~\eqref{eq:inf} therefore equals $\Psi_{\epsilon,\kappa}(q^\kappa X)$. This holds also for $R=1$ by vanishing and for $\kappa=0$ since $X'=1$ and every nonzero stable term has one slot, with $K_{g,1}=H_{g,1}$. In the uniform case $N>1$, restoring $\xx^{1/2}$ and using~\eqref{eq:main} proves~\eqref{eq:lnps}.
\end{proof}

\section{Rational spectral curves and quantum curves}\label{sec:rat}
\subsection{Passage through resonance}

Suppose~$\kappa d_\infty=1$. Work throughout with the reduced degrees. We prove that the rational forms~$\cand_{g,n}$ constructed from the Schur series satisfy the recursion including~\eqref{eq:inftyrec}. This uses the local comparison theorem of~\cite[Theorem 2.15]{GTR} at simple points, together with the rational dependence established above. In particular, no condition on the order of the zero of~$\dd x$ at infinity will be imposed.

\begin{lemma}\label{lem:finite}
At resonance, for stable $(g,n+1)$, the principal part of $\cand_{g,n+1}$ at each finite root of $Q_0$ in the first slot is the corresponding summand of~\eqref{eq:rec} evaluated with the lower forms $\cand_{g^\prime,n^\prime}$, including $B$.
\end{lemma}
\begin{proof}
It suffices to treat one root~$b$ of~$Q_0$ at a time. Put~$h=\operatorname{ord}_b Q_0$. We first find a path to nonresonant parameters preserving this root and its exact order. At a logarithmic point simply vary~$\kappa$ with~$U,V$ fixed. At an ordinary point write~$K=\deg U+\deg V$. The leading coefficient in degree~$K$ of~$Q_0$ vanishes, so~$h\le K-1$. Keep~$b$ fixed and impose
\[
 x'(b)=\cdots=x^{(h)}(b)=0\,.
\]
Under coefficient variations the infinitesimal change of~$p$ is~$(V\dot U-U\dot V)/(UV)$. By~\eqref{eq:tangent}, its numerator can be any polynomial of degree at most~$K$ vanishing at zero. Prescribing the Taylor coefficients at~$b$ through degree~$h$ and the value zero at the distinct point~$0$ requires degree at most~$h+1$. As~$U(b)V(b)\ne0$, we can prescribe the entire Taylor expansion of the variation of~$p$ through order~$h$ at~$b$. Thus the displayed equations have full rank in the polynomial coefficients at fixed~$\kappa\ne0$. The holomorphic implicit function theorem gives the required path as~$\kappa$ varies. The next derivative stays nonzero and the polynomials remain coprime of the same degrees.

Along either path, the local projection ($L$ or $1/L$ as appropriate) minus its value at~$b$ factors as~$(z-b)^{h+1}$ times a holomorphic unit. Choosing a local root of this unit gives holomorphically varying sheets. Use a small fixed contour around~$b$ for the residue, with the first external argument on a larger concentric circle and all other arguments generic. The lower forms evaluated on the sheets converge uniformly on the contour by their polynomial denominators. Distinct sheet arguments remain distinct on it, and the leading nonzero terms of their one-form differences persist. Hence the single residue converges. For nonresonant data the difference between the full answer and this residue has no principal part at~$b$, since every other summand in the first variable has its poles at its own center. The Laurent coefficients on the larger circle pass to the limit, proving the assertion.
\end{proof}

\begin{lemma}\label{lem:inftygtr}
For stable~$(g,n+1)$ at resonance, $\cand_{g,n+1}$ and the expression~$\mathcal I_{g,n+1}$ computed from the lower forms have identical principal parts at infinity in their first variable.
\end{lemma}
\begin{proof}
Fix generic finite external arguments. Use~$s=1/w$ at infinity and choose a small closed disc about~$s=0$. There~$\dd p$ has only a simple pole at the center and no zeros, since~$d_\infty\ne0$. Shrink the disc so~$\dd x$ has no zeros in it except possibly at the center. Approach the parameters through generic nonresonant data of the same reduced degrees. There are still no zeros of~$\dd p$ in this disc. The only zeros of~$\dd x$ inside for the approximating data are simple, and~$\dd x$ has a simple pole at the center.

For these generic parameters the difference~$\cand_{g,n+1}-\mathcal I_{g,n+1}$ is holomorphic at every simple zero in the disc by~\cite[Theorem 2.15 and Remark 6.5]{GTR}. Indeed the generic stable forms are the simple recursion forms. The comparison uses local primitives on disjoint neighborhoods of the simple zeros, with the same~$B$ and with the additive coordinates there given by~$x,p$. The expressions~\eqref{eq:localT}--\eqref{eq:gtrI} use derivatives of the primitives and the regularized diagonal, so continue away from these neighborhoods. No other poles can occur in the punctured disc, by the formulas and our choice of external arguments.

At the center itself the approximating~$\cand_{g,n+1}$ are regular. We check the same for~$\mathcal I_{g,n+1}$ before taking the limit. Choose a local coordinate~$v$ in which~$x=c_0\log v+\mathrm{const}$ with~$c_0\ne0$, by absorbing the regular part into~$v$. Then~$\partial_x=c_0^{-1}v\partial_v$. The positive derivatives of~$p$ are regular, and so are the terms from stable forms after division by~$\dd x$ in the internal slots. The only diagonal issue is the subtracted two-point term. After division by~$\dd x_1\dd x_2$ it is, up to a holomorphic term, given by
\[
 c_0^{-2}\left(\frac{e^t}{(e^t-1)^2}-\frac1{t^2}\right),
 \qquad t=\log(v_1/v_2)\,.
\]
The bracket is regular at~$t=0$, and the two Euler derivatives act on it as~$\partial_t$ and~$-\partial_t$. Thus all required diagonal evaluations are regular at the center. Each coefficient of~$\mathcal W_n$ has at most the simple pole of~$\dd x$. A first application of~$\mathcal D_p$ removes it since~$\dd p$ also has a simple pole. Further applications preserve regularity.

On the boundary, the polynomial denominators give uniform convergence of~$\cand_{g,n+1}$, all lower forms and their derivatives on compact neighborhoods, with the diagonal subtraction handled before evaluation. The local expressions use finitely many such derivatives at each fixed order, and both~$\dd x$ and~$\dd p$ are nonzero and regular there. Thus the difference converges uniformly on the boundary. For every $j\ge1$ its coefficient of $s^{-j}\dd s$ is the contour integral of the difference times $s^{j-1}/(2\pi\mathrm i)$. These integrals vanish before passage to the limit and hence also at resonance.
\end{proof}

The residue~\eqref{eq:inftyrec} projects to the indicated principal part. Indeed in the reciprocal coordinate the sphere kernel is again the standard double pole, and each summand of~\eqref{eq:gtrI} is exact in the first slot. The finite and infinite principal parts therefore determine~$\cand_{g,n+1}$ uniquely, since a holomorphic one-form on the sphere vanishes. Starting with~$B$, Lemmas~\ref{lem:finite} and~\ref{lem:inftygtr} identify the ordered recursion by induction on complexity. This argument uses generalized recursion at infinity only. A multiple finite logarithm is treated by its local covering, including when both logarithmic differentials have a pole there.

\paragraph{Why the second endpoint is excluded.}
For a function~$H$ put~$\partial_p H=\dd H/\dd p$. Let~$\widetilde B_{\rm diag}$ be the diagonal of~$B-\dd x_1\dd x_2/(x_1-x_2)^2$, a quadratic differential. The first terms of~\eqref{eq:gtrI} are~\cite[Example 2.13, (14), (16)]{GTR}
\begin{equation}\label{eq:firstgtr}
 \mathcal I_{0,3}=\dd_w\frac{B(w,z_1)B(w,z_2)}{\dd x\,\dd p}\,,\qquad
 \mathcal I_{1,1}=\dd_w\left(\frac{\widetilde B_{\rm diag}}{2\,\dd x\,\dd p}
       -\frac1{24}\partial_p^2\partial_x p\right).
\end{equation}
At resonance write~$\dd x=c s^{r-1}(1+O(s))\dd s$ for~$s=1/w$, $r\ge1$, $c\ne0$. Then~$\dd p=(-d_\infty/s+O(1))\dd s$. Taylor expansion of the subtracted kernel gives
\[
 \frac{\widetilde B_{\rm diag}}{(\dd s)^2}
 =-\frac16\left(\frac{x'''}{x'}-\frac32\left(\frac{x''}{x'}\right)^2\right)
 =\frac{r^2-1}{12s^2}+O(s^{-1})
\]
with derivatives in~$s$. In the primitive of~$\mathcal I_{1,1}$ the two coefficients of~$s^{-r}$ are therefore~$-(r^2-1)/(24c d_\infty)$ and~$r^2/(24c d_\infty)$, the second since~$\partial_p$ acts to leading order as~$-s\partial_s/d_\infty$. Their sum is nonzero. Hence a primitive of~$\Om_{1,1}$ has leading term~$s^{-r}/(24c d_\infty)$ and cannot be evaluated at infinity.

For example, let~$R=1-z^3$ and~$\kappa=1/3$. Here~$Q_0=1$ and~$\dd x=s^2\dd s/(1-s^3)$, $\dd p=-3\dd s/(s(1-s^3))$. In~\eqref{eq:firstgtr} the primitive of~$\mathcal I_{0,3}$ has principal part~$-\dd z_1\dd z_2/(3s)$, since~$B(w,z_i)=-\dd s\,\dd z_i/(1-s z_i)^2$. There are no finite residues, so
\[
 \Om_{0,3}(w,z_1,z_2)=-\tfrac13\dd w\,\dd z_1\,\dd z_2\,.
\]
Thus a one-point correction alone would miss even a genus-zero form.

This completes the proof of Proposition~\ref{lem:kp} and therefore the pole and degree assertions in Theorem~\ref{thm:rat}.

\paragraph{Finite interpolation in the framing.}
For fixed signs, weights and stable~$(g,n)$, every coefficient of the cleared numerator has framing degree at most~$D_*=\chi(g,n)+n(m b_{g,n}-1)$ by~\eqref{eq:kdegree} and the degree box. Consequently it suffices to run the finite-point recursion at~$D_*+1$ distinct nonresonant nonzero framings, clear the corresponding denominators, and interpolate the numerator in~$\kappa$. Dividing by the denominator at the target framing gives the stable form even at resonance, where the direct local rule uses~\eqref{eq:inftyrec}.

\subsection{Principal specialization and operator ordering}
\begin{proof}[Completion of Theorem~\ref{thm:rat}]
For $\kappa=f$ a positive integer, Proposition~\ref{prop:bridge} and~\eqref{eq:connected} identify all word primitives in independent slots as in the uniform case. Since $(-1)^{C_{ii}}b_i T=\alpha_i\xx$, Theorem~\ref{thm:wave} gives~\eqref{eq:extra}. Each extra loop removes a half-unit from the shift at that vertex.

For any $\kappa$, integrate~\eqref{eq:connected} and set $X_i=X$. Summing with $1/n!$ gives $\Psi_{\epsilon,\kappa}(X)=\tau((X^k)_{k\ge1})$ by Taylor expansion of the connected logarithm. At degree $d$ only $\sum_i k_i=d$ and $n\le d$ occur.

At~$P_k=X^k$ we have~$h_j=X^j$ for~$j\ge0$. In a determinant with at least two rows the first row is~$X^{\lambda_1-\lambda_2+1}$ times the second. Hence the only nonempty partitions left are rows~$(d)$ of content~$d(d-1)/2$. To evaluate the other Schur function use the series $G$ of Section~\ref{sec:wordproof}, with $[s^d]G(s)=1/(q;q)_d$. Equation~\eqref{eq:stimes} gives
\begin{equation}\label{eq:framing}
 \Psi_{\epsilon,\kappa}(X)
 =\sum_{d\ge0}q^{\kappa d(d-1)/2}X^d
 [s^d]\prod_{i=1}^m G(q^{1/2}\alpha_i s)^{\epsilon_i}\,.
\end{equation}
If~$H=1/G$, then~$(1-s)H(qs)=H(s)$, so~$[s^l]H(s)=(-1)^l q^{l(l-1)/2}/(q;q)_l$. For a dimension vector~$\boldsymbol d$ with~$d=|\boldsymbol d|$, its contribution to the coefficient of~$X^d$ is
\begin{equation}\label{eq:row}
 (-1)^{\sum_i\delta_i d_i}
 q^{(\kappa d(d-1)+d+\sum_i\delta_i d_i(d_i-1))/2}
 \prod_i\frac{\alpha_i^{d_i}}{(q;q)_{d_i}}\,.
\end{equation}

For $\kappa=f$, grouping the linear and quadratic powers and using $d_i^2\equiv d_i\bmod2$ checks the shifts in~\eqref{eq:extra} directly.

For the operator, the product in~\eqref{eq:framing}, evaluated at~$s=X$, is annihilated by~$R_+(q^{1/2}X)-R_-(q^{1/2}X)\shift$ by the equation for~$G$. Conjugate by the invertible coefficientwise multiplier~$X^d\mapsto q^{\kappa d(d-1)/2} X^d$. It fixes $\shift$. The ratio of its multipliers in degrees $d+1$ and $d$ is $q^{\kappa d}$, so conjugation sends multiplication by $X$ to $X\shift^\kappa$. This gives~\eqref{eq:oprat}, in particular the position of the last~$\shift$. Since both polynomials have constant term one, the unknown coefficient of degree~$d\ge1$ has multiplier~$1-q^d$, invertible over~$\CC((\h))$. This proves uniqueness even when there are common factors.
\end{proof}

For the uniform quiver let $\shift$ act in $\xx$ by the same dilation, extended to half-integral powers by $\shift\xx^{1/2}=q^{1/2}\xx^{1/2}\shift$. The following gives the weighted operators of~\cite[(3.64), (3.66), (5.49)]{LNPS}.

\begin{corollary}\label{cor:quantum}
Let~$\Phi_*(\xx)=\xx^{1/2}\Psi_{\wt}(q^f(-1)^f\xx)$ for any weights. Then
\begin{align*}
 \big(R((-1)^f q^{f/2}\xx\shift^f)-\shift\big)P_{\wt}(\xx)&=0\,,\\
 \big(R((-1)^f q^{(f+1)/2}\xx\shift^f)-q^{-1/2}\shift\big)\Phi_*(\xx)&=0\,.
\end{align*}
These solutions are unique in~$\CC((\h))[[\xx]]$ and~$\xx^{1/2}\CC((\h))[[\xx]]$, respectively, with leading coefficients one at exponents zero and~$1/2$. For~$N>1$, $\Phi_*=\Phi_{\wt}$.
\end{corollary}
\begin{proof}

In~\eqref{eq:oprat} take all signs positive, $\kappa=f$ and $X=(-1)^f q^{(f-1)/2}\xx$. Equation~\eqref{eq:main} yields the first operator. Now $\Phi_*(\xx)=\xx^{1/2}P_{\wt}(q^{(f+1)/2}\xx)$. Dilate by $q^{(f+1)/2}$ and conjugate by multiplication by $\xx^{1/2}$, which sends $\shift$ to $q^{-1/2}\shift$. This gives the second operator. In each case the dilation and conjugation preserve uniqueness by~\eqref{eq:oprat}.
\end{proof}

\paragraph{Relation to strip geometries.}
The signed logarithms in~\eqref{eq:stimes} also occur in the strip calculation of Banerjee and Hock~\cite[(2.12)--(2.15), (2.26), Section 3.1]{BH}. To compare ordinary local kernels take~$\kappa\ne0$ and~$V$ nonconstant. Write~$z=bt$ for a root~$b$ of~$V$. In their (2.13)--(2.14) take the rational factor~$V(bt)/U(bt)$, whose numerator contains~$1-t$, and set their framing plus one equal to~$-1/\kappa$. Up to constants their coordinates are then~$x/\kappa$ and~$\log z=x+\kappa p$. This is a change of spectral coordinates, possibly with a nonintegral framing. It preserves the differences of the one-forms on ordinary local fibers. Equations~\eqref{eq:extra} and~\eqref{eq:framing} specify the normalization and vertex variables used here. For distinct logarithms compare also~\cite[Section 4.3.5, (4.13)--(4.15)]{HS}. The local collision prescription and the treatment of infinity above are needed to justify specialization of the recursive construction.

\section{Arbitrary symmetric quivers and discriminant recursion}\label{sec:general}
We return to the independent vertex variables of~\eqref{eq:nahm}. We first describe the Taylor coefficients at a common argument and the continuation of the primitives in independent arguments. Appendix~\ref{sec:matrix} proves both assertions by evaluating the word evolution on matrices. We then use the Taylor bounds to recover diagonal values by residues.

\subsection{Taylor coefficients and the logarithmic cover}
Allow complex symmetric transposition weights $C$ as in Section~\ref{sec:wordproof}. Write $X(y)$ for the column $\boldsymbol X(y)$, $I_m$ for the identity matrix, and $p_i=\log(1-y_i)$ with $p_i(0)=0$. When we vary $C$, polynomiality in $C$ means polynomiality in its independent entries $C_{ij}$ for $i\le j$.

\begin{proposition}\label{prop:jets}
Take a stable type $(g,n)$ and an integer $\ell\ge0$, or take $(g,n)=(0,2)$ and $\ell>0$. In independent variables $v_i^\alpha$ for $1\le i\le m$, $1\le\alpha\le n$, let $A$ be any Taylor coefficient of total degree $\ell$ at $v=0$ of
\begin{equation*}
 F^C_{g,n}\big((X_i(y)e^{v_i^1})_i,\ldots,(X_i(y)e^{v_i^n})_i\big)\,.
\end{equation*}
For $b=3\chi+2\ell$ one has
\begin{equation*}
 \Delta_C^b A\in\mathbb Q[C_{ij}\ (i\leq j),y_1,\ldots,y_m],
 \qquad \deg_{y_i}(\Delta_C^b A)\leq b\quad(1\leq i\leq m)\,.
\end{equation*}
In particular, $\Delta_C^{3\chi}B^C_{g,n}$ is polynomial in the transposition weights $C_{ij}$ and in $y$, of degree at most $3\chi$ in each~$y_i$, for every stable type.
\end{proposition}

For each argument $a$ take independent coordinates $p^a=(p_i^a)_{i=1}^m$ on the logarithmic cover and write $z_i^a=e^{p_i^a}$, $y_i^a=1-z_i^a$. For two arguments $a,b$ the same coordinate $y_i^a=y_i^b$ arises from distinct logarithms precisely on the loci
\begin{equation}\label{eq:matrixcollision}
 p_i^a-p_i^b\in 2\pi\mathrm i\,(\ZZ\setminus\{0\})\,.
\end{equation}

For each ordered pair $a,b$ put
\begin{equation}\label{eq:matrixAB}
 d=p^a-p^b,\qquad D_d=\operatorname{diag}_i d_i,\qquad
 B_*=\operatorname{diag}_i(Cd)_i,\qquad A_*=B_*-D_d C\,.
\end{equation}
Define
\begin{equation}\label{eq:matrixJ}
 J_{ab}=e^{-B_*}
 -\left(\int_0^1 e^{-(1-v)B_*} C e^{-v A_*}\,\dd v\right)
   \operatorname{diag}_i\left(\frac{d_i y_i^b}{y_i^a-y_i^b}\right).
\end{equation}
At $d_i=0$ the last diagonal factor has limit $-y_i^a e^{-p_i^a}$. In particular
\begin{equation*}
 J_{aa}=I_m+C\operatorname{diag}_i(y_i^a e^{-p_i^a}),\qquad
 \det J_{aa}=\Delta_C(y^a)\exp\left(-\sum_i p_i^a\right).
\end{equation*}
Define $\widetilde J_{ab}=J_{ab}\operatorname{diag}_i((y_i^a-y_i^b)/d_i)$, using $-e^{p_i^a}$ for the multiplier at $d_i=0$. In~\eqref{eq:matrixJ} this cancels the denominator of the last diagonal matrix, so $\widetilde J_{ab}$ is entire.

\begin{proposition}\label{prop:logs}
For $\chi>0$ the germ of $F^C_{g,n}(X(y^1),\ldots,X(y^n))$ at the origin extends uniquely to a meromorphic function of $(p^1,\ldots,p^n)\in\CC^{mn}$. Its polar set is contained in the union of~\eqref{eq:matrixcollision} and the loci $\det\widetilde J_{ab}=0$ over all $1\le a,b\le n$. It is jointly holomorphic near every common point $p^1=\cdots=p^n=p$ with $\Delta_C(1-e^p)\ne0$.
\end{proposition}

\paragraph{The annulus determinant.}
For two arguments write $F=F^C_{0,2}(X(y^a),X(y^b))$. The two-row calculation at the end of Appendix~\ref{sec:matrixargs} gives the germ identity
\begin{equation}\label{eq:matrixannlog}
 F=-\tfrac12\log(\det J_{ab}\det J_{ba})
     -\tfrac12\sum_i C_{ii}(p_i^a+p_i^b)\,.
\end{equation}
The logarithm vanishes at the origin. Thus $\dd_a\dd_b F$ is meromorphic on the logarithmic cover independently of the branches of the logarithms, since differentiating a logarithm gives the quotient of a differential by its argument. Here $\dd_a$ and $\dd_b$ act in their respective slots.

In the rest of this calculation let $R=\operatorname{diag}_i(y_i^a/y_i^b)$ denote a color matrix of ratios, and put $R_1=e^{-B_*}R$. At generic arguments one obtains
\begin{equation}\label{eq:annmatrix}
\begin{aligned}
 J_{ab}&=(R_1-e^{-A_*^{\mathsf T}})(R-I_m)^{-1},\\
 e^{-F}&=\exp\left(\operatorname{tr}B_*+\sum_i C_{ii}p_i^b\right)
         \frac{\det(R_1-e^{-A_*})}{\det(R-I_m)}\,,
\end{aligned}
\end{equation}
where $\operatorname{tr}$ denotes the color trace. For the first identity use $B_*-A_*=D_d C$ to get
\[
 \frac{\dd}{\dd v}\big(e^{vB_*}e^{-vA_*}\big)
 =D_d e^{vB_*}C e^{-vA_*}.
\]
In~\eqref{eq:matrixJ} the last diagonal factor is $D_d(R-I_m)^{-1}$. Integrating the derivative and using $D_d^{-1}A_*D_d=A_*^{\mathsf T}$ gives the claimed formula. Interchanging $a,b$ inverts $R,R_1$ and negates $A_*,B_*$. Factoring the inverses out of the resulting determinants gives
\begin{equation*}
 \det J_{ba}=\exp\big(\operatorname{tr}(A_*+B_*)\big)\det J_{ab}\,.
\end{equation*}
Substitute this into~\eqref{eq:matrixannlog} and use $\operatorname{tr}A_*=\operatorname{tr}B_*-\sum_i C_{ii}d_i$. The unit constant term fixes the square root, and transposition leaves $\det(R_1-e^{-A_*})$ unchanged. This gives the second identity. At coincident arguments use~\eqref{eq:matrixJ} to take the limit on the same branch.

\subsection{Algebraicity of the annulus}\label{sec:annalgebra}

In this subsection $C$ is a symmetric integer matrix. We call a differential algebraic in given coordinates if its coefficients are algebraic over the field of rational functions of those coordinates. The determinant~\eqref{eq:annmatrix} gives different tests according to whether one keeps all vertex variables or restricts them to an equal-weight section.

\paragraph{Equal row sums and equal weights.}

Assume $C\boldsymbol1=\kappa\boldsymbol1$. Take $z_i^a=t$ and $z_i^b=s$ for all colors, with $t,s$ near one. Set $X_\rho(t)=(1-t)t^{-\rho}$ for $\rho\in\mathbb R$, using $\log 1=0$. The vertex variables on this section are $X_\kappa(t)$ and $X_\kappa(s)$. In~\eqref{eq:matrixAB} we have
\begin{equation*}
 B_*=\kappa\log(t/s)I_m,\qquad
 A_*=(\kappa I_m-C)\log(t/s)\,.
\end{equation*}
Since $R$ is scalar, diagonalizing $C$ in~\eqref{eq:annmatrix} gives
\begin{equation*}
 e^{-F}=(ts)^{\operatorname{tr} C}
 \prod_{\rho\in\operatorname{Spec} C}
 \frac{X_\rho(t)-X_\rho(s)}{s-t}\,,
\end{equation*}
where eigenvalues are counted with multiplicity. Indeed, the factor from an eigendirection in the determinant ratio is $(t/s)^{-\kappa}t^\rho (X_\rho(t)-X_\rho(s))/(s-t)$. Taking mixed derivatives yields
\begin{equation}\label{eq:annspec}
 \dd_t\dd_s F=
 \left(\frac{m}{(t-s)^2}
 -\sum_{\rho\in\operatorname{Spec} C}
 \frac{X_\rho'(t)X_\rho'(s)}{(X_\rho(t)-X_\rho(s))^2}\right)\dd t\,\dd s\,.
\end{equation}
The Cauchy term in~\eqref{eq:forms} is the pullback by $X_\kappa$ and is rational.

\begin{proposition}\label{prop:spectral}
For a symmetric integer matrix with constant row sum, the full annulus differential at equal unit weights is algebraic in $t,s$ if and only if every eigenvalue is integral. It is then rational. Otherwise it has infinitely many branches.
\end{proposition}

\begin{proof}
Each integral eigenvalue contributes a rational term. Remove these terms and $m/(t-s)^2$ from the coefficient in~\eqref{eq:annspec}. All remaining eigenvalues are real by symmetry and irrational by the rational root theorem. If any remain, let $r>0$ be their smallest absolute value and let $m_+,m_-$ be the multiplicities of $r,-r$. Fix generic $s\in(0,1)$. As $t$ tends to zero in a sector about the positive real axis, the leading term of the remaining coefficient is
\begin{equation*}
 r t^{r-1}\left(m_+ X'_r(s)-m_-\,\frac{X'_{-r}(s)}{X_{-r}(s)^2}\right).
\end{equation*}
Indeed $X_r(t)\sim t^{-r}$ and $X_{-r}(t)\sim t^r$, while larger absolute values give higher exponents. The bracket is asymptotic to $-r(m_++m_-)s^{-r-1}$ at $s=0$ and is generically nonzero. After any fixed integer number $j$ of turns about $t=0$, the leading coefficient acquires the factor $e^{2\pi\mathrm i jr}$. These factors are all distinct. Algebraic functions have only finitely many local branches.
\end{proof}

\paragraph{A pentagon.}
Take $C=I_5+\operatorname{Adj}(C_5)$, with $C_5$ the cycle graph on five vertices. Each vertex has one loop and each adjacent pair has one arrow in each direction. The eigenvalues $1+2\cos(2\pi j/5)$ for $0\leq j<5$ are $3,1+r,1+r,-r,-r$ with $r=(\sqrt5-1)/2$. The row sum is three. The principal branch has the rational parametrization
\begin{equation*}
 X=(1-t)t^{-3},\qquad \prod_i z_i=t^5\,.
\end{equation*}
The shift in~\eqref{eq:allwave} reduces to the common sign $\xi_i=-X$. Nevertheless the mixed annulus differential has infinitely many branches by Proposition~\ref{prop:spectral}. Thus a rational parametrization of the projected curve alone does not ensure algebraicity of the two-point differential of this lift.

\paragraph{Independent vertex coordinates.}

\begin{proposition}\label{prop:indalg}
For a symmetric integer matrix $C$, the mixed differential $\dd_a\dd_b F$ is algebraic in the $2m$ coordinates $z_i^a,z_i^b$ if and only if $C$ is diagonal. In that case it is rational.
\end{proposition}

\begin{proof}
For diagonal $C$ the connected series splits by color, and the one-color case of~\eqref{eq:annspec} applies to each summand. Otherwise choose two colors joined by an entry $c\ne0$. Set $z_i^a=z_i^b=1$ for all other colors. Their vertex variables vanish, so preservation of color counts and~\eqref{eq:nahm} reduce the problem to the two chosen colors. This restriction preserves algebraicity of a holomorphic germ. Indeed, perturb the specialized coordinates along a generic transverse line in a polynomial relation with polynomial coefficients. Divide by the largest power of the perturbation parameter common to all coefficients and then set the parameter to zero. The resulting relation is nonzero.

Write $\left(\begin{smallmatrix}a&c\\c&b\end{smallmatrix}\right)$ for the reduced matrix, now using $a,b$ for its diagonal entries. Write $(t,u)$ and $(s,v)$ for the two sets of $z$ coordinates. Fix generic $u,v$ near one. Define
\begin{equation*}
\begin{aligned}
 w&=t/s,\qquad k=u/v,\qquad e=\log k\ne0,\qquad
 L=\log w+e,\qquad P=(wk)^{-c},\\
 r_1&=\frac{1-t}{1-s}w^{-a}k^{-c},\qquad
 r_2=\frac{1-u}{1-v}w^{-c}k^{-b}\,.
\end{aligned}
\end{equation*}
Then $R_1=\operatorname{diag}(r_1,r_2)$ and
\begin{equation*}
 A_*=c\begin{pmatrix} e&-\log w\\-e&\log w\end{pmatrix},
 \qquad A_*^2=cL A_*,\qquad e^{-A_*}=I_2-\frac{1-P}{cL}A_*\,.
\end{equation*}
Expanding the determinant gives
\begin{equation*}
 \det(R_1-e^{-A_*})=(r_1-1)(r_2-P)\frac{L+H}{L},\qquad
 H=\frac{e(1-P)(r_2-r_1)}{(r_1-1)(r_2-P)}\,.
\end{equation*}
Here $H$ is a nonzero rational function of $t,s$. Indeed $r_1$ varies with $s$ at fixed generic $w$, whereas $r_2$ and $P$ depend only on $w$. The factor $r_2-P$ is generically nonzero, as is seen by taking $1-u=2(1-v)$ and $v$ sufficiently close to one.

In $\partial_t\partial_s F$ the only terms left after discarding the mixed derivatives of logarithms of rational factors in~\eqref{eq:annmatrix} are
\begin{equation*}
 \frac1{tsL^2}-\frac{H_{ts}}{L+H}
 +\frac{(1/t+H_t)(-1/s+H_s)}{(L+H)^2}\,.
\end{equation*}
Fix generic $t,s$ and regard the displayed expression as a rational function of the indeterminate $L$, with the coefficients $H$ and its derivatives held fixed. Its double pole at $L=0$ cannot cancel since $H(t,s)\ne0$. On the logarithmic cover we may wind $t$ about zero, avoiding the isolated poles of this meromorphic expression. This replaces $L$ by $L+2\pi\mathrm i j$ for any integer $j$ and leaves the rational coefficients unchanged at the base point. Only finitely many of these values of $L$ can be poles. A nonconstant rational function takes infinitely many distinct values on the remaining progression, whereas an algebraic germ has finite monodromy. This proves the converse.
\end{proof}

\subsection{Residues on the Nahm discriminant}\label{sec:discriminant}

We again allow any complex symmetric $C$. To recover the diagonal primitive we vary $C$ by a multiple of the all-ones matrix. The determinant is affine in this parameter. We use this fact to compute the principal parts of the primitive from derivatives of the lower-complexity terms of~\eqref{eq:cutsource}.

Put $J=\boldsymbol1\boldsymbol1^{\mathsf T}$, $C_s=C+sJ$, $F^s_{g,n}=F^{C_s}_{g,n}$ and $p_{\boldsymbol1}(y)=\sum_i p_i(y)$. At fixed $y$ the new vertex arguments are
\[
 X_i^s(y)=y_i\exp(-(C_s p)_i)=X_i(y)\exp(-s p_{\boldsymbol1}(y)).
\]
For each slot $j$, let $D_j$ be the sum of the Euler derivatives in its vertex variables. Equivalently, multiply the whole vector in slot $j$ by $T_j$ and apply $T_j\partial_{T_j}$. The notation $[\,\cdot\,]_{\rm diag}$ means that all slot vectors are set to $X^s(y)$ after differentiation. On a product, indices on $D$ are local to the factor on which it acts.

Fix a stable type $(g,n)$. Differentiation of $B^{C_s}_{g,n}$ at fixed $y$ gives
\[
 \partial_s B^{C_s}_{g,n}(y)
 =\frac1{n!}\left[
 \partial_s F^s_{g,n}
 -p_{\boldsymbol1}(y)\sum_{j=1}^n D_j F^s_{g,n}
 \right]_{\rm diag},
\]
where the partial derivative inside the brackets fixes the arguments. By~\eqref{eq:diskslope} the second term cancels the disk transport in~\eqref{eq:cutsource}. For each pair of coincident arguments the cut becomes $(D_1^2-D_1)F^s_{g,n-1}$ after relabeling. Indeed on a power $T^k$ the divided difference gives $k\sum_{l=1}^{k-1}T_i^lT_j^{k-l}$, which reduces to $k(k-1)T^k$. Thus, with $R_{g,n}(s,y)=\partial_s B^{C_s}_{g,n}(y)$, symmetry gives
\begin{equation}\label{eq:diagcut}
\begin{aligned}
 R_{g,n}(s,y)=\frac{1}{n!}\bigg[&
 \binom n2(D_1^2-D_1)F^s_{g,n-1}
 +\frac n2 D_1D_2 F^s_{g-1,n+1}\\
 &+\frac n2
 \sum_{\substack{g'+g''=g\\ n'+n''=n+1}}^{\prime}
 \binom{n-1}{n'-1} D_1F^s_{g',n'}\,D_1F^s_{g'',n''}
 \bigg]_{\rm diag}.
\end{aligned}
\end{equation}
A term with an inadmissible type is omitted. The sum runs over ordered types of nonnegative genera with positive numbers of slots. The prime excludes a disk in either factor. The binomial coefficient chooses the $n'-1$ other slots of the first factor. Each input has complexity strictly below $\chi$. For example, writing $F=F^s_{0,2}$, we obtain
\begin{equation}\label{eq:annsource}
 R_{1,1}=\tfrac12[D_1D_2F]_{\rm diag},\qquad
 R_{0,3}=\tfrac12[(D_1^2-D_1)F+(D_1F)^2]_{\rm diag}.
\end{equation}

\paragraph{A test curve and its residues.}

We derive identities with logarithms at the origin. Proposition~\ref{prop:jets} then gives a rational interpretation of all stable quantities and all positive-order annulus derivatives, even at $z_i=0$.

Fix $y$ with $\Delta_C(y)\ne0$. Delete each vertex with $y_i=0$ and restrict $C$ to the remaining principal submatrix. Indeed, at $y_i=0$ we have $p_i=X_i=0$, color counts are preserved, and row $i$ of $Z+YC$ is the $i$th row of the identity. Thus deletion preserves both the answer and the discriminant. If no vertices remain the answer is zero. Otherwise let $m$ now denote the number retained. On $(\PP^1)^m$ use coordinates $[A_i:B_i]$ with affine ratios $A_i/B_i$. The homogenization of $\Delta_{C_s}$ of multidegree $(1,\ldots,1)$ is
\[
 \det\big(\operatorname{diag}(B_i-A_i)+\operatorname{diag}(A_i)C_s\big).
\]
This multidegree retains the coordinate divisors at infinity when an affine degree drops. For instance, if $C=(1)$, the affine determinant is one and its homogenization is $B_1$. Lemma~\ref{lem:toggle} gives $B^{(1)}_{1,1}=X_1/(24(1+X_1))=y_1/24$, which has a pole at infinity.

For $c=(c_i)_{i=1}^m\in\CC^m$ take the test curve
\[
 A_i(\tau)=\tau y_i,\qquad B_i(\tau)=1+c_i(\tau-1),\qquad
 r_i(\tau)=A_i(\tau)/B_i(\tau).
\]
Write $r=(r_i)_{i=1}^m$ and denote the determinant on this curve by
\[
 \delta_s(\tau)=
 \Big(\prod_i B_i(\tau)\Big)\Delta_{C_s}(r(\tau)),
\]
using polynomial continuation at $B_i=0$. The update of the matrix inside the determinant is $s\operatorname{diag}(A_i)J$, of rank at most one. Thus
\begin{equation}\label{eq:discpencil}
 \delta_s=\delta+s\beta,\qquad
 \delta=\delta_0,\qquad \beta=\partial_s\delta_s.
\end{equation}

\begin{lemma}\label{lem:gooddiscpath}
For $c$ in a nonempty Zariski open set, $\delta$ has degree $m$, does
not vanish at $0$ or $1$, and has no common zero with $\beta$.
\end{lemma}
\begin{proof}
On the chart $A_i\ne0$ put $u_i=B_i/A_i$. Dividing the determinant
by $\prod_i A_i$ gives
$D_s(u)=\det(\operatorname{diag}(u_i)+C_s-I_m)$.
Partition the vertices into connected components using the nonzero off-diagonal entries of $C$ as edges. First restrict this pencil to one component. There $D_0$ has degree one in
each variable, with leading monomial the product of the variables.
Any nontrivial factorization must partition the variables into disjoint
groups. Normalize the leading coefficients to one. The coefficient
missing just $u_i$ is $C_{ii}-1$. For $i,j$ in different groups
the coefficient missing $u_i,u_j$ would be
$(C_{ii}-1)(C_{jj}-1)$, whereas the determinant gives
$(C_{ii}-1)(C_{jj}-1)-C_{ij}^2$. Thus every cross entry is zero,
contrary to connectedness. This proves irreducibility, including a
single-vertex block where the polynomial is linear. On that component the derivative $\left.\partial_s D_s\right|_{s=0}$ has total degree one less than $D_0$ and coefficient one on each monomial missing a single variable. Hence it is coprime to the component determinant.

For several components let $D_{s,q}$ be the determinant restricted to component $q$. At $s=0$ the off-block cofactors vanish, so
\[
 \left.\partial_s D_s\right|_{s=0}
 =\sum_q \left.\partial_s D_{s,q}\right|_{s=0}
             \prod_{j\ne q}D_{0,j}.
\]
Modulo $D_{0,q}$ only the $q$th term survives. It is nonzero since the other components use disjoint variables. Thus $D_0$ and its first variation are coprime also in this case.

At fixed $\tau\notin\{0,1,\infty\}$ the map $c\mapsto u$ is an affine
isomorphism. Hence the simultaneous vanishing of $\delta$ and $\beta$
has codimension at least two in this fiber. Allowing $\tau$ to vary,
the closure of the projection of this incidence set to $c$-space has
dimension at most $m-1$. Finally $\delta(0)=\prod_i(1-c_i)$,
$\delta(1)=\Delta_C(y)$, and the coefficient of $\tau^m$ is
$\det(\operatorname{diag}(c_i)+Y(C-I_m))$, which contains $\prod_i c_i$
with coefficient one. Avoiding the indicated proper closed sets proves
the assertion.
\end{proof}

Fix a curve as in the lemma. For a stable diagonal primitive or a stable Taylor coefficient $H(y)$, take the exponent $d$ of Proposition~\ref{prop:jets}. Then $P(y)=\Delta_C(y)^d H(y)$ has degree at most $d$ in each variable. Consequently
\[
 \delta(\tau)^d H(r(\tau))
   =\Big(\prod_i B_i(\tau)^d\Big)P(r(\tau))
\]
is polynomial of degree at most $md$. In particular $H(r(\tau))$ is bounded at infinity and has no finite poles away from $\delta=0$. It vanishes at zero since every word is nonempty and Euler derivatives preserve total degree. The differential $H(r(\tau))\,\dd\tau/(\tau(1-\tau))$ is regular at infinity and has residue $-H(y)$ at $\tau=1$. The residue theorem gives
\begin{equation}\label{eq:discproject}
 H(y)=\sum_{\delta(\tau_*)=0}
 \Res_{\tau=\tau_*} H(r(\tau))\,\frac{\dd\tau}{\tau(1-\tau)} .
\end{equation}
Sum over distinct roots. At a root of multiplicity $e$, the pole order is at most $ed$. The common-argument formulas of Appendix~\ref{sec:matrixargs} can be evaluated in the Laurent series field there.

For the diagonal primitive we can also compute these principal parts directly from~\eqref{eq:diagcut}. Put $d=3\chi$ and define
\begin{equation}\label{eq:discp}
 \Pi_{g,n}(\tau)=\sum_{j=1}^{d}\binom dj
 \frac{(\delta/\beta)^j}{j!}
 \left.\partial_s^{j-1}R_{g,n}(s,r(\tau))\right|_{s=0}.
\end{equation}
\begin{theorem}\label{thm:discres}
For every stable type $(g,n)$, every target with $\Delta_C(y)\ne0$ and every test curve of Lemma~\ref{lem:gooddiscpath} after the deletions above,
\begin{equation}\label{eq:discres}
 \boxed{\displaystyle
 B^C_{g,n}(y)=-\sum_{\delta(\tau_*)=0}
 \Res_{\tau=\tau_*}\Pi_{g,n}(\tau)\frac{\dd\tau}{\tau(1-\tau)} .}
\end{equation}
Only roots of $\delta$ enter this sum, including when $\Pi_{g,n}$ has
poles elsewhere.
\end{theorem}
\begin{proof}
Set $H_s=B^{C_s}_{g,n}(r(\tau))$. By Proposition~\ref{prop:jets} and the same homogenization, $\delta_s^d H_s$ is polynomial in $\tau$ and $s$. We may expand in $s$ at zero over the field $\CC(\tau)$. Since $[s^j]H_s=\left.\partial_s^{j-1}R_{g,n}(s,r(\tau))\right|_{s=0}/j!$ for $j\ge1$, the coefficient of $s^d$ gives
\begin{equation}\label{eq:discprincipal}
 H_0+\Pi_{g,n}=\beta^{-d}[s^d]\big((\delta+s\beta)^d H_s\big).
\end{equation}
The right-hand side is regular at the roots of $\delta$ by Lemma~\ref{lem:gooddiscpath}. Thus the principal part of $H_0$ at each such root equals that of $-\Pi_{g,n}$. Substitution in~\eqref{eq:discproject} proves the formula. Possible poles at zeros of $\beta$ play no role.
\end{proof}

\subsection{Closure for marked derivatives}\label{sec:marks}

The right-hand side of~\eqref{eq:diagcut} involves independent derivatives of the slots before identification. To recover them by the same procedure we move along one section with an $s$-independent velocity in Nahm coordinates.

Set $M_s=Z+YC_s$, let $\theta=(y_i\partial_{y_i})_i$ be a column of Euler operators, and put $D_T^s=\sum_i X_i^s\partial_{X_i^s}$. In logarithmic coordinates the Jacobian of $X^s$ is $I_m+C_sYZ^{-1}=M_s^{\mathsf T} Z^{-1}$. Thus the vector field of a single mark is
\[
 \mathcal L=\Delta_{C_s}D_T^s
 =\boldsymbol1^{\mathsf T}\operatorname{adj}(M_s) Z\theta .
\]
For $M_s=M_0+sY\boldsymbol1\boldsymbol1^{\mathsf T}$ the rank-one inverse and determinant identities give
\[
 \boldsymbol1^{\mathsf T}M_s^{-1}
  =\frac{\boldsymbol1^{\mathsf T}M_0^{-1}}{1+s\boldsymbol1^{\mathsf T}M_0^{-1}Y\boldsymbol1},
 \qquad
 \frac{\det M_s}{\det M_0}
  =1+s\boldsymbol1^{\mathsf T}M_0^{-1}Y\boldsymbol1.
\]
Consequently $\mathcal L$ is independent of $s$, by polynomial identity even at singular matrices. Each coefficient of $\theta_i$ is multiaffine, since the cofactors multiplied by $z_i$ omit row $i$.

Let $y(w)$ be the local flow of $\mathcal L$ starting at $y$ and take $u_s(0)=0$, $u_s'(w)=\Delta_{C_s}(y(w))$. Then
\[
 X_i^s(y(w))=X_i^s(y)e^{u_s(w)},\qquad
 \partial_s X_i^s(y(w))=-p_{\boldsymbol1}(y(w))X_i^s(y(w)).
\]
For a stable type $(g,n)$ and a multi-index $\boldsymbol k=(k_1,\ldots,k_n)\in\ZZ_{\ge0}^n$ put $\ell=\sum_j k_j$. Define its marked derivative by
\[
 A_{\boldsymbol k}^s(y)=
 \left.\left(\prod_{j=1}^n\partial_{w_j}^{k_j}\right)
 F^s_{g,n}\big(X^s(y(w_1)),\ldots,X^s(y(w_n))\big)\right|_{w_1=\cdots=w_n=0}.
\]
There is no factorial in this definition, so $A_{\boldsymbol0}^s=n!\,B^{C_s}_{g,n}$. At fixed $s$ all arguments lie on one section with vector of weights $X^s(y)$ and scalar parameters $T_j=e^{u_s(w_j)}$. To differentiate in $s$, first hold these arguments fixed in~\eqref{eq:cutsource} and then add their velocities. By~\eqref{eq:diskslope} the second flow identity cancels the disk transport in each slot before the $w_j$ derivatives are taken. Hence
\[
 \partial_s A_{\boldsymbol k}^s(y)=
 \left.\left(\prod_{j=1}^n\partial_{w_j}^{k_j}\right)
 \mathcal R^s_{g,n}\big(e^{u_s(w_1)},\ldots,e^{u_s(w_n)}\big)
 \right|_{\boldsymbol w=0},
\]
where the source on the right uses the indicated vector of weights. In particular its inputs have strictly smaller complexity.

Set $d'=3\chi+\ell$. We claim that $\Delta_{C_s}^{d'}A_{\boldsymbol k}^s$ is polynomial in $s,y$, of degree at most $d'+\ell$ in each $y_i$. In the chain rule a term with $l$ section derivatives partitions the $\ell$ marks into $l$ nonempty blocks, each within one slot. A block of size $j$ supplies $u_s^{(j)}(0)=\mathcal L^{j-1}\Delta_{C_s}$, of degree at most $j$ in each variable by multiaffinity of the Euler coefficients. Let $r_0$ count singleton blocks. Since $\ell\ge r_0+2(l-r_0)$, we have $r_0\ge 2l-\ell$. Each singleton supplies a factor of $\Delta_{C_s}$. Proposition~\ref{prop:jets} gives denominator exponent $3\chi+2l$ for the section derivatives, so multiplication by $\Delta_{C_s}^{d'}$ leaves the nonnegative exponent $d'-(3\chi+2l)+r_0$. The numerator degree in each variable is at most
\[
 (3\chi+2l)+(\ell-r_0)+\big(d'-(3\chi+2l)+r_0\big)=d'+\ell .
\]
For the test curve put
\[
 \widehat H_s(\tau)=\Big(\prod_i B_i(\tau)\Big)^\ell A_{\boldsymbol k}^s(r(\tau)),
 \qquad
 \widehat\Pi(\tau)=\sum_{j=1}^{d'}\binom{d'}j
        \frac{(\delta/\beta)^j}{j!}
        \left.\partial_s^j\widehat H_s(\tau)\right|_{s=0}.
\]
Now $\delta_s^{d'}\widehat H_s$ is polynomial in $s,\tau$, of degree at most $m(d'+\ell)$ in $\tau$. The coefficient argument of~\eqref{eq:discprincipal} identifies the principal parts of $\widehat H_0$ at $\delta=0$ with those of $-\widehat\Pi$. Since $\widehat H_0=O(\tau^{m\ell})$ at infinity and $\widehat H_0(1)=A_{\boldsymbol k}^0(y)$, the residue theorem gives
\begin{equation}\label{eq:markedres}
 A_{\boldsymbol k}^0(y)=\sum_{j=0}^{m\ell}[\tau^j]\widehat H_0
 -\sum_{\delta(\tau_*)=0}\Res_{\tau=\tau_*}
 \widehat\Pi(\tau)\frac{\dd\tau}{\tau^{m\ell+1}(1-\tau)} .
\end{equation}
Indeed the differential $\widehat H_0(\tau)\,\dd\tau/(\tau^{m\ell+1}(1-\tau))$ is regular at infinity and its residue at zero is the first sum. Only total word lengths up to $m\ell$ enter that sum. The vector field $\mathcal L$ preserves the filtration by total degree, $X(y)$ has zero constant term, and $r_i(\tau)=O(\tau)$. Thus the finite initial values follow from~\eqref{eq:words}. The sum vanishes for $n>m\ell$ because each of the $n$ slots must contain at least one letter. This includes all unmarked primitives.

For clarity, the recursion can be implemented at regular backgrounds first. There $u_s'(0)\ne0$, so inversion of $u_s$ converts the lower marked derivatives to Taylor coefficients in the logarithms of the scalar parameters. In the cut one Euler derivative precedes division by $T_i-T_j$. The numerator vanishes on the diagonal, so through total degree $\ell$ the quotient needs only numerator degrees through $\ell+1$. The join uses two derivatives. Both operations therefore use at most $\ell+2$ marks on a direct input. Continuing down to the annulus costs at most $\ell+2\chi$ marks. Only positive-order derivatives of its primitive occur. A derivative in just one slot requires the normalization in~\eqref{eq:annmatrix}.

All these Taylor coefficients are rational in the background and the deformation parameter. At each lower complexity one can compute them for the family $C+sJ$ before differentiating in $s$, using a fresh deformation parameter in the residue formula. Indeed the summed residues are rational by~\eqref{eq:markedres}, and one may extract them by partial fractions over the coefficient field. Equivalently, near $s=0$ use fixed circles around the distinct roots of $\delta$, avoiding the zeros of $\beta$, $0$ and $1$. By~\eqref{eq:discpencil} the moving roots stay inside these circles for small $s$, and the integrands are holomorphic in $s$ on the circles. Differentiation of the sums therefore needs no choice of branches even when a root splits. The resulting rational identities continue to the Laurent series needed at the next step. This proves finiteness with the initial terms of~\eqref{eq:markedres}.

Appendix~\ref{sec:annres} compares the first two outputs with independent transposition counts.

\section{Sharp pole bounds and local loop equations}\label{sec:local}
We first bound the joint poles of the signed recursion. We then show how a pole at a regular point of the scalar projection survives both summation over stable types and shifts of the vertex variables. In the last subsection we derive local equations for slices transverse to the image of the differential of the Nahm projection.

\subsection{Simultaneous poles and a genus-one formula}

Use the reduced data of~\eqref{eq:sign} with $\kappa\ne0$ and $\kappa d_\infty\ne1$. Call the distinct roots of $Q_0$ sites. The uncorrected single-slot estimate at an ordinary site agrees with~\cite[Proposition 9]{BE}. For simple irregular ramification the order $2g$ occurs in~\cite[Section 2.1, case (2c)]{DN}. For arbitrary ramification compare the restrictions on the local modes and the decomposition in~\cite[Theorem G, (1.4), Lemma 4.11 and Theorem 5.30]{Airy}. We use the residue formula to determine which sites can contribute to the same term.

At a site $b$ set $v=L$ if $L$ is finite and $v=1/L$ otherwise. Fix a local parameter $t$ by $v(w)-v(b)=t^{r_b}$ and write its inverse as $w=w_b(t)=b+ct+O(t^2)$, $c\ne0$. Set $s_b=r_b+1$ at an ordinary site and $s_b=1$ at a logarithmic site. With $\mathcal K_b$ the primitive of $B$ in~\eqref{eq:rec}, put
\[
 \lambda_{b,d}(\zext)=[t^d]\mathcal K_b(\zext,w_b(t))\quad(d\ge1)\,.
\]
In the first slot write $t_0=t(\zext)$. The difference between $B$ and $\dd t_0\,\dd t/(t_0-t)^2$ is regular near $(b,b)$, since it is the mixed derivative of the logarithm of the unit $(w_b(t_0)-w_b(t))/(t_0-t)$. Integrating in $t$ from zero shows that the principal part of $\lambda_{b,d}$ is $\dd t_0/t_0^{d+1}$. In the affine coordinate the expansion of $\mathcal K_b$ gives only terms $\dd\zext/(\zext-b)^j$ with $2\le j\le d+1$. These modes form a basis of the residue-free rational one-forms with poles confined to the sites. Matching principal parts determines the coefficients uniquely, and a holomorphic one-form on the sphere vanishes. Theorem~\ref{thm:rat} therefore gives a finite expansion of each stable form in products of these modes.

\begin{lemma}\label{lem:mode}
In the product basis~$\prod_i\lambda_{b_i,d_i}$ of a stable form, a nonzero coefficient requires~$r_{b_i}\nmid d_i$ for each~$i$.
\end{lemma}
\begin{proof}
By symmetry it suffices to treat the first slot. Put $r=r_b$ and $\zeta_i=\exp(2\pi\mathrm i/r)^i$ for $0\le i<r$, where $\mathrm i^2=-1$. The sheets are $w_i=w_b(\zeta_i t)$. Write the pullbacks of $\eta$ as $h_i(t)\dd t$. For $i\ne j$ we have
\[
 (h_j-h_i)\dd t=(\log w_i-\log w_j)\,\dd L/L .
\]
Here $\dd L/L$ is the same on every sheet. Its order in $t$ is $r-1$ at an ordinary site and $-1$ at a logarithmic site. The logarithmic difference has a simple zero. Thus $h_j-h_i$ has order $s_b-1$ and the $h_i$ are distinct Laurent series.

Average the residue for $k$ internal sheets over the $r$ rotations of $t$. Each $k$-element subset $A\subseteq\{0,\ldots,r-1\}$ now occurs with each $i\in A$ as primary sheet, with factor $1/r$. The product sum~\eqref{eq:partition} is independent of that choice by symmetry of the inputs. If $r\mid d$, every primary primitive contributes the same coefficient $(\zeta_i t)^d=t^d$ of $\lambda_{b,d}$. Its multiplier contains
\[
 \sum_{i\in A}\frac1{\prod_{j\in A\setminus\{i\}}(h_j-h_i)}=0\,.
\]
Up to sign this sum is the coefficient of degree $k-1$ in the Lagrange interpolant of the constant one at the nodes $h_i$, $i\in A$. It vanishes since $k\ge2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Consider a nonzero contribution to a basis coefficient of $\Om_{g,n}$, with $\zext$ the output slot and $n-1$ other external slots. In a residue at $b$ with $k$ internal slots let $J$ index the external slots attached by $B$ to an internal slot. Let $I$ index the internal slots belonging to stable factors. Write $I_=$ for those in $I$ whose mode has center $b$ and $I_{\ne}=I\setminus I_=$. Let $q_0$ count the copies of $B$ joining two internal slots. Thus $k=|J|+|I|+2q_0$. Denote the mode indices of the output and the slots in $I\cup J$ by $d_{\zext}$ and $d_i$, respectively. A nonzero residue requires
\begin{equation}\label{eq:modeineq}
 d_{\zext}+\sum_{i\in J}d_i+|I_{\ne}|
 \ \le\ s_b(k-1)+\sum_{i\in I_=}d_i\,.
\end{equation}
Indeed the primitive contributes order $d_{\zext}$. Differentiating the primitive shows that the copies of $B$ indexed by $J$ contribute orders $d_i-1$ and have center $b$ in the external slot. An internal pair has order $-2$. A mode indexed by $I_=$ has order $-d_i-1$, whereas one indexed by $I_{\ne}$ is regular. By the proof of Lemma~\ref{lem:mode}, each denominator difference has order $s_b-1$. A residue is possible only if
\[
 d_{\zext}+\sum_{i\in J}(d_i-1)-2q_0
 -\sum_{i\in I_=}(d_i+1)-(s_b-1)(k-1)\le-1 .
\]
Substituting the expression for $k$ gives~\eqref{eq:modeineq}.

To combine these inequalities, represent each contributing term by a connected graph. Each vertex~$v$ has a center~$b(v)$, a nonnegative genus~$g_v$, a set~$L_v$ of labeled external legs and~$h_v$ internal edge ends. A leg~$i$ is attached at its center~$b_i$. We claim that the graph can be chosen with adjacent centers distinct and
\begin{equation}\label{eq:graph}
 \chi_v=2g_v-2+|L_v|+h_v>0\,,\qquad
 \sum_v\chi_v=\chi(g,n)\,,\qquad
 \sum_{i\in L_v}d_i+h_v\le s_{b(v)}\chi_v\,.
\end{equation}
Here~$n$ is the total number of external legs including~$\zext$, and~$g$ is the sum of the vertex genera plus the number of independent cycles.

Induct on complexity. Take disjoint graphs for the $a$ stable factors. Add a genus-zero vertex at $b$ with legs $\zext$ and $J$, a loop for each internal pair and an edge to each leg in $I$, converting that leg into an edge end. The new vertex has valency $k+1$ and complexity $k-1$. Each stable factor has an internal slot, so the graph is connected. There are $a+|J|+q_0$ blocks in~\eqref{eq:partition}. The stable genera sum to $g+a-|I|-q_0$, and joining the graphs adds $|I|+q_0-a$ independent cycles. This gives total genus $g$. The same construction with $a=0$ starts the induction.

Contract all edges joining equal centers, adding the cycle rank of each contracted component to the sum of its genera. This adds the complexities and preserves the total genus. For an edge joining different centers the removed leg index on the old vertex was at least one, and the new end costs one by the left side of~\eqref{eq:modeineq}. For attachments at the same center add each affected old vertex inequality once to~\eqref{eq:modeineq}. The removed indices cancel on the two sides, including for parallel attachments. Internal pair loops disappear into the genus. This proves~\eqref{eq:graph}, starting also the induction when there are no stable factors.

At each vertex subtract~$|L_v|+h_v$ to obtain
\[
 \sum_{i\in L_v}(d_i-1)\le (s_{b(v)}-1)\chi_v+2g_v-2\,.
\]
Let $V_S$ consist of the vertices with at least one leg and center in $S$. Every leg at such a vertex has center in $S$. By definition $|V_S|\ge m_S$. Also $s_{b(v)}-1\le\rho_S$ there, $\sum_{v\in V_S}\chi_v\le\chi(g,n)$ and $\sum_{v\in V_S}g_v\le g$. Summing gives
\[
 \sum_{i:b_i\in S}(d_i-1)+2m_S\le \rho_S\chi(g,n)+2g .
\]
In the affine expansion a nonzero term comes from at least one such product of modes, with $j_i\le d_i+1$ in every slot. This proves~\eqref{eq:joint}. Taking $S$ to be the logarithmic sites gives $\rho_S=0$ and the remaining assertions.
\end{proof}

In particular, in any one slot centered at $b$ the affine pole order is at most
\[
 (s_b-1)\chi(g,n)+2g-\mathbf 1_{r_b\mid(2g-1)}\,.
\]
Indeed, take $S=\{b\}$ in the mode estimate. Equality in the uncorrected single-slot bound requires $d=(s_b-1)\chi(g,n)+2g-1$ in that slot. Since $s_b-1$ is divisible by $r_b$, Lemma~\ref{lem:mode} excludes equality if $r_b\mid(2g-1)$. The other forbidden mode indices need not produce gaps in the affine pole orders.

For the pure local model the genus-one constant and the factorial below are consistent with the initial value and dilaton relation of~\cite[Theorem A, Lemmas 4.11 and B.3]{Airy}. We give the signed expression in the affine coordinate, including the reason other centers cannot affect this component.

\begin{proposition}\label{prop:genone}
At a logarithmic site~$b$ write~$r=r_b$ and~$\sigma_b=\operatorname{ord}_b R/r\in\{1,-1\}$, counting poles negatively. Let~$\operatorname{PP}_{b,i}$ retain the affine principal part at~$b$ in slot~$i$. For every~$n\ge1$,
\begin{equation}\label{eq:genone}
 \left(\prod_{i=1}^n\operatorname{PP}_{b,i}\right)\Om_{1,n}
 =\frac{(r^2-1)(n-1)!}{24}
   \left(\frac{\sigma_b b}{r}\right)^n
   \prod_{i=1}^n\frac{\dd z_i}{(z_i-b)^2}\,.
\end{equation}
\end{proposition}
\begin{proof}
All legs have center $b$. At a vertex of this center, $s_b=1$ in~\eqref{eq:graph} gives $\sum_{i\in L_v}(d_i-1)\le2g_v-2$. Thus a vertex carrying a leg has genus at least one. The total genus forces a single genus-one vertex carrying every leg, with $d_i=1$, and the graph is a tree. An additional subtree would have a genus-zero leaf without legs, contrary to stability. Since contractions only identify equal centers, every center in the construction was $b$. A stable genus-zero input would then have all legs at a logarithmic site, excluded by~\eqref{eq:joint}.

The genus count now leaves two cases. With no stable input there is one internal pair, and with one genus-one input there is just one attachment to it and no internal pair. All other internal slots attach to external copies of $B$. In either case~\eqref{eq:modeineq} is an equality, so only leading terms contribute.

Write $C_n$ for the coefficient of $\prod_{i=1}^n\lambda_{b,1}(z_i)$ and put $\gamma=\sigma_b rc/b$, where $c=w_b'(0)$. On the sheets of Lemma~\ref{lem:mode} we have $\dd L/L=\sigma_b r\,\dd t/t$ and hence
\[
 \eta(w_j)-\eta(w_i)
 =\big(\gamma(\zeta_i-\zeta_j)+O(t)\big)\dd t .
\]
The primary primitive contributes $\zeta_i t\,\lambda_{b,1}$. For a sheet set $A$ the rotation average therefore includes $\sum_{i\in A}\zeta_i/\prod_{j\in A\setminus\{i\}}(\zeta_i-\zeta_j)$. This is the top coefficient of the interpolation polynomial for the identity function. It vanishes when $k=|A|\ge3$, leaving only $k=2$ for the principal part under consideration.

For~$n=1$ the internal pair gives
\[
 C_1=-\frac1\gamma\sum_{\substack{\zeta^r=1\\\zeta\ne1}}
 \frac{\zeta}{(1-\zeta)^3}=\frac{r^2-1}{24\gamma}\,.
\]
The scalar sum is evaluated by logarithmic differentiation in~\eqref{eq:pole} below. For $n\ge2$ and $k=2$ the stable input has type $(1,n-1)$. There are $n-1$ choices for the external copy of $B$. On a sheet with multiplier $\zeta$ the internal mode contributes $\zeta^{-1}\dd t/t^2$ and the external kernel contributes $\zeta\,\dd t\,\lambda_{b,1}$ to leading order. Assigning the two factors to the two sheets in both orders gives
\[
 C_n=-\frac{(n-1)C_{n-1}}\gamma
 \sum_{\substack{\zeta^r=1\\\zeta\ne1}}
 \frac{\zeta+\zeta^{-1}}{1-\zeta}
 =\frac{n-1}{\gamma}C_{n-1}\,.
\]
Indeed averaging the summand over $\zeta$ and $\zeta^{-1}$ gives $(\zeta+\zeta^{-1})/2$, whose sum over the nontrivial roots is $-1$. Finally $\lambda_{b,1}(\zext)=c\,\dd\zext/(\zext-b)^2$, which gives~\eqref{eq:genone}.
\end{proof}

\paragraph{Two signed specializations.}
Take~$f=1$, $\epsilon=(1,-1)$ and~$\wt=(a,a)$. The reduced function is~$R=1$. Thus for the matrix with rows~$(1,1)$ and~$(1,2)$, equation~\eqref{eq:extra} gives
\[
 P_{C^\delta}(a\xx,q^{-1/2}a\xx)=1\,.
\]
The half-unit shift is essential. The coefficient of~$\xx$ in the unshifted specialization is~$a(q-q^{1/2})/(1-q)$, nonzero for~$a\ne0$.

For an example with a surviving double pole of~$R$, take~$f=1$, $\epsilon=(1,-1,-1)$ and~$\wt=(1,2,2)$. Then
\[
 R=\frac{1-z}{(1-2z)^2}\,,\qquad Q_0=(1-2z)(1-6z+4z^2)\,.
\]
Here~$d_\infty=-1$, so both endpoints are available. The quiver has diagonal entries~$1,2,2$ and all other entries one. At~$b=1/2$ the sign in~\eqref{eq:genone} is negative and~$r=2$. Hence the coefficient of~$\prod_i\dd z_i/(z_i-1/2)^2$ in~$\Om_{1,n}$ is~$(n-1)!(-1/4)^n/8$. This attains the logarithmic order bound in every slot for every~$n\ge1$.

\subsection{Sharp poles of the primitives and the wave}\label{sec:sharppoles}

The one-vertex quiver with two loops attains the exponent $3\chi$ of Proposition~\ref{prop:jets} for every stable type. For two vertices a singularity of the full projection can give a pole at an ordinary point of the scalar branch, again for every stable type.

For integers $d\geq 3$, $k,n\geq1$, let $Q^{(d)}_{k,n}$ count the
following pairings. Take $k$ labeled vertices, each with $d$ distinct
slots in a specified cyclic order. Let $\sigma$ be the product of the
corresponding $d$-cycles on the $kd$ slots. A pairing is a fixed-point-free
involution $\pi$ of those slots. We require $\langle\sigma,\pi\rangle$
to act transitively and $\sigma\pi$ to have $n$ cycles. In the associated
oriented ribbon graph these cycles are the faces. Loops and multiple
edges are allowed.

\begin{theorem}\label{thm:sharppoles}
Let $g\geq0$, $n\geq1$ and $\chi=2g-2+n>0$.
For $C=(2)$, with $y=t$ and $X=t/(1-t)^2$, one has
\begin{equation}\label{eq:cubicpole}
 \lim_{t\to-1}(1+t)^{3\chi} B^C_{g,n}(t)
 =\frac{Q^{(3)}_{2\chi,n}}{9^\chi(2\chi)!}>0 .
\end{equation}
For $C=f\boldsymbol1\boldsymbol1^{\mathsf T}+2I_2$ with $f$ a positive integer
and $y_1=y_2=t$, one has
\begin{equation}\label{eq:quarticpole}
 \lim_{t\to-1}(1+t)^{2\chi} B^C_{g,n}(t,t)
 =\frac{Q^{(4)}_{\chi,n}}{\chi!}
 \left(-\frac{f+1}{8f}\right)^\chi\ne0 .
\end{equation}
\end{theorem}

On the branch~\eqref{eq:scalarbranch} the discriminant factors as
\[
 \Delta_C(t,t)=(1+(2f+1)t)(1+t).
\]
These are the eigenvalues of $Z+YC$ on the lines spanned by $(1,1)^{\mathsf T}$ and $(1,-1)^{\mathsf T}$, respectively. At $t=-1$ only the transverse eigenvalue vanishes. Both $X$ and $Z_*$ are finite and nonzero there, with $\dd\log X=f\,\dd t$ and $\dd\log Z_*=-\dd t$.

Appendix~\ref{sec:leading} proves Theorem~\ref{thm:sharppoles}. Together with Propositions~\ref{prop:jets} and~\ref{prop:logs} and Theorem~\ref{thm:discres}, this proves Theorem~\ref{thm:unrestricted}.

\begin{proof}[Proof of Theorem~\ref{thm:shiftpole}]
Put $\boldsymbol u^0=q^{-(f+1)/2}\boldsymbol1$. Since $C_{ii}=f+2$, equations~\eqref{eq:allwave} and~\eqref{eq:nahm} give
\[
 [\h^\chi]\log\mathcal W_{\boldsymbol u^0}(t)
 =\sum_{\substack{g\ge0,\ n\ge1\\2g-2+n=\chi}} B^C_{g,n}(t,t).
\]
The factor $1/n!$ is already included in $B^C_{g,n}$. Fix a cyclic order on the four half-edges at each vertex. A pairing with $n$ faces has genus $g$ given by $2-2g=\chi-2\chi+n$. Hence summing $Q^{(4)}_{\chi,n}$ over the displayed types counts every connected pairing once. All leading contributions in~\eqref{eq:quarticpole} have sign $(-1)^\chi$, so their sum gives~\eqref{eq:shiftpole} and is nonzero.

For the effect of the shifts, put $\lambda^2=\h$, $w=t/(1-t)$, $T=I_2+wC$ and
\[
 a_i=\frac{f+1}{2}+\frac{\log u_i}{\h},\qquad a=(a_1,a_2)^{\mathsf T}.
\]
Then $u_i=u_i^0 e^{\lambda^2 a_i}$. We use a centered formal Gaussian vector $\xi$ with covariance $T^{-1}C$, so that $\mathbb E e^{v^{\mathsf T}\xi}=\exp(v^{\mathsf T}T^{-1}Cv/2)$ for a column $v$ of two variables. For matrix size one, the expansion in Appendix~\ref{sec:matrix} gives polynomials $U_j(1,v)$, $j\ge1$, with coefficients regular at $t=-1$ and degree at most $2j$ in $(v_1-v_2)/\sqrt2$ at fixed $v_1+v_2$ (Appendix~\ref{sec:leading}). With
\[
 \mathcal E(v)=1+\sum_{j\ge1}\lambda^j\mathbb E\,U_j(1,v+\xi),
 \qquad p_i=\log(1-t),
\]
the two waves satisfy
\[
 \log\frac{\mathcal W_{\boldsymbol u}}{\mathcal W_{\boldsymbol u^0}}
 =p^{\mathsf T}a-\frac{\lambda^2 w}{2}a^{\mathsf T}T^{-1}a
   +\log\frac{\mathcal E(\lambda T^{-1}a)}{\mathcal E(0)}.
\]
Indeed, compare the sources $R=\lambda a$ and $R=0$ at $s=1$, $\eta=0$ in~\eqref{eq:matrixG}. The arguments $e^{\lambda R_i}X$ implement the shifts by~\eqref{eq:shifted}. Equation~\eqref{eq:matrixG} gives the linear term and~\eqref{eq:matrixwick} gives the ratio of the two expectations. The quadratic term comes from the Gaussian factor in~\eqref{eq:matrixcentral}, which depends on $\lambda$ after the substitution $R=\lambda a$.

The first term is regular at $-1$ on each local branch, and the second has at most a simple pole. In the Gaussian expectation, only the transverse mean and transverse pairings can have poles, all simple, since $T$ has eigenvalues $(1+(2f+1)t)/(1-t)$ and $(1+t)/(1-t)$. Consider a term of index $j$ with $\ell$ factors from the mean $\lambda T^{-1}a$, of which $r$ are transverse. Its $\lambda$-order is at least $j+\ell$. At most $2j-r$ transverse entries remain for pairing, so its pole order is at most
\[
 r+\left\lfloor\frac{2j-r}{2}\right\rfloor
 \le j+\left\lfloor\frac{\ell}{2}\right\rfloor .
\]
For $\ell>0$ the bound is strictly below $j+\ell$. This strict inequality persists in products. Terms without mean factors cancel in the difference of logarithms. Thus the coefficient of $\lambda^{2\chi}$ in the logarithm of the ratio has pole order at most $2\chi-1$, proving~\eqref{eq:shiftpole}.
\end{proof}

For $f=2$ the matrix has rows $(4,2)$ and $(2,4)$. The three pairings of a single vertex give $Q^{(4)}_1=3$, so for all $d_1,d_2\in\CC$,
\[
 [\h]\log P_C(q^{d_1}X,q^{d_2}X)
 =-\frac{9}{16(1+t)^2}+O\big((1+t)^{-1}\big).
\]

\begin{corollary}[Obstruction on the scalar branch]\label{cor:scalarwave}
Fix $\boldsymbol u$ as in Theorem~\ref{thm:shiftpole}. On the sphere~\eqref{eq:scalarbranch} let $S$ consist of the ramification points of $X$ and the zeros and poles of $X$ and $Z_*$. No collection of stable meromorphic forms $\Omega_{g,n}$ with polar sets contained in $\bigcup_{i=1}^n\{t_i\in S\}$ can satisfy
\[
 [\h^\chi]\log\mathcal W_{\boldsymbol u}(t)
 =\sum_{\substack{g\ge0,\ n\ge1\\2g-2+n=\chi}}
 \frac1{n!}\int_o^t\!\cdots\!\int_o^t\Omega_{g,n}
\]
as germs at $t=0$ for any $\chi\ge1$, with a fixed regular base point $o$ and locally fixed paths avoiding the poles. The same holds after multiplying the wave by $X^d$ for any $d\in\CC$.
\end{corollary}
\begin{proof}
Continue the germs from zero along a path avoiding $S$ except possibly at its start. Since $-1\notin S$, the primitives are holomorphic near $t=-1$ in every slot. There are no additional diagonal poles. Restriction to the diagonal preserves holomorphy, contradicting~\eqref{eq:shiftpole}. The factor $X^d$ changes only the coefficient of $\h^0$ in the logarithm.
\end{proof}

The shifts in~\cite[(5.1)]{LNPS} are allowed here. The comparison in that work also calls for an irreducible curve with a maximal number of ramification points~\cite[Sections 4 and 5]{LNPS}. In the equal-weight case the full curve is reducible. Applying the framing change following~\cite[(2.30)]{LNPS} to~\cite[(3.56)]{LNPS} replaces the unframed variable by $XZ_*^f$ in our sign convention and gives
\[
 (1+XZ_*^{f+1})^2\big((1-XZ_*^{f+1})^2-Z_*\big)=0 .
\]
In~\eqref{eq:principal} with $b_1=b_2=1$, both $z_i$ solve $XZ_*^f z_i^2+z_i-1=0$. Choosing the same root twice gives the component parametrized by~\eqref{eq:scalarbranch}, with inverse $t=XZ_*^{f+1}$. The product of the two distinct roots gives $1+XZ_*^{f+1}=0$. These components meet at $(X,Z_*)=(-4^{-(f+1)},4)$, precisely $t=-1$ on the first normalization. Corollary~\ref{cor:scalarwave} concerns this equal-weight branch. The specialization in~\cite[(5.114)--(5.116)]{LNPS} uses opposite signs.

\subsection{Transverse critical points and the equal-weight kernel}\label{sec:slices}
Here we restrict the vertex projection to a slice and derive a local residue condition at a critical point. We also determine when the equal-weight branch has the standard kernel in its given rational parameter.

Use the logarithmic coordinates $p_i=\log z_i$ of~\eqref{eq:nahm}. Take $a=\boldsymbol1$ or $a=e_j$ for $1\le j\le m$, as in Section~\ref{sec:duality}. Fix a point $Q$ with $y_i z_i\ne0$ for every $i$ and a slice $X_i=b_i T^{a_i}$ through $Q$ with $T(Q)\ne0$. Choose a local logarithm $x=\log T$ and set $p_a=a^{\mathsf T}p$. For the logarithmic Jacobian $J_x$ assume that there is a nonzero column $v$ such that
\[
 J_x=\frac{\partial\log\boldsymbol X}{\partial p}
 =-\operatorname{diag}(z_i/y_i)-C,\qquad
 \ker J_x(Q)=\CC v,\qquad a^{\mathsf T}v\ne0 .
\]
Symmetry gives $\operatorname{im}J_x(Q)=\ker v^{\mathsf T}$, so $(J_x,-a)$ has full row rank. The slice is smooth with tangent line spanned by $(v,0)$ in $(p,x)$. In particular $\dd x(Q)=0$ and $\dd p_a(Q)\ne0$. Assume $x-x(Q)$ has finite order $r_0$, necessarily at least two. Take $\zeta=p_a-p_a(Q)$ as local coordinate. With slots varying independently on the slice use the disk $p_a\,\dd x$ and the mixed differentials of $F^C_{g,n}$, adding $K_T$ only for $(0,2)$. Terms constant in any slot vanish on differentiation. Denote the resulting system by $\Om$ and form $\mathcal W_{n-1}$ and $\mathcal I_{g,n}$ by~\eqref{eq:localT}--\eqref{eq:gtrI} with $(x,p_a)$ in place of $(x,p)$. Write $\operatorname{PP}_Q$ for the polar part in the first slot, in the coordinate $\zeta$.

\begin{proposition}\label{prop:transverse}
The local forms extend meromorphically at $Q$ and for each stable type satisfy
\[
 \operatorname{PP}_Q\Om_{g,n}=
 \operatorname{PP}_Q\mathcal I_{g,n}(x,p_a;\Om)
\]
with the other slots at generic points of the neighborhood. For every $k\ge0$ the pushforward under $x$ of the one-form $[u^k\h^\chi]e^{u p_a}\mathcal W_{n-1}$ is holomorphic at $x(Q)$. The pushforward is the sum of the pullbacks by all $r_0$ local inverse branches.
\end{proposition}
\begin{proof}
Keep $y$ fixed and replace $C$ by $C_s=C+saa^{\mathsf T}$. Since $X_i^s=X_i\exp(-s a_i p_a)$, the slice has parameter $x_s=x-s p_a$ for the shifted projection. At $Q$ the rank-one determinant identity gives
\[
 \det(J_x-saa^{\mathsf T})=-s a^{\mathsf T}\operatorname{adj}(J_x)a\ne0
 \quad(s\ne0),
\]
since the adjugate is a nonzero multiple of $vv^{\mathsf T}$. Fix $s\ne0$. Both $\dd x_s$ and $\dd p_a$ are units at $Q$, and $\det(J_x-saa^{\mathsf T})=(-1)^m\Delta_{C_s}/\prod_{i=1}^m y_i$. Proposition~\ref{prop:logs} gives joint holomorphy near the common point for all shifted stable inputs. Equation~\eqref{eq:matrixannlog} gives a holomorphic mixed derivative there. Adding the Cauchy kernel for the shifted parameter leaves only the standard diagonal double pole.

We justify Proposition~\ref{prop:shear} at this slice without requiring a path within the slice to the origin. Vary the common background $y$ where both Jacobians are invertible and $y_i z_i\ne0$. In slot $\alpha$ vary the coordinates as $X_i(y)\exp(a_i h_\alpha)$ near $h_\alpha=0$, and denote the resulting slope by $p_a(h_\alpha)$. The corresponding shifted parameter satisfies
\[
 h_{s,\alpha}=h_\alpha-s(p_a(h_\alpha)-p_a(0)),\qquad
 \left.\frac{\partial h_{s,\alpha}}{\partial h_\alpha}\right|_0
 =1-s a^{\mathsf T}J_x^{-1}a
 =\frac{\det(J_x-saa^{\mathsf T})}{\det J_x}.
\]
Implicit differentiation gives rational functions of $y$ for all positive-order coefficients of this change. The same holds for the stable jets and the differentiated regular part of the annulus by Proposition~\ref{prop:jets}. The constant $p_a(0)$ cancels in differences and in $(\cS-1)p_a$. The standard annulus density in logarithmic coordinates depends only on the difference of the parameters. After clearing diagonal factors, each coefficient in the shear identity thus involves only finitely many rational functions of $y$. Near the origin the identity holds by Section~\ref{sec:duality}, taking $b_i=X_i(y)$ and $T=\exp(h_\alpha)$ in slot $\alpha$. This substitution is valid formally since each fixed weight degree involves only finitely many words. The rational identity extends to every such regular background.

Apply the inverse shear to the regular shifted inputs near $Q$. The augmented matrix retains full row rank nearby. At points with $\dd x\ne0$ the kernel of $(J_x,-a)$ cannot contain a nonzero vector of the form $(v',0)$, so $J_x$ is invertible. Such points fill a punctured neighborhood by the finite-order assumption. The rational identities just proved identify the inverse shear with the original forms near each of these ordinary common points.

The inverse shear gives meromorphic germs at $Q$. After clearing powers of the single-slot factors from $\dd x$, the only possible remaining polar divisors of stable forms are the pairwise diagonals from the annulus. On each diagonal, the coefficients of negative powers of the normal coordinate vanish on an open set by joint regularity at ordinary common points. They vanish identically by continuation. Thus only single-slot poles remain. The corrected annulus is the pullback of the shifted annulus and differs from $K_\zeta$ by a holomorphic form. This statement requires the full annulus, since $K_T$ alone may have additional poles.

The shifted system is regular after exchanging coordinates, since both differentials are units and the inputs are regular after removal of the standard diagonal pole. Undoing the horizontal shear changes only the exchanged disk. To see that this exchange identity applies locally, replace $x_s$ and the regular coefficients in $\zeta$ by Taylor polynomials on the sphere and restore $K_\zeta$ after truncation. Keep sufficiently many terms to preserve the order of $x_s+s p_a-x(Q)$. At fixed complexity each specified Laurent coefficient of the exchange identity uses only finitely many derivatives and divisions by series of fixed order. It therefore agrees with the local coefficient for all sufficiently high truncations. The original system is consequently regular after exchange. Lemma~3.5 of~\cite{GTR} gives the principal-part identity.

For the pushforward, identity (35) in the proof of \cite[Theorem~4.3]{GTR} expresses the indicated coefficient as a finite sum of iterates of $\mathcal D_x$ on holomorphic forms. The mixed extensions on its right use the regular exchanged forms, $\dd x$ and derivatives in the regular coordinate $p_a$. In the inverse mixed recursion (26)--(28) of~\cite{GTR}, divisions by $\dd x$ to restore the other slots occur at their generic points. In the distinguished slot only $p_a$-derivatives occur before the outer iterates. This step therefore needs no global projection.

For clarity, put $x-x(Q)=\xi^{r_0}$ in a local parameter $\xi$. The pushforward of $\xi^j\dd\xi$ for $j\ge0$ vanishes unless $r_0\mid j+1$, in which case it equals $(x-x(Q))^{(j+1)/r_0-1}\dd x$. It is holomorphic in either case. Pushforward commutes with $\mathcal D_x$ off the branch point, and on the base $\mathcal D_x$ differentiates a holomorphic density. This proves the assertion, as in~\cite[Lemma~4.2]{GTR}.
\end{proof}
For $r_0=2$ this includes the linear and quadratic loop equations ($k=0,1$). For instance the sum of $\Om_{g,n}$ and its pullback by the local involution is regular. At higher order we mean precisely the pushforward equations of \cite[Definition~4.4 and Remark~4.5]{GTR}. Every nonzero $v$ has some $e_j^{\mathsf T}v\ne0$, but finite order still has to be checked.

\paragraph{The equal-weight branch.}

\begin{corollary}\label{cor:equal}
Suppose $C$ is nonnegative, symmetric and integral with constant row sum $\kappa$. Give every vertex weight one. On the principal branch $z_i=t$ the corrected annulus equals $K_t$ if and only if
\[
 C=f\boldsymbol1\boldsymbol1^{\mathsf T}
 \quad\text{or}\quad C=f\boldsymbol1\boldsymbol1^{\mathsf T}+I_m,
 \qquad f\in\ZZ_{\ge0}.
\]
\end{corollary}
\begin{proof}
Let $X_\rho(t)=(1-t)t^{-\rho}$ as in Section~\ref{sec:annalgebra}. Adding $K_{X_\kappa}$ to~\eqref{eq:annspec} removes the summand for the constant vector. If the result equals $K_t$, Proposition~\ref{prop:spectral} forces integral spectrum. For $\rho=0,1$ the map $X_\rho$ is fractional linear and preserves $K_t$. For any other integer $\rho$ it has degree at least two. For generic $s$, choose an off-diagonal branch $t=\phi(s)$ with $X_\rho(t)=X_\rho(s)$. The coefficient of $(t-\phi(s))^{-2}\dd t\,\dd s$ in the negative kernel is $-X'_\rho(s)/X'_\rho(\phi(s))=-\phi'(s)\ne0$. Every term sharing this branch has the same coefficient, and isolated intersections can be avoided. Thus equality holds precisely when all eigenvalues on $\boldsymbol1^\perp$ belong to $\{0,1\}$.

Put $J=\boldsymbol1\boldsymbol1^{\mathsf T}$. Under this condition $P=C-\kappa J/m$ is an orthogonal projection killing $\boldsymbol1$, so $0\le P\le I_m-J/m$. Its diagonal entries are congruent modulo one and lie in $[0,1-1/m]$. They have a common value $a$, and all $C_{ii}$ have a common value $d$. Since $|P_{ij}|\le a$, each entry of $E=dJ-C$ is an integer $a-P_{ij}$ in $[0,2a]\subset[0,2)$. Thus $E$ is a symmetric zero-one matrix with zero diagonal. Let $r$ be its row sum. On $\boldsymbol1^\perp$ it is $-P$, so $\operatorname{tr}E=0$ forces multiplicity $r$ for $-1$. Counting ones and using the spectrum gives $mr=\operatorname{tr}(E^2)=r^2+r$. If $r=0$ then $C=dJ$. Otherwise $r=m-1$, $E=J-I_m$ and $C=(d-1)J+I_m$, where $d\ge1$ by nonnegativity. Both listed matrices satisfy the spectral condition.
\end{proof}

\paragraph{Remaining questions.}\label{sec:end}

For three or more ordered vertices, collisions can fall outside the hypotheses of Theorem~\ref{thm:boundary}. A direct rule using just the reduced limiting curve in all such cases would strengthen coefficientwise specialization. For matrices outside the classification, it remains to determine which scalar branches support the DT wave with the usual polar set. On the branch~\eqref{eq:scalarbranch}, Corollary~\ref{cor:scalarwave} shows that changing the lift alone cannot suffice. The discriminant recursion of Section~\ref{sec:discriminant} and the transverse equations of Section~\ref{sec:slices} apply without a scalar realization.

\appendix

\section{Matrix propagation and Gaussian calculations}\label{sec:matrix}

We prove Propositions~\ref{prop:jets} and~\ref{prop:logs}, derive~\eqref{eq:matrixannlog} and compute the leading coefficients in Theorem~\ref{thm:sharppoles}. Throughout we use~\eqref{eq:words} with complex symmetric transposition weights $C$ and write $X(y)$ for the column $\boldsymbol X(y)$ of~\eqref{eq:nahm}. Traces retain the cyclic order of the letters during cut and join. Diagonal evaluation at the end separates the argument slots.

\subsection{The trace evolution in moving coordinates}

Fix an integer $N\ge1$. Indices $i,j$ run over the $m$ colors and $a,b$ over the $N$ rows unless otherwise specified. Write $\operatorname{Tr}$ for the $N\times N$ matrix trace and $I_r$ for the identity of size $r$. For an $m$-tuple $\mathsf U$ of $N\times N$ matrices, define $\mathcal Z_C(\mathsf U)$ by replacing every $P_{[i_1\cdots i_r]}$ by $\operatorname{Tr}(\mathsf U_{i_1}\cdots\mathsf U_{i_r})$. On diagonal matrices $\mathsf U_i=\operatorname{diag}_a X_i^a$ each word variable becomes the sum of its $N$ evaluations at $X^a=(X_i^a)_i$. Polarization gives, for each integer $d\ge-1$,
\begin{equation}\label{eq:matrixpolar}
 [\h^d]\log\mathcal Z_C(\mathsf U)=
 \sum_{\substack{g\geq0,\ n\geq1\\ 2g-2+n=d}}\frac1{n!}
 \sum_{a_1,\ldots,a_n=1}^N F^C_{g,n}(X^{a_1},\ldots,X^{a_n})\,.
\end{equation}
Take $r$ arguments with positive integer multiplicities $M_1,\ldots,M_r$, so that $N=\sum_\alpha M_\alpha$. Each slot assigned to argument $\alpha$ contributes one factor $M_\alpha$. Hence the right side is polynomial of total degree at most $d+2$ in the multiplicities. The coefficient of $M_1\cdots M_r$ selects $n=r$ and the $r!$ assignments cancel $1/r!$. Finitely many choices of positive multiplicities suffice by interpolation.

For an $N\times N$ matrix $T$ define
\[
 E_{i,T}f(\mathsf U)
  =\left.\frac{\dd}{\dd u}f(\mathsf U_1,\ldots,e^{uT}\mathsf U_i,
                                    \ldots,\mathsf U_m)\right|_{u=0}.
\]
Let $e_{ab}$ be the matrix units. For a symmetric $m\times m$ matrix $K$, the trace realization of $W(K)$ is
\begin{equation}\label{eq:matrixheat}
 \mathcal L_K=\frac12\sum_{i,j,a,b}K_{ij}E_{i,e_{ab}}E_{j,e_{ba}}
 -\frac N2\sum_i K_{ii} E_{i,I_N}\,.
\end{equation}
For arbitrary matrices $T,V$ the identities
\begin{equation*}
 \sum_{a,b}e_{ab}T e_{ba}=\operatorname{Tr}(T)I_N,\qquad
 \sum_{a,b}\operatorname{Tr}(T e_{ab})\operatorname{Tr}(V e_{ba})
 =\operatorname{Tr}(TV)
\end{equation*}
give the cut and the join. The two insertions interchange the incoming edges at distinct letters, as in~\eqref{eq:words}. The ordered sum counts each such pair twice. A double insertion at one letter contributes $\sum_{a,b}e_{ab}e_{ba}=NI_N$ and is canceled by the last term. The derivatives act before diagonal evaluation.

For $\eta\in\{0,1\}$ put $K=C-\eta I_m$ and $\mathcal Z_{\eta,s}=\mathcal Z_{\eta I_m+sK}$ for $0\le s\le1$. The commutation in Lemma~\ref{lem:toggle} gives
\begin{equation*}
 \partial_s\mathcal Z_{\eta,s}(\mathsf U)=
 \h\mathcal L_K\mathcal Z_{\eta,s}(\mathsf U),\qquad
 \mathcal Z_{\eta,1}=\mathcal Z_C\,.
\end{equation*}
Define $\theta=v\partial_v$, $\beta_j=[u^{2j}]\,u/(2\sinh(u/2))$ and $\operatorname{Li}_2(v)=\sum_{r\ge1}v^r/r^2$. Our initial functions are
\begin{equation*}
 c_{0,0}(v)=-\operatorname{Li}_2(v),\qquad
 c_{1,0}(v)=\operatorname{Li}_2(-v),\qquad
 c_{\eta,j}=\beta_j\theta^{2j}c_{\eta,0}\quad(j\ge1)\,.
\end{equation*}
Indeed $\mathfrak b_r(\h)=-1/(r\h\,\cS(r\h))$, and Lemma~\ref{lem:toggle} contributes $(-1)^{r-1}$ in degree $r$ for $\eta=1$. Thus~\eqref{eq:words} gives
\begin{equation}\label{eq:matrixc}
 \log\mathcal Z_{\eta,0}(\mathsf U)
 =\sum_i\sum_{j\geq0}\h^{2j-1}\operatorname{Tr}c_{\eta,j}(\mathsf U_i)\,.
\end{equation}

For each row $a$ choose $p^a=(p_i^a)_i\in\CC^m$ near zero. We use diagonal matrices $\mathsf P_i$, distinct from the cyclic variables $P_w$. Set
\begin{equation*}
 y_i^a=1-e^{p_i^a},\qquad
 \mathsf P_i=\operatorname{diag}_a p_i^a,\qquad
 Q_i=(I_N-e^{\mathsf P_i})e^{-\eta\mathsf P_i},\qquad
 \mathsf L_i=\sum_j K_{ij}\mathsf P_j\,.
\end{equation*}
Write $Q_i^a=(Q_i)_{aa}$. We have $(\theta c_{\eta,0})(Q_i)=\mathsf P_i$, since the scalar functions for $\eta=0,1$ are $\log(1-v),-\log(1+v)$, respectively. Set $\lambda^2=\h$ and take arbitrary matrices $R_i$. The moving arguments are
\[
 \mathsf U_i=e^{\lambda R_i}Q_i e^{-s\mathsf L_i}.
\]
At $s=1$ the last two factors equal $\operatorname{diag}_a X_i(y^a)$ for both choices of $\eta$. For tuples use the symmetric bilinear pairing $\langle V,R\rangle=\sum_i\operatorname{Tr}(V_iR_i)$ and the gradient $(D_i)_{ab}=\partial/\partial R_{i,ba}$. Separate the leading terms by setting
\begin{equation}\label{eq:matrixG}
\begin{aligned}
 G_s(R)={}&\log\mathcal Z_{\eta,s}(\mathsf U)
 -\frac1{\lambda^2}\left(\sum_i\operatorname{Tr}c_{\eta,0}(Q_i)
                     -\frac{s}{2}\langle\mathsf P,\mathsf L\rangle\right)\\
 &-\frac1\lambda\langle\mathsf P,R\rangle
 +\frac{sN}2\sum_i K_{ii}\operatorname{Tr}\mathsf P_i\,.
\end{aligned}
\end{equation}

Write $\operatorname{ad}_R T=[R,T]$ and $\partial_{i,V}=\operatorname{Tr}(V D_i)$, with all coefficients to the left of derivatives. The following quotients are power series with constant term one. Put
\begin{equation*}
 V^\pm_{i,T}=\frac{\pm\lambda\operatorname{ad}_{R_i}}
       {\exp(\pm\lambda\operatorname{ad}_{R_i})-1}T,\qquad
 B^\pm_{i,T}=\partial_{i,V^\pm_{i,T}}+
        \lambda^{-1}\operatorname{Tr}(\mathsf P_i V^\pm_{i,T})\,.
\end{equation*}
The derivative of the exponential obeys
\[
 (\delta e^{\lambda R})e^{-\lambda R}
  =\frac{e^{\lambda\operatorname{ad}_R}-1}{\operatorname{ad}_R}(\delta R).
\]
Thus $\lambda E_{i,T}$ acts on the new coordinates by $\partial_{i,V^+_{i,T}}$. The right insertion $e^{\lambda R_i}\mapsto e^{\lambda R_i}e^{uT}$ gives the analogous derivative in the direction $V^-$ after the same multiplication by $\lambda$. Conjugation by $\exp(\langle\mathsf P,R\rangle/\lambda)$ adds the trace term in each $B^\pm$. Since $[Q_i,\mathsf L_i]=0$, motion of the background inserts $-\mathsf L_i$ on the right of $e^{\lambda R_i}$. Differentiating~\eqref{eq:matrixG} and using~\eqref{eq:matrixheat} now gives $\partial_s e^{G_s}=A(\lambda)e^{G_s}$ with
\begin{equation}\label{eq:matrixA}
\begin{aligned}
 A(\lambda)={}&\frac12\sum_{i,j,a,b}K_{ij}B^+_{i,e_{ab}}B^+_{j,e_{ba}}
 -\frac{\lambda N}2\sum_i K_{ii} B^+_{i,I_N}\\
 &-\frac1\lambda\sum_i B^-_{i,\mathsf L_i}
  +\frac{\langle\mathsf P,\mathsf L\rangle}{2\lambda^2}
  +\frac N2\sum_i K_{ii}\operatorname{Tr}\mathsf P_i\,.
\end{aligned}
\end{equation}

To check the cancellation of negative powers put $\Pi_i=D_i-[\mathsf P_i,R_i]/2$. We have
\begin{equation*}
 V^\pm_{i,T}=T\mp\frac{\lambda}{2}[R_i,T]
       +\frac{\lambda^2}{12}[R_i,[R_i,T]]+O(\lambda^3)
\end{equation*}
so $[\lambda^0]B^+_{i,T}=\operatorname{Tr}(T\Pi_i)$. More explicitly, the part of the first sum in~\eqref{eq:matrixA} containing at least one leading scalar $\lambda^{-1}\operatorname{Tr}(\mathsf P_i T)$ is
\[
 \frac{\langle\mathsf P,\mathsf L\rangle}{2\lambda^2}
 +\frac1\lambda\sum_i\left(
 B^+_{i,\mathsf L_i}-\frac1\lambda\operatorname{Tr}(\mathsf P_i\mathsf L_i)\right).
\]
The leading scalars are independent of $R$. Combining this expression with the last line of~\eqref{eq:matrixA} leaves $\lambda^{-1}\sum_i(B^+_{i,\mathsf L_i}-B^-_{i,\mathsf L_i})$ and the $N$-dependent scalar. The latter cancels the scalar from $B^+_{i,I_N}$. In the difference $V^+_{i,T}-V^-_{i,T}=-\lambda[R_i,T]$ the trace term vanishes for $T=\mathsf L_i$ by $[\mathsf P_i,\mathsf L_i]=0$. Thus only the drift $[\mathsf L_i,R_i]$ remains from this difference. We obtain
\begin{equation}\label{eq:matrixA0}
 A(\lambda)=\sum_{j\geq0}\lambda^j A_j,\qquad
 A_0=\frac12\sum_{i,j}K_{ij}\operatorname{Tr}(\Pi_i\Pi_j)
     +\sum_i\operatorname{Tr}([\mathsf L_i,R_i]D_i)\,.
\end{equation}
Each $A_j$ is independent of $s$ and polynomial in the backgrounds. Give both coordinates and derivatives degree one. Every term of $[\lambda^r]B^\pm$ has degree $r+1$ before composition. Moving a derivative past a coordinate produces a correction of degree two less. Thus $A_j$ has degree at most $j+2$ and parity $j$ in this filtration. The exponentials $e^{\pm sA_0}$ act coefficientwise on background series with polynomial coefficients in $R$. At fixed background degree only finitely many factors of positive background degree can occur, each raising the $R$-degree by at most two. All other factors lower that degree by two.

\subsection{Gaussian propagation}

We first describe the initial value $G_0$ for independent rows. Cyclicity of the trace gives
\begin{equation*}
 \frac{\dd}{\dd\lambda}\operatorname{Tr}c_{\eta,0}(e^{\lambda R_i}Q_i)
 =\operatorname{Tr}\big(R_i(\theta c_{\eta,0})(e^{\lambda R_i}Q_i)\big)\,.
\end{equation*}
The subtractions in~\eqref{eq:matrixG} remove the constant and linear terms of this potential. In the derivative of $\theta c_{\eta,0}$ at $Q_i$, the entry $R_{i,ab}Q_i^b$ is multiplied by the divided difference $(p_i^a-p_i^b)/(Q_i^a-Q_i^b)$. Symmetrizing the two orders of $a,b$ inside the trace gives $[\lambda^0]G_0=\langle R,HR\rangle/2$, where
\begin{equation}\label{eq:matrixH}
 (HR)_{i,ab}=
 \frac{(p_i^a-p_i^b)(Q_i^a+Q_i^b)}{2(Q_i^a-Q_i^b)}R_{i,ab}\,,
\end{equation}
with multiplier $(\theta^2c_{\eta,0})(Q_i^a)$ at $p_i^a=p_i^b$.

To verify this and control higher coefficients, take a convergent power series $f(v)=\sum_{r\ge0}f_r v^r$ and a matrix $E$. For an ordered path of indices $a_0,\ldots,a_\ell$, the multiplier of $E_{a_0a_1}\cdots E_{a_{\ell-1}a_\ell}$ from that path in $f(Q_i+E)_{a_0a_\ell}$ is
\begin{equation*}
 f[Q_i^{a_0},\ldots,Q_i^{a_\ell}]
 =\sum_{r\geq\ell}f_r
 \sum_{\substack{k_0,\ldots,k_\ell\ge0\\ k_0+\cdots+k_\ell=r-\ell}}
       \prod_{j=0}^{\ell}(Q_i^{a_j})^{k_j}\,,
\end{equation*}
by distributing the diagonal powers between insertions. At distinct nodes $v_j=Q_i^{a_j}$, partial fractions give
\[
 f[v_0,\ldots,v_\ell]=\sum_{j=0}^\ell \frac{f(v_j)}{\prod_{0\le k\le\ell,\,k\ne j}(v_j-v_k)}.
\] Nodes on the same analytic branch may coalesce. For example, a cluster of such nodes contributes the integral of $f(v)/\prod_j(v-v_j)$ around the cluster divided by $2\pi\mathrm i$, holomorphic as the nodes merge.

Take $E=(e^{\lambda R_i}-I_N)Q_i$. For the leading potential use the trace derivative above, so that $f=\theta c_{\eta,0}$ takes the values $p_i^a$ and its positive derivatives are rational in $Q_i^a$. For $j\ge1$ the function $c_{\eta,j}$ is rational with only possible finite pole at $(-1)^\eta$, a value omitted by $Q_i^a$. Thus $H$ and the positive coefficients of $G_0$ are meromorphic in the backgrounds, with poles confined to~\eqref{eq:matrixcollision}.

The initial $G_0$ has no negative powers of $\lambda$, and $H$ vanishes at zero background. Equation~\eqref{eq:matrixA0} therefore propagates $e^{G_0}$ without negative powers. This reasoning is formal in $s$ at first. At any fixed background degree the word lengths are bounded, and for a fixed power of $\lambda$ only finitely many transpositions contribute, so the coefficients are polynomial in $s$. Put $\Gamma(R)=\exp(\langle R,HR\rangle/2)$ and define $U_k$ by
\begin{equation*}
 e^{-sA_0}e^{G_s(R)}=\Gamma(R)\sum_{k\geq0}\lambda^k U_k(s,R),
 \qquad U_0=1\,.
\end{equation*}
For operators write $\operatorname{ad}_{A_0}A=[A_0,A]$. Differentiation gives
\begin{equation}\label{eq:matrixU}
 \partial_s U_k=\sum_{j=1}^k
  \left(\Gamma^{-1}\big(e^{-s\operatorname{ad}_{A_0}} A_j\big)\Gamma\right) U_{k-j}
 \qquad (k\geq1)\,.
\end{equation}
Since $A_0$ is quadratic, its commutator acts linearly on coordinates and derivatives. Define the block matrix $S(s)$ of this action after exponentiation by
\begin{equation*}
 e^{-s\operatorname{ad}_{A_0}}\binom{R}{D}
 =S(s)\binom{R}{D},\qquad
 S(s)=\begin{pmatrix}S_{11}(s)&S_{12}(s)\\ S_{21}(s)&S_{22}(s)\end{pmatrix},
\end{equation*}
where $R,D$ stand for the two tuples of matrix entries. This finite matrix exponential is entire in the backgrounds. In~\eqref{eq:matrixU} the first conjugation substitutes $S(s)(R,D)^{\mathsf T}$ for $(R,D)^{\mathsf T}$. The second sends $D$ to $D+HR$. Both substitutions preserve factor order. An initial trace from~\eqref{eq:matrixc} of order $k=4j-2+\ell>0$ has degree $\ell\le k+2\le3k$ in $R$ and parity $k$. After exponentiation the coefficient of order $k$ at $s=0$ has degree at most $3k$ and parity $k$, since the orders of the trace factors add. In~\eqref{eq:matrixU} an operator of index $j\ge1$ increases polynomial degree by at most $j+2\le3j$ and changes parity by $j$ modulo two. Induction gives
\begin{equation}\label{eq:matrixdegree}
 \deg_R U_k\leq 3k,\qquad U_k(s,-R)=(-1)^k U_k(s,R)\,.
\end{equation}
At each $k$ the solution uses finitely many iterated integrals. The meromorphic factors from~\eqref{eq:matrixcollision} are independent of the integration variables. The remaining factors are entire in the backgrounds and their integrals over compact simplices introduce no new poles.

Set
\begin{equation*}
 J(s)=S_{11}(s)+S_{12}(s)H,\qquad J_*=J(1),\qquad
 \Sigma=-J_*^{-1}S_{12}(1)\,.
\end{equation*}
At zero background $A_0=\langle D,KD\rangle/2$, with $K$ acting on colors, and $H=0$. Hence $J(s)$ is the identity there. For a tuple of source matrices $T$ put $L(T)=e^{A_0}(\Gamma e^{\langle T,R\rangle})$ and use $(\partial_{T_i})_{ab}=\partial/\partial T_{i,ba}$. Moving $R$ past $e^{A_0}$ inserts $S_{11}(1)R+S_{12}(1)D$ on its right. On the input the derivative $D$ gives $HR+T$, while multiplication by $R$ amounts to differentiation in $T$. Thus
\begin{equation*}
 \begin{aligned}
 R L(T)&=J_*\,\partial_T L(T)+S_{12}(1)T L(T),\\
 \frac{L(T)}{L(0)}
  &=\exp\left(\langle T,J_*^{-1}R\rangle+\tfrac12\langle T,\Sigma T\rangle\right).
 \end{aligned}
\end{equation*}
The second identity follows by integration. Commuting mixed derivatives of $\log L$ shows that $\Sigma$ is symmetric for the trace pairing. Define the formal Gaussian evaluation $\mathbb E$ on a tuple $\xi$ by
\[
 \mathbb E\, e^{\langle T,\xi\rangle}=
     \exp\big(\tfrac12\langle T,\Sigma T\rangle\big).
\]
Expanding in $T$ sums the pairings of even monomials and kills odd ones. It follows that $e^{A_0}(\Gamma U_j(1,R))=L(0)\,\mathbb E\,U_j(1,J_*^{-1}R+\xi)$. The factor $L(0)$ is independent of $\lambda$ and drops out of the positive coefficients of the logarithm. For $k>0$ we obtain
\begin{equation}\label{eq:matrixwick}
 [\lambda^k]G_1(R)=[\lambda^k]\log\left(
 1+\sum_{j\geq1}\lambda^j\mathbb E\,U_j(1,J_*^{-1}R+\xi)\right)\,.
\end{equation}

For the annulus we need $L(0)$ as well. Write $\operatorname{tr}_{\rm op}$ for the trace on the space of matrix tuples and $\dagger$ for the adjoint under the trace pairing. With derivatives ordered to the right we can write
\begin{equation*}
 A_0=\tfrac12\langle D,KD\rangle+
 \langle\mathcal B R,D\rangle+\tfrac12\langle R,\mathcal V R\rangle,\qquad
 (\mathcal B R)_i=[\mathsf L_i,R_i]-\tfrac12\sum_j K_{ij}[\mathsf P_j,R_j]\,,
\end{equation*}
where $\mathcal V$ denotes the symmetric quadratic multiplication coefficient. Commutator actions are traceless, so reordering produces no constant term and $\operatorname{tr}_{\rm op}\mathcal B=0$. Substitution of $e^{sA_0}\Gamma=\exp(\gamma_s+\langle R,H_sR\rangle/2)$ gives
\begin{equation*}
 H'_s=H_s K H_s+\mathcal B^\dagger H_s+H_s\mathcal B+\mathcal V,\qquad
 \gamma'_s=\tfrac12\operatorname{tr}_{\rm op}(K H_s),\qquad
 (H_0,\gamma_0)=(H,0)\,.
\end{equation*}
These equations determine the formal solution from its initial data. Let $M(s)=S_{21}(s)+S_{22}(s)H$. The commutators with $R,D$ give $J'=-\mathcal B J-KM$ and $M'=\mathcal V J+\mathcal B^\dagger M$. Thus $MJ^{-1}$ solves the equation for $H_s$ with the required initial condition. Taking the trace of $J'J^{-1}$ gives $-2\gamma'_s$, so
\begin{equation}\label{eq:matrixnormal}
 H_s=M(s)J(s)^{-1},\qquad
 \gamma_s=-\tfrac12\log\det J(s)\,,
\end{equation}
with the branch fixed at the origin.

\subsection{Common and independent arguments}\label{sec:matrixargs}

\paragraph{Common arguments.}
Now take $p^a=p$ for all rows. Identify $Q_i$ with its scalar value and use the notation of~\eqref{eq:nahm}. Introduce color matrices $W,T,L$ by
\begin{equation*}
 w_i=-(\theta^2 c_{\eta,0})(Q_i)
 =\begin{cases}y_i/z_i&\eta=0,\\ y_i&\eta=1,\end{cases}
 \qquad W=\operatorname{diag}_i w_i,\qquad
 T=I_m+KW,\qquad L=T^{-1}K\,.
\end{equation*}
Here $T,L$ denote color matrices. On the color indices we have $H=-W$, so the Gaussian is $\Gamma=\exp(-\sum_i w_i\operatorname{Tr}(R_i^2)/2)$. By~\eqref{eq:matrixc},
\begin{equation}\label{eq:matrixinitial}
 \sum_{k\geq0}\lambda^k U_k(0,R)=
 \exp\left(\sum_i\sum_{\substack{j,\ell\geq0\\4j-2+\ell>0}}
 \frac{\lambda^{4j-2+\ell}}{\ell!}
 (\theta^\ell c_{\eta,j})(Q_i)\operatorname{Tr}(R_i^\ell)\right),
 \qquad R_i^0=I_N\,.
\end{equation}
Since each $\mathsf P_i$ is scalar, $\operatorname{Tr}(\mathsf P_i V^\pm_{i,T'})=\operatorname{Tr}(\mathsf P_i T')$ for every direction $T'$. The drift $[\mathsf L_i,R_i]$ vanishes as well. Thus the cancellation following~\eqref{eq:matrixA} gives the exact operator
\[
 A(\lambda)=\frac12\sum_{i,j,a,b} K_{ij}
     \partial_{i,V^+_{i,e_{ab}}}\partial_{j,V^+_{j,e_{ba}}}
       -\frac{\lambda N}{2}\sum_i K_{ii}\partial_{i,I_N},
 \qquad A_0=\tfrac12\langle D,KD\rangle .
\]
In particular $A(\lambda)$ is independent of $p$. The substitutions in~\eqref{eq:matrixU} first send $R$ to $R-sKD$ and then $D$ to $D-WR$, so the time integrands are polynomial in $s$. Writing $I$ for the identity on matrix tuples, we have $S_{11}=S_{22}=I$, $S_{12}=-sK$, $S_{21}=0$. Hence~\eqref{eq:matrixwick} and~\eqref{eq:matrixnormal} use
\begin{equation}\label{eq:matrixcentral}
\begin{aligned}
 J_*^{-1}R&=T^{-1}R,\qquad
 \mathbb E(\xi_{i,ab}\xi_{j,cd})=L_{ij}\delta_{ad}\delta_{bc},\\
 e^{A_0}\Gamma&=(\det T)^{-N^2/2}
 \exp\left(-\tfrac12\sum_{i,j}(WT^{-1})_{ij}
                     \operatorname{Tr}(R_i R_j)\right).
\end{aligned}
\end{equation}
The determinant exponent comes from the $N^2$ copies of the color block, and the Kronecker symbols come from the trace pairing. For $\eta=0$ we have $\det T=\det(Z+CY)/\det Z=\Delta_C/\det Z$ by symmetry of $C$. In~\eqref{eq:matrixG}, set $R=0$ and restore the subtracted terms. Comparing the coefficients of $N\lambda^{-2}$ and $N^2\lambda^0$ with~\eqref{eq:matrixpolar} gives
\begin{equation}\label{eq:matrixunstable}
 B^C_{0,1}=-\sum_i\operatorname{Li}_2(y_i)-\tfrac12 p^{\mathsf T}Cp,
 \qquad
 B^C_{0,2}=-\tfrac12\log\Delta_C+\tfrac12\sum_i(1-C_{ii})p_i\,.
\end{equation}
For $\chi=2g-2+n>0$, the normalization terms in~\eqref{eq:matrixG} do not contribute, so~\eqref{eq:matrixpolar} gives
\begin{equation}\label{eq:matrixextract}
 B^C_{g,n}(y)=[N^n\lambda^{2\chi}]G_1(0)\,.
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:jets}]
Take diagonal $R_i$ with entries $v_i^\alpha$ repeated $M_\alpha$ times in the same rows for all $i$, $1\le\alpha\le n$. Put $k=2\chi+\ell>0$. In $[\lambda^k]G_1(R)$ take the part of degree $\ell$ in these entries. Each entry carries one power of $\lambda$ in $e^{\lambda R_i}$, so the remaining $\lambda^{2\chi}$ selects $[\h^\chi]$ in~\eqref{eq:matrixpolar}. Extracting $[M_1\cdots M_n]$ gives the required homogeneous Taylor part. Since interpolation uses rational linear combinations, it suffices to prove the bound for each fixed choice of multiplicities.

First take $\eta=1$. Then $T=I_m+(C-I_m)Y=Z+CY$, so $\det T=\Delta_C$. Each derivative of $c_{1,0}$ occurring in~\eqref{eq:matrixinitial}, including those in $c_{1,j}$ for $j\ge1$, has order at least two. Starting from $\theta^2 c_{1,0}(Q_i)=-y_i$, further differentiation applies $y_i(1-y_i)\partial_{y_i}$. Thus the initial coefficients and the solution of~\eqref{eq:matrixU} are polynomial in $C_{ij},y_i$ with rational coefficients, since all time integrations are of polynomials. In~\eqref{eq:matrixcentral} a mean or a contraction introduces at most one factor of $\Delta_C$ in the denominator. For a monomial of degree $r\le3k$ contributing to degree $\ell$, there are $\ell$ means and $(r-\ell)/2$ contractions. Their number is bounded by
\[
 \ell+\frac{r-\ell}2
 \le\frac{3k+\ell}2=3\chi+2\ell=b.
\]
The bound $(3k+\ell)/2$ is additive in the two orders, so it also applies to products in~\eqref{eq:matrixwick}. This proves polynomiality after multiplication by $\Delta_C^b$.

Now take $\eta=0$. The initial coefficients and $W$ stay bounded as one $y_i$ tends to infinity with the other variables fixed generically. Indeed the derivatives now start with $-y_i/(1-y_i)$ and iterate $y_i\partial_{y_i}$. The substitutions and time integrations in~\eqref{eq:matrixU} preserve boundedness. Here
\begin{equation*}
 T^{-1}=Z(Z+CY)^{-1}\,.
\end{equation*}
Column $i$ of $Z+CY$ depends affinely on $y_i$ alone, and row $i$ of its adjugate omits that column in every minor. Left multiplication of the adjugate by $Z$ thus retains degree at most one in each variable. Consequently $\Delta_C T^{-1}$, $\Delta_C L$ and $\Delta_C$ all satisfy this bound. Clearing one factor of $\Delta_C$ for each mean and contraction, and retaining the remaining powers up to $b$, gives growth $O(y_i^b)$ separately in each variable. At $s=1$ both paths have the same arguments and the same positive orders of~\eqref{eq:matrixG}. The polynomial obtained from the first path therefore has the asserted degree bounds. They persist on specializing the entries of $C$, even when the degree of $\Delta_C$ drops.
\end{proof}

Together the Taylor coefficients determine all slot multidegrees. Indeed $y\mapsto X$ has identity linear part. At each aggregate multidegree in $X$, different distributions among slots give exponentials of distinct linear forms in $v$. Restricting to a generic line and differentiating gives a finite Vandermonde system. The original order of the letters is retained in~\eqref{eq:words}.

\paragraph{Independent arguments.}
Recall the column $d=p^a-p^b$ and the color matrices $A_*,B_*,J_{ab}$ of~\eqref{eq:matrixAB}--\eqref{eq:matrixJ}.

Take $\eta=0$, so $Q_i^a=y_i^a$ and $\mathsf L=C\mathsf P$. We identify $J_{ab}$ with the block of $J_*$ on entry $ab$. Under $e^{-s\operatorname{ad}_{A_0}}$ the variables $R,\Pi$ evolve by
\begin{equation*}
 R'=-C\Pi-[\mathsf L,R],\qquad
 \Pi'=[\mathsf P,C\Pi]-[\mathsf L,\Pi]\,,
\end{equation*}
with componentwise commutators. Indeed in~\eqref{eq:matrixA0} the quadratic term contributes $[\mathsf P,C\Pi]/2$ to $D'$ since commutator actions are skew-adjoint. Differentiating $-[\mathsf P,R]/2$ supplies the other half, and the drift commutes with the action of $\mathsf P$.

On entry $ab$ this gives $\Pi'=-A_*\Pi$, $R'=-B_*R-C\Pi$ for columns of length $m$. To evaluate $J_*=S_{11}(1)+S_{12}(1)H$ impose $D(0)=HR(0)$. Subtracting $[\mathsf P,R]/2$ in~\eqref{eq:matrixH} gives
\[
 \Pi_{i,ab}(0)=
 \left(\frac{d_i(y_i^a+y_i^b)}{2(y_i^a-y_i^b)}-\frac{d_i}2\right)
 R_{i,ab}(0)
 =\frac{d_i y_i^b}{y_i^a-y_i^b} R_{i,ab}(0).
\]
Inserting $\Pi(s)=e^{-sA_*}\Pi(0)$ into the equation for $R$ and integrating to $s=1$ gives~\eqref{eq:matrixJ}. Coincident logarithms use the indicated limits.

\begin{proof}[Proof of Proposition~\ref{prop:logs}]
All $J_{ab}$ are invertible near the origin. For each matrix size, the coefficient of order $2\chi$ in~\eqref{eq:matrixwick} at $R=0$ therefore defines a holomorphic germ. Outside~\eqref{eq:matrixcollision} the only possible poles of this finite expression come from the inverse blocks of $J_*$, since $S_{12}(1)$ is entire and~\eqref{eq:matrixU} introduces no other poles. The identity
\[
 J_{ab}^{-1}=
 \operatorname{diag}_i\big((y_i^a-y_i^b)/d_i\big)\,\widetilde J_{ab}^{-1}
\]
gives the claimed polar set. Repeating arguments and interpolating as in~\eqref{eq:matrixpolar} uses only pairs of the original backgrounds, including equal pairs. Thus the same containment holds for each individual primitive. At a common point with $\Delta_C\ne0$, all blocks are invertible and coincident logarithms lie on the same branch. This proves joint regularity. Uniqueness follows from the identity theorem.
\end{proof}

\paragraph{Proof of~\eqref{eq:matrixannlog}.} Take $\eta=0$. At order $\h^0$ in~\eqref{eq:matrixpolar}, subtract the two one-row evaluations from the two-row evaluation. The two mixed terms agree, canceling the factor $1/2$. By~\eqref{eq:matrixnormal} the diagonal blocks cancel, leaving $-\tfrac12\log(\det J_{ab}\det J_{ba})$. Restoring the normalization in~\eqref{eq:matrixG}, the factor $N$ is two for the pair and one for each individual row. This contributes $-\tfrac12\sum_i C_{ii}(p_i^a+p_i^b)$, as claimed.

\subsection{Leading coefficients of the diagonal poles}\label{sec:leading}
We use $t$, $f$ and the pairing counts $Q^{(d)}_{k,n}$ of Section~\ref{sec:sharppoles}.

\begin{proof}[Proof of Theorem~\ref{thm:sharppoles}]
Work at common arguments with $\eta=0$. In both cases the coefficients of~\eqref{eq:matrixinitial} and the substitutions of~\eqref{eq:matrixU} are regular at $t=-1$. Thus at $R=0$ all poles in positive powers of $\lambda$ come from the pairings in~\eqref{eq:matrixwick}. We extract $[N^n\lambda^{2\chi}]$ as in~\eqref{eq:matrixextract}.

For one matrix with covariance $c_0\,\delta_{ah}\delta_{bl}$ between entries $ab,lh$, take $k$ traces of the $d$th power. In the notation of Section~\ref{sec:sharppoles}, a pairing $\pi$ contributes
\[
 c_0^{kd/2}N^{\#\mathrm{cycles}(\sigma\pi)}.
\]
Indeed the two Kronecker symbols equate row indices along each cycle of $\sigma\pi$, leaving one free index per cycle. A pairing decomposes uniquely into orbits of $\langle\sigma,\pi\rangle$. The weight factors over these orbits. The logarithm of the exponential generating series in the labeled vertices therefore retains just the transitive pairings, with denominator $k!$.

We record the operator terms that could attain the pole bounds. Put all derivatives to the right and give coordinates and derivatives degree one. In the highest possible degree $j+2$ of $A_j$, replace $(D_i)_{ab}$ by commuting symbols $(P_i)_{ab}$ for $\partial/\partial R_{i,ba}$. These symbols are unrelated to the diagonal matrices $\mathsf P_i$. Define
\[
 \mathcal P_i(\lambda)
 =P_i+\frac{\lambda}2[R_i,P_i]
       +\frac{\lambda^2}{12}[R_i,[R_i,P_i]]+O(\lambda^3).
\]
For $j=1,2$ the degree-$j+2$ part is
\[
 [\lambda^j]\frac12\sum_{i,h=1}^m K_{ih}
           \operatorname{Tr}\big(\mathcal P_i(\lambda)\mathcal P_h(\lambda)\big).
\]
Indeed by cyclicity the symbol of $\partial_{i,V^+_{i,T'}}$ is $\operatorname{Tr}(T'\mathcal P_i(\lambda))$ through second order. Contracting the matrix units in the common-argument formula for $A(\lambda)$ gives the display. A derivative hitting a coefficient lowers the total degree by two, and the term proportional to $\lambda N$ has degree one. The two conjugations in~\eqref{eq:matrixU} act by linear substitution on the highest degree. Lower terms cannot increase to that degree on reordering.

\emph{The cubic term.}
For $C=(2)$ we have $\Delta_C(t)=1+t$ and scalar covariance $2(1-t)/(1+t)$ by~\eqref{eq:matrixcentral}. At order $\lambda^k$ the polynomial to be paired has degree at most $3k$ by~\eqref{eq:matrixdegree}. To attain $3k$, each operator of index $j$ used in~\eqref{eq:matrixU} must increase the degree by $3j$. For $j\ge2$ we have $j+2<3j$. For $j=1$ the cubic symbol above is proportional to $\operatorname{Tr}([R,P]P)$, zero by cyclicity. Thus no positive-order operator can contribute at equality.

It follows from \eqref{eq:matrixinitial} that degree $3k$ can arise
only from $k$ copies of
\[
 -\frac{\lambda t}{6(1-t)^2}\operatorname{Tr}R^3.
\]
Indeed an initial vertex of positive order $j'$ has degree at most $j'+2$, and the only vertex of order one is the cubic displayed above. In a product in~\eqref{eq:matrixwick}, orders and numbers of contractions add, so a strict deficit in one factor persists in the logarithm. At order $\lambda^{2\chi}$ the $2\chi$ cubic vertices give $3\chi$ edges. At $t=-1$ the vertex coefficient is $1/24$ and the covariance has residue $4$. The combined factor is
\[
 4^{3\chi}(1/24)^{2\chi}=9^{-\chi}.
\]
The transitive pairings with $n$ faces contribute $Q^{(3)}_{2\chi,n}/(2\chi)!$, proving the equality in~\eqref{eq:cubicpole}.

\emph{The transverse direction.}
For $C=f\boldsymbol1\boldsymbol1^{\mathsf T}+2I_2$, change coordinates to matrices $U,V$ by $R_1=(U+V)/\sqrt2$, $R_2=(U-V)/\sqrt2$. Use the same change on the centered Gaussian variables. The two directions diagonalize $C$ with eigenvalues $2f+2$ and $2$. Since $W=tI_2/(1-t)$, formula~\eqref{eq:matrixcentral} gives independent Gaussian matrices with scalar covariance factors
\[
 \alpha=\frac{(2f+2)(1-t)}{1+(2f+1)t},\qquad
 \beta=\frac{2(1-t)}{1+t},
\]
respectively. Only the $V$ contractions have a pole. Write
\[
 b_*=-\frac{t}{(1-t)^2},\qquad d_*=-\frac{t(1+t)}{(1-t)^3}
\]
for the third and fourth Euler derivatives of $-\operatorname{Li}_2(t)$.

We claim that $U_k(1,R)$ has degree at most $2k$ in the entries of $V$. First consider the initial exponential. In~\eqref{eq:matrixinitial} a vertex of index $j\ge1$ has degree $\ell$ strictly less than twice its order $4j-2+\ell$. For $j=0$ the sum over the two colors is even in $V$. In degrees three and four equality in the $V$-degree bound is possible only for
\begin{equation}\label{eq:uvvertices}
 \lambda\frac{b_*}{2\sqrt2}\operatorname{Tr}(UV^2),
 \qquad
 \lambda^2\frac{d_*}{48}\operatorname{Tr}(V^4).
\end{equation}
The three placements of $U$ in the cubic trace are cyclically equivalent.
Every disk term of degree $\ell\geq5$ satisfies $\ell<2(\ell-2)$.

Next consider the operator of index $j$ in~\eqref{eq:matrixU}. For $j\ge3$ its degree bound $j+2$ is strictly below $2j$. For $j=1$, write $P_U,P_V$ for the trace-gradient symbols in the two new coordinates. After the linear substitutions each term of the cubic symbol is proportional to $\operatorname{Tr}([A,B]D)$ for scalar linear combinations $A,B,D$ of $U,V,P_U,P_V$. This trilinear trace is alternating, so its expansion contains no term with two factors $V$. Lower terms have total degree at most one. Hence this operator increases the $V$-degree by at most one.

For $j=2$ an increase by four would require multiplication by a term containing four factors $V$ and no derivatives. To test for such a term put $U=P_U=P_V=0$ in the transformed quartic symbol. The substituted coordinates and momenta are then scalar multiples of $V$. In the formula for $\mathcal P_i(\lambda)$ all commutators vanish on proportional matrices, so the coefficient of $\lambda^2$ vanishes. This proves the claimed bound inductively and shows that only the two vertices in~\eqref{eq:uvvertices} can attain it.

Consequently the terms with the maximum number of $V$ contractions come from exponentiating~\eqref{eq:uvvertices}. A strict deficit persists in products in the logarithm. For fixed $V$ the first trace is linear in $U$ and
\[
 \mathbb E_U\!\left[(\operatorname{Tr}(UV^2))^2\right]=
   \alpha\operatorname{Tr}(V^4).
\]
Contracting $U$ first gives the contribution
\[
 \log\mathbb E_V\exp\left(
 \lambda^2\left(\frac{d_*}{48}+\frac{\alpha b_*^2}{16}\right)
 \operatorname{Tr}V^4\right).
\]
At $t=-1$ we have $\alpha=-2(f+1)/f$, $b_*=1/4$ and $d_*=0$. Since $(1+t)\beta\to4$, the leading coefficient per effective vertex with two edges is
\[
 4^2\left.\left(\frac{d_*}{48}+\frac{\alpha b_*^2}{16}\right)\right|_{t=-1}
       =-\frac{f+1}{8f}.
\]
The $\chi$ labeled vertices yield $Q^{(4)}_{\chi,n}/\chi!$ after taking the connected logarithm and extracting $N^n$. This proves~\eqref{eq:quarticpole}, since the coefficient of $N^n$ already includes the factor $1/n!$ of~\eqref{eq:matrixpolar}.

\emph{Nonvanishing.}
For genus zero start with a plane graph consisting of one quartic
vertex with two adjacent loops and three faces. For $g\geq1$ dissect
the usual $4g$-gon for the orientable genus-$g$ surface into $2g-1$
quadrilaterals by drawing diagonals from vertex $1$ to vertices
$4,6,\ldots,4g-2$ (no diagonals for $g=1$). The usual side identifications merge all polygon vertices. The dual graph is connected, quartic, and has one face. In
either construction, inserting a vertex on an edge and attaching
a loop in two adjacent slots adds one vertex and one face without
changing the genus. This gives $\chi$ quartic vertices with $n$ faces
for every stable pair. Inside a small disk split each such vertex
into two cubic vertices joined by an edge, distributing its four
incident half-edges in adjacent pairs. This preserves the faces and
genus and gives $2\chi$ cubic vertices. Labeling the vertices and
slots in both constructions proves the required positivity.
\end{proof}

\section{Examples and computational checks}\label{sec:tests}

\subsection{Checks on the uniform recursion}\label{sec:check}

\paragraph{Omitting a repeated pole.}
Use~\eqref{eq:curve} with $\wt=\boldsymbol1$, $m>1$ and $N=mf$. In this paragraph set $t=1-w$ near the pole $w=1$ and write $\zext=1-z$ in the external slot. Here $L=t^m(1-t)^{-1/f}$. Each other sheet of $L$ has $t'=\zeta t+O(t^2)$ for a distinct nontrivial $m$th root of unity $\zeta$. The only input in~\eqref{eq:partition} for $\Om_{1,1}$ is $B$ on two internal points. Pulling all internal arguments back to $t$ gives
\begin{equation*}
 \int_0^t B(\zext,\cdot)=\frac{t\,\dd \zext}{\zext^2}+O(t^2)\dd \zext\,,\quad
 \eta(t')-\eta(t)=\big(m(\zeta-1)+O(t)\big)\dd t\,,\quad
 B(t,t')\sim\frac{\zeta\,(\dd t)^2}{(1-\zeta)^2t^2}\,.
\end{equation*}
Let $\Om_{1,1}^{\rm pole}$ denote the contribution from this site. Taking the residue in~\eqref{eq:rec} gives
\begin{equation}\label{eq:pole}
 \Om_{1,1}^{\rm pole}(\zext)=
 \frac{\dd \zext}{m\zext^2}\sum_{\substack{\zeta^m=1\\\zeta\ne1}}
 \frac{\zeta}{(1-\zeta)^3}
 =-\frac{m^2-1}{24m}\frac{\dd \zext}{\zext^2}\,.
\end{equation}
To evaluate this sum, average the summand with its value at $\zeta^{-1}$ to get $\zeta/(2(1-\zeta)^2)$. For $J(s)=1+s+\cdots+s^{m-1}$, logarithmic differentiation of the product over its roots gives
\[
 \sum_{\substack{\zeta^m=1\\\zeta\ne1}}\frac{\zeta}{(1-\zeta)^2}
 =-(\log J)''(1)-(\log J)'(1)=-\frac{m^2-1}{12}.
\]
In the indexing by $N$th roots in~\cite[(5.54)--(5.59)]{LNPS}
the indices are precisely $f,2f,\ldots,(m-1)f$. The pole contributes
nothing to $\Om_{0,3}$ since both external kernels are regular in $t$
and the primitive is $O(t)$.

Integration of~\eqref{eq:pole} from $\zext=1$ to $\zext=1-z$ gives $(m^2-1)z/(24m(1-z))$. Since $z=X+O(X^2)$, this contributes $(m^2-1)/(24m)$ to $[\h X]\log\Psi_{\wt}$. On the other hand~\eqref{eq:main} gives
\begin{equation*}
 [X]\log\Psi_{\wt}=\frac{mq^{1/2}}{1-q}=-\frac m\h+\frac{m\h}{24}+O(\h^3)\,.
\end{equation*}
The simple site therefore contributes $1/(24m)$ at this order. For a direct check take $m=2$ and $f=1$. At $b=-1$ the involution is $w\mapsto1/w$. With the external coordinate $z$ set to zero, the coefficient of $\dd z$ in~\eqref{eq:simple} times $B(w,1/w)$ is $\dd w/(4(1+w)^2\log(-w))$, with $\log(-w)$ vanishing at $b$. For $s=1+w$ the expansion $1/\log(1-s)=-1/s+1/2+s/12+O(s^2)$ gives residue $1/48$.
Adding $1/16$ from~\eqref{eq:pole} gives $1/12$, as
in~\cite[(5.40)]{LNPS} at $t=1$ with $\dd t=-\dd z$.

\paragraph{The second stable coefficient.}
We now integrate from infinity as in~\eqref{eq:inf}. For $m,f\ge1$ with $N=mf>1$, take $\wt=\boldsymbol1$ and set
\[
 t=1-z,\qquad X=(1-t)t^{-N},\qquad \xx=(-1)^f X.
\]
Following the indexing of~\cite[(5.48), (5.51)]{LNPS}, define
\[
 \bar S_3^{(m,f)}(t)
 =[\h^2]\log\big(\Phi_{\boldsymbol1}(\xx)/\xx^{1/2}\big)
 =\frac{K_{0,4}}{4!}+\frac{K_{1,2}}{2!}.
\]
The bar denotes subtraction of the value at $t=1$ \emph{after} evaluating the multiple integrals from infinity. For the one-vertex term $\bar S_3^{(1,N)}$ we use the same $X$, so its DT variable is $(-1)^N X$.

\begin{proposition}\label{prop:s3}
Let $m>1$ and $f\ge1$ be integers, $N=mf$ and $c_m=(m^2-1)/(48m^2)$. Then
\begin{equation}\label{eq:s3}
 \bar S_3^{(m,f)}(t)=\frac1{m^2}\bar S_3^{(1,N)}(t)
 +c_m\left(\frac1{t^2}-\frac1{(N-(N-1)t)^2}\right).
\end{equation}
\end{proposition}

\begin{proof}
We compare the two DT series directly. Write $D=X\partial_X$ and put
\[
 g(X;\h)=\sum_{k\ge1}\frac{e^{k\h/2}X^k}{k(1-e^{k\h})}
 =-\frac{\operatorname{Li}_2(X)}{\h}+\frac{\h X}{24(1-X)}+O(\h^3).
\]
By the coefficient calculation preceding~\eqref{eq:shifted}, $[X^k]e^{g(X;\h)}=q^{k/2}/(q;q)_k$. For $0\le s\le f$ consider
\[
 Z_s=e^{s\h(D^2+D)/2}e^{m g(X;\h)},\qquad
 \widetilde Z_s=e^{s\h(D^2+D)/2}e^{g(X;\h/m)}.
\]
At $s=f$ the operator multiplies $X^k$ by $q^{f(k^2+k)/2}$. Thus~\eqref{eq:dtall} and~\eqref{eq:lnps} identify $Z_f$ with the normalized $m$-vertex wave $\Phi_{\boldsymbol1}(\xx)/\xx^{1/2}$. Since $f\h=N(\h/m)$, $\widetilde Z_f$ is the corresponding one-vertex wave for $N$ loops with parameter $\h/m$. Its logarithm contributes $m^{-2}\bar S_3^{(1,N)}$ at order $\h^2$.

Write $F=F(s,X)=\log Z_s$ and $\widetilde F=\widetilde F(s,X)=\log\widetilde Z_s$. Both satisfy
\[
 \partial_s F=\frac{\h}{2}\big((DF)^2+D^2F+DF\big).
\]
They start at order $\h^{-1}$ by induction on the $X$-degree, since the quadratic term uses lower positive degrees and the linear terms raise the $\h$-order. Write $F_j=[\h^j]F$ and $\delta F_j=F_j-[\h^j]\widetilde F$. The two leading coefficients agree by the equation and their common initial values $-m\operatorname{Li}_2(X)$ and $0$. The next initial differences are
\[
 \delta F_1(0,X)=a\frac X{1-X},\qquad
 \delta F_2(0,X)=0,\qquad a=\frac{m-m^{-1}}{24}.
\]
The equation $\partial_s F_{-1}=(DF_{-1})^2/2$ makes $DF_{-1}$ constant along the characteristics of $\partial_s-(DF_{-1})D$. Starting at $X=1-t$ and writing $J_s=t+ms(1-t)$ gives
\[
 DF_{-1}=m\log t,\qquad X=(1-t)t^{-ms},\qquad
 D=-\frac{t(1-t)}{J_s}\partial_t.
\]
Use a dot for differentiation in $s$ at fixed $t$. Since $\dot F_0=(D^2F_{-1}+DF_{-1})/2$, integration gives
\[
 F_0=-\tfrac12\log(J_s/t)+\tfrac{ms}{2}\log t.
\]
Subtracting the two equations at orders $\h$ and $\h^2$ yields
\[
 \dot{\delta F}_1=0,\qquad
 \dot{\delta F}_2=(\tfrac12+DF_0)D\delta F_1+\tfrac12 D^2\delta F_1.
\]
Here $\delta F_1=a(1-t)/t$, so $D\delta F_1=\delta F_1/J_s$ and $DF_0=-ms(1-t)(J_s+1)/(2J_s^2)$. Substitution gives $\dot{\delta F}_2=a(1-t)/J_s^3$. As $J_0=t$ and $J_f=N-(N-1)t$, integration from $0$ to $f$ gives~\eqref{eq:s3} with $a/(2m)=c_m$. The identity of germs at $t=1$ holds as an identity of rational functions by Theorem~\ref{thm:main} and~\eqref{eq:inf}.
\end{proof}

The term $c_m/t^2$ is missing in the passage from (5.64) to (5.65) of~\cite{LNPS}. Indeed, for $a_k=e^{2\pi\mathrm i k/N}$ with $1\le k<N$, the condition $a_k^m=1$ in~\cite[(5.54)--(5.56)]{LNPS} selects $k=fj$ with $1\le j<m$. Thus
\[
 \sum_{j=1}^{m-1}a_{fj}=-1,\qquad
 A_m:=\sum_{j=1}^{m-1}\frac{a_{fj}}{(1-a_{fj})^2}=-\frac{m^2-1}{12},
\]
where the second sum was evaluated after~\eqref{eq:pole}. In the coordinates $t_i=1-z_i$ for $i=1,2$, the second term in (5.64) therefore contributes
\[
 -\frac{A_m}{2m^2}\,\frac{\dd t_1\,\dd t_2}{t_1^2t_2^2}
\]
to $\Om_{1,2}$, in agreement with~\eqref{eq:genone} at $b=1$ and $r=m$. Since $\int_\infty^t\dd v/v^2=-1/t$, integrating both slots and dividing by $2!$ gives $c_m t^{-2}$. The ordinary ramification point in (5.65) already contributes $-c_m/(N-(N-1)t)^2$. The two terms cancel at $t=1$. Thus the correction to the separately normalized expression is $c_m(t^{-2}-1)$.

For $m=2$, $f=1$, substituting the one-vertex expression of~\cite[(5.27)]{LNPS} into~\eqref{eq:s3} gives
\[
 \bar S_3^{(2,1)}(t)=\frac{4-12t+14t^2-8t^3+t^4+t^5}{4t^2(t-2)^6},
\]
in agreement with the direct two-vertex calculation in~\cite[(5.44)]{LNPS}.

\paragraph{Omitting the three-sheet term.}
Return to the affine external coordinate of~\eqref{eq:curve}. Retain only singleton subsets $\mathcal U$ in~\eqref{eq:rec} at every step, using the order specified in~\eqref{eq:partition}. Write $\Psi^{(2)}_{\wt}$ for the resulting wave~\eqref{eq:wave}. Its stable forms are regular at the origin. Indeed, by induction the only new external poles come from a primitive or a copy of $B$ linking an external slot to a residue site. All sites lie away from zero. This argument uses no symmetry of the truncated system.

\begin{proposition}\label{prop:triple}
Let~$f=1$, $m=3$ and let the weights be the roots of~$a^3+3a-1=0$. Then
\[
 [\h^2 X^2]\log\Psi_{\wt}=0\,,\qquad
 [\h^2 X^2]\log\Psi^{(2)}_{\wt}=-\frac{823}{9720}\,.
\]
\end{proposition}
\begin{proof}
The roots are nonzero and distinct. We have
\[
 R=1+3z^2-z^3\,,\qquad Q=(1-z)^2(1+2z)\,.
\]
At $1$ the projection has local degree three and $R(1)=3$. At $-1/2$ its degree is two. The input complexities in~\eqref{eq:partition} sum to the output complexity minus $k-1$, where $k=1+|\mathcal U|$. At complexity one this forces $k=2$, so all inputs to the two-sheet terms agree at complexity two. The only outputs there are $\Om_{1,2}$ and $\Om_{0,4}$. The latter contributes only from $X^4$ on, since each slot is integrated from zero. Thus it suffices to evaluate the omitted $k=3$ term of $\Om_{1,2}(\zext,\zext')/(\dd\zext\,\dd\zext')$ at $\zext=\zext'=0$.

Put $t=(w-1)^3/w=3-1/X(w)=3-L(w)$. This is a coordinate on the base of the local cover, with $\dd x=\dd t/(3-t)$. On the source put $\xi=(w-1)w^{-1/3}$, choosing the cube root equal to one at $1$, so $t=\xi^3$. Write $\zeta=e^{2\pi\mathrm i/3}$. The three roots of $P_t(s)=(s-1)^3-ts$ are the sheets $w_i=1+\zeta^i\xi+O(\xi^2)$ for $i=0,1,2$. Let $l_i=\log w_i$ have zero constant term. Since $p(w_i)=l_i+\log(3-t)$, differences on the fiber are $l_i-l_j$. In the next calculation sheet indices range over $\{0,1,2\}$ and $w_i'=\dd w_i/\dd t$. Define
\[
 F(t)=\sum_i\frac{1-1/w_i}{\prod_{j\ne i}(l_i-l_j)}\,,\qquad
 S(t)=\sum_k\frac{w_i' w_j' w_k'}{(w_i-w_j)^2 w_k^2}\,,
\]
where in the sum over $k$ the pair $\{i,j\}=\{0,1,2\}\setminus\{k\}$ is unordered. Both sums are symmetric and hence single-valued in $t$.

All input complexities are zero. The four slots must therefore form two annuli, giving the three products $B(w_i,w_j)B(w_k,\zext')$. At $\zext'=0$ their sum divided by $\dd\zext'$ is $S(t)(\dd t)^3$. At $\zext=0$ the coefficient of $\dd\zext$ in $\mathcal K_1(\zext,w_i)$ is $1-1/w_i$. For primary sheet $i$ the denominator is $\big(\prod_{j\ne i}(l_i-l_j)\big)(\dd t)^2/(3-t)^2$, since the two sign changes cancel. Changing the primary sheet cyclically preserves the residue in $\xi$. Averaging contributes a factor $1/3$, canceled by the factor three in pulling a residue back along $t=\xi^3$. The omitted coefficient is therefore
\begin{equation}\label{eq:trires}
 -\Res_{t=0} F(t)(3-t)^2 S(t)\,\dd t\,.
\end{equation}

Let $\Delta=\prod_{i<j}(w_i-w_j)^2=t^2(4t-27)$, the discriminant of $y^3-ty-t$ for $y=w-1$. Use $P_t'$ for the derivative in $s$. Then $w_i'=w_i/P_t'(w_i)$ by implicit differentiation. Since $\prod_i w_i=1$ and $\prod_i P_t'(w_i)=-\Delta$, we have $\prod_i w_i'=-1/\Delta$. Also $(w_i-w_j)^{-2}=P_t'(w_k)^2/\Delta$. Hence
\[
 S(t)=-\frac{\sum_k(P_t'(w_k)/w_k)^2}{\Delta^2}
 =-\frac{(t-6)^2}{t^2(4t-27)^2}
 =-\frac4{81t^2}\left(1-\frac{t}{27}+O(t^2)\right).
\]
For the middle equality put $c=3-t$. The elementary symmetric functions
of the roots are $3,c,1$ and $P_t'(w_k)/w_k=2w_k-3+w_k^{-2}$.
Using $\sum_k w_k^2=9-2c$ and the inverse power sums of orders one,
two and four, respectively $c,c^2-6,c^4-12c^2+4c+18$, gives
$(c^2-9)^2$ for the numerator sum.

Define $H_j$ by $\sum_{j\ge0}H_j s^j=\prod_i(1-l_i s)^{-1}$.
Partial fractions give $\sum_i l_i^d/\prod_{j\ne i}(l_i-l_j)=H_{d-2}$
for $d\ge2$ and zero for $d=0,1$. We have $\sum_i l_i=0$ since
$\prod_i w_i=1$. The cubic gives $0,2t,3t$ as the first three power sums of $w_i-1$. Since $(\log(1+y))^2=y^2-y^3+O(y^4)$, we get $\sum_i l_i^2=-t+O(t^2)$ and $\sum_i l_i^3=3t+O(t^2)$. The symmetric remainders of degree at least four are $O(\xi^4)$ and invariant under $\xi\mapsto\zeta\xi$, hence $O(t^2)$.
Expanding $1-e^{-l_i}$ gives
\[
 F(t)=-\frac12-\frac{H_2}{24}+\frac{H_3}{120}+O(t^2)
 =-\frac12+\frac{7t}{240}+O(t^2)\,,
\]
where $H_2=\sum_i l_i^2/2$ and $H_3=\sum_i l_i^3/3$.
Substitution in~\eqref{eq:trires} gives
$\tfrac4{81}(3+\tfrac{63}{240}+\tfrac9{54})=823/4860$.
Since $z=X+O(X^2)$, integration and the $1/2!$ in~\eqref{eq:wave}
give a difference of $823/9720$ at $X^2$.

Finally $\sum_{i=1}^3\alpha_i=0$, $\sum_{i=1}^3\alpha_i^2=-6$ and $\sum_{1\le i<j\le3}\alpha_i\alpha_j=3$. The coefficient of $X$ in the full wave vanishes. Theorem~\ref{thm:main} therefore gives
\[
 [X^2]\log\Psi_{\wt}=q^2\left(\frac{-6}{(1-q)(1-q^2)}+\frac3{(1-q)^2}\right)
 =\frac3{1-e^{-2\h}}\,.
\]
Subtracting $3/2$ leaves an odd Laurent series, so the $\h^2$ coefficient vanishes. Removing the computed contribution gives the asserted negative coefficient for the truncated wave.
\end{proof}

\subsection{A nonuniform two-vertex collision}\label{sec:example}

Use the lift~\eqref{eq:forms} with $\boldsymbol b=(b,1)$ and the tower~\eqref{eq:tower} with $a_1=2$, $a_2=0$ and $\delta_1=\delta_2=0$. In its parameter $t$ put
\[
 C=\begin{pmatrix}2&2\\2&0\end{pmatrix},\quad
 A=1-bt(1-t)^2,\quad H=1+bt(1-t)(1-5t).
\]
The intermediate layer has $X_2=t(1-t)^2$. At the final layer, writing $x=\log X$, $p=\log Z$ and using primes for $t$-derivatives, we get
\[
 X=\frac{t}{A^2},\quad Z=(1-t)A,\qquad
 x'=\frac{H}{t A},\qquad p'=-\frac1{1-t}+\frac{A'}A .
\]
In~\eqref{eq:nahm} we have $y_1=bt(1-t)^2$, $y_2=t$ and
$\Delta_C=(1-t)H$. Write $B_{g,n}=B^C_{g,n}(y)$ on this curve.
For generic $b$, $H$ has three simple roots and $A$ has only simple zeros. The zeros of $A$ and the point at infinity have boundary vectors $(-2,1)$ and $(5,-4)$, respectively. At $t=1$ only $\dd p$ has a pole and $x'(1)=1$. For $b=25/12$ the zeros of $\dd x$ are $-1/5,3/5,4/5$. Since $H'=b(1-12t+15t^2)$, higher ramification occurs for
\[
 r=\frac{6\pm\sqrt{21}}{15},\qquad b=-\frac1{r(1-r)(1-5r)} .
\]
Then $H(r)=H'(r)=0$, $H''(r)A(r)\ne0$ and $p'(r)=(1-3r)/(2r(1-r))\ne0$. The projection has local degree three and~\eqref{eq:clean} still holds.

\paragraph{The first stable terms.}
For generic $b$ and each root $r$ of $H$ set $x_j=x^{(j)}(r)$ and $p_j=p^{(j)}(r)$ for $j\ge1$. Here $x_2p_1\ne0$, since the roots are simple and $p_1=(1-3r)/(2r(1-r))$. For $j\ge1$ use the normalized primitives
\[
 I_j=I_j(r,t)=\int_0^t\frac{\dd t'}{(t'-r)^{j+1}}
     =\frac{(-r)^{-j}-(t-r)^{-j}}j .
\]
Choose a local coordinate $w$ with $x(t(w))=x(r)+x_2 w^2/2$ and $t(w)=r+w+c_2w^2+c_3w^3+O(w^4)$. Matching powers through $w^4$ gives
\[
 c_2=-\frac{x_3}{6x_2},\qquad
 c_3=\frac{5x_3^2}{72x_2^2}-\frac{x_4}{24x_2},\qquad
 p_{[3]}=[w^3]p(t(w))=p_1c_3+p_2c_2+p_3/6.
\]
The simple-branch kernel is
\[
 \frac{\int_{t(-w)}^{t(w)}K_t(t,\cdot)}
 {2(p(t(w))-p(t(-w)))\,\dd x(t(w))}.
\]
After integration in the external slot the numerator is $2w I_1+2w^3(c_3 I_1+2c_2 I_2+I_3)+O(w^5)$. The denominator is $4x_2w^2(p_1+p_{[3]}w^2+O(w^4))\dd w$. The self-contraction is
\[
 K_t(t(w),t(-w))=-\left(\frac1{4w^2}+c_3-c_2^2+O(w^2)\right)(\dd w)^2 .
\]
Taking the residue against this contraction gives the simple-site contribution $E$ to $B_{1,1}$. For $B_{0,3}$ the two external kernels integrated from zero contribute $-I_1^2(\dd w)^2$ to leading order in each of the two assignments. Including $1/3!$ for the three slots and the logarithmic contribution at $1$ for the one-slot primitive, we obtain
\begin{equation}\label{eq:ex03}
\begin{aligned}
 B_{0,3}&=-\sum_{H(r)=0}\frac{I_1^3}{6x_2p_1},\\
 B_{1,1}&=E+\frac{t}{24(1-t)},\qquad
 E=-\sum_{H(r)=0}
 \frac{I_3+2c_2I_2+(5c_3-4c_2^2-p_{[3]}/p_1)I_1}{8x_2p_1}.
\end{aligned}
\end{equation}
Indeed $\dd p$ has residue one at $1$, and $\dd x$ is a unit there. By~\eqref{eq:logunit}, the additional primitive is the principal part of $-\partial_xp/24$ normalized to vanish at zero, namely $t/(24(1-t))$. Omitting it changes $[X]B_{1,1}$ from $(b+1)/24$ to $b/24$.

To evaluate the sums use the trace of multiplication in $\mathbb Q(b)[r]/(H(r))$, which sums over the three simple roots. Multiply by $H(t)^3$, replace $H(t)/(t-r)$ by $(H(t)-H(r))/(t-r)$ and invert the remaining units modulo $H(r)$. Reducing with $5r^3=6r^2-r-1/b$ leaves the basis $1,r,r^2$, whose traces are $3,6/5,26/25$, respectively. This gives
\begin{align*}
 24H^3 E
 &=-bt(t-1)(31t+1)+4b^2t^2(t-1)(5t^3-16t^2+21t-2)\\
 &\quad-b^3t^3(t-1)^2(5t^2-14t+1)(5t^2+6t-3),\\
 3H^3 B_{0,3}
 &=-2bt^3\big[1-b(t-1)^2(35t-8)\\
 &\hspace{26mm}+b^2(t-1)^3(25t^3-75t^2+15t-1)\big].
\end{align*}

\paragraph{A check from words.}
Since $C=2\boldsymbol1\boldsymbol1^{\mathsf T}-2e_2e_2^{\mathsf T}$, first evolve color two by $-2$, then multiply by the independent initial series of color one and evolve all labels by $2$. The first and last operators commute by Section~\ref{sec:duality}. Start with~\eqref{eq:words} and retain all intermediate cycle counts. In~\eqref{eq:ordinaryW} a cut from length $k$ to $(l,k-l)$ has multiplicity $k$ for $1\le l<k/2$ and $k/2$ at equality. A join of two chosen cycles has multiplicity the product of their lengths. At time $s$ weight the $j$th iterate by $(s\h)^j/j!$ for $j\ge0$.

Let $N$ count final cycles and let $n_1(w)$ count occurrences of color one in a word $w$. Set
\[
 Z_j=[N^j]\mathcal Z_C\big|_{P_w=Nb^{n_1(w)}X^{|w|}}\qquad(j\ge0).
\]
Since $Z_0=1$, extracting the first and third powers of $N$ in the logarithm at order $\h$ gives
\[
 B_{1,1}=[\h]Z_1,\qquad B_{0,3}=[\h](Z_3-Z_1Z_2+Z_1^3/3).
\]
For a finite calculation replace $X$ by $\h X$ and extract $[\h^{d+1}X^d]$ at degree $d$. This makes every intermediate series regular in $\h$, since each initial cycle of length $k$ contributes a factor of order $k-1$. Through degree twelve it suffices to keep terms through $\h^{13}$ and at most thirteen iterations at either stage. Independently, setting $N=1$ and using~\eqref{eq:allwave} gives the sum $B_{1,1}+B_{0,3}$ as
\[
 [\h]\log\sum_{i,j\ge0}
 \frac{\exp(\h(i^2+2ij+(j-i)/2))b^i X^{i+j}}{(q;q)_i(q;q)_j}.
\]
For $b=1,2,3,25/12$ the two calculations and~\eqref{eq:ex03} agree through degree twelve in $X$. At the last weight they give
\begin{align*}
 B_{1,1}&=\tfrac{37}{288}X+\tfrac{3473}{1152}X^2-\tfrac{146729}{2304}X^3+O(X^4),\\
 B_{0,3}&=-\tfrac{79225}{2592}X^3+\tfrac{2865625}{3456}X^4+O(X^5).
\end{align*}
By Theorem~\ref{thm:unrestricted}, after multiplication by $\Delta_C^3$ the word primitives have degree at most three in each $y_i$. The substitution $y_1=bt(1-t)^2$, $y_2=t$ therefore bounds the degrees in $b$ and $t$ by three and twelve, respectively. The trace expressions have the same bounds. Since $X=t+O(t^2)$, at each tested weight the difference after clearing denominators is a polynomial of degree at most twelve vanishing through degree twelve in $t$. The four distinct values of $b$ then determine both rational identities.

\paragraph{The ramified collision.}
At $b=27/4$ put $Q=1/3$ and $\zeta=t-Q$. The double zero of $A$ has vector $(-4,2)$, so $d=2$ in~\eqref{eq:chart}. For nearby generic $b$ two simple zeros with vector $(-2,1)$ approach $Q$ and the other boundary points remain distinct. Every interior critical point $r$ has $p'(r)\ne0$ by the expression above. The auxiliary coordinates are
\[
 U=t(1-t)^2,\quad u=x+2p=\log U,\quad v=p,\quad
 L=\log A,\quad v^\circ=\log(1-t).
\]
At nearby weights the two simple zeros form the complete local fiber $U=1/b$ near $Q$. Thus case \textup{(b)} of Theorem~\ref{thm:boundary} applies with $k=2$ and $l=1$. Indeed $A$ is proportional to $U-U(Q)$ at the collision, so $L$ differs from the prescribed logarithm by a constant. We have $u'(Q)=0$, $u''(Q)=-27/2$ and $(v^\circ)'(Q)=-3/2$. We can therefore use the simple-branch formula for $(u,v^\circ)$.

For the shear from $x$ to $u$ set $x_s=x-sp$, $w=x'$, $P=p'$ and $w_s=x_s'=w-sP$. Here $w$ denotes the derivative of the original logarithmic projection. Define the Schwarzian by $\{x_s,t\}=w_s''/w_s-3(w_s'/w_s)^2/2$. Subtracting $K_{x_s}$ from $K_t$ and taking the diagonal gives the regularized self-contraction $-\{x_s,t\}(\dd t)^2/6$. Equation~\eqref{eq:variation} yields
\[
 \partial_s\Om^s_{1,1}=-\frac1{12}\dd_t\left(\frac{\{x_s,t\}}{w_s^2}\right).
\]
Put $\alpha=P'/P$, $\gamma=P''/P$, $\alpha_0=w'-\alpha w$ and $\gamma_0=w''-\gamma w$. Then $w_s'=\alpha w_s+\alpha_0$ and $w_s''=\gamma w_s+\gamma_0$. Integrate in $s$ from $0$ to $-2$ by setting $r=w_s$, so $\dd r=-P\,\dd s$ with $t$ fixed. A primitive in $t$ of $D_{Q;1,1}$ is $G(u')-G(w)$, where
\[
 G(r)=\frac1{12P}\left(-\frac{\gamma-3\alpha^2/2}r
 -\frac{\gamma_0-3\alpha\alpha_0}{2r^2}+\frac{\alpha_0^2}{2r^3}\right).
\]
The polar part of this difference is $1/(648\zeta^2)+5/(1296\zeta)$. Let $E_Q$ be the single summand for $r=Q$ in the expression for $E$ in~\eqref{eq:ex03}, using $(x,p)=(u,v^\circ)$. Then $c_2=1/2$, $c_3=-17/16$ and $p_{[3]}=-21/32$, so
\[
 \operatorname{PP}_Q E_Q=\frac1{486\zeta^3}+\frac1{324\zeta^2}-\frac1{24\zeta},
 \qquad
 \operatorname{PP}_Q\left(\beta_1\frac{L'}{u'}\right)
 =\frac1{162\zeta^2}+\frac1{162\zeta}.
\]
By~\eqref{eq:fiberpp} we add these terms and subtract the polar part of $G(u')-G(w)$ to get
\[
 \operatorname{PP}_Q B_{1,1}=\frac{1}{486\zeta^3}+\frac{5}{648\zeta^2}-\frac{17}{432\zeta}.
\]

For $(0,3)$ the two ordered products in~\eqref{eq:variation} cancel the factor $1/2$. Integrating $1/w_s^2$ from $s=0$ to $s=-2$ gives
\[
 f=\frac{1/u'-1/w}{P}=-\frac{2}{u'w}.
\]
This is regular at $Q$ because $u'$ has a simple zero and $w$ a simple pole. For distinct arguments $t_1,t_2,t_3$ the derivative in slot $i$ acts on $f(t_i)\prod_{j\ne i}(t_i-t_j)^{-2}$. Equivalently $D_{Q;0,3}/\prod_{i=1}^3\dd t_i$ equals
\[
 \sum_{i=1}^3\Res_{\xi=t_i}
 \frac{f(\xi)\dd\xi}{\prod_{j=1}^3(\xi-t_j)^2}.
\]
For all three slots near $Q$ the sum is an integral over a fixed small circle divided by $2\pi\mathrm i$, hence jointly regular. If only one slot approaches $Q$, its residue is regular by isolation in a smaller circle and the others are regular term by term. Thus the only polar contribution to $\Om_{0,3}$ at $Q$ comes from the simple-branch formula for $(u,v^\circ)$, namely
\[
 -\frac{1}{u''(Q)(v^\circ)'(Q)}
 \prod_{i=1}^3\frac{\dd t_i}{(t_i-Q)^2}.
\]
By symmetry the remainder has no pole at $Q$ in any slot, and it has no diagonal poles. Integrating from zero and dividing by $3!$ gives the principal part of $-I_1(Q,t)^3/(6u''(Q)(v^\circ)'(Q))$. Since $I_1(Q,t)=-3-\zeta^{-1}$ we obtain
\[
 \operatorname{PP}_Q B_{0,3}=\frac{2}{243\zeta^3}+\frac{2}{27\zeta^2}+\frac{2}{9\zeta}.
\]
Both principal parts agree with the direct substitution $b=27/4$ in the rational expressions above.

\subsection{Discriminant residues and ordered transpositions}\label{sec:annres}

We compare two calculations of the diagonal primitives of complexity one
for $C=f\boldsymbol1\boldsymbol1^{\mathsf T}+2I_2$ at $f=2$. Take
\[
 C=\begin{pmatrix}4&2\\2&4\end{pmatrix},\qquad
 y_1=y_2=\tfrac12 .
\]

\paragraph{Two residues from the annulus.}
Use the test curve of Section~\ref{sec:discriminant} with
$A_1=A_2=\tau/2$, $B_1=2-\tau$, $B_2=3-2\tau$.
Keeping the two components equal throughout would leave a common
transverse factor in $\delta$ and $\beta$. The chosen curve gives
\[
 \delta=-\frac{(\tau+2)(5\tau-12)}4,\qquad
 \beta=\frac{\tau(5-2\tau)}2 .
\]
Set $y_i=A_i/B_i$ on the test curve and let $Y,Z$ be the diagonal matrices in~\eqref{eq:nahm}. Put
\[
 C_s=C+s\boldsymbol1\boldsymbol1^{\mathsf T},\quad
 W=YZ^{-1},\qquad M=I_2+C_s W,\qquad \Lambda=ZY^{-1}+C_s .
\]
In one slot multiply both vertex variables by $e^u$. Write $v,\dot v$ for the first two derivatives of the column $p$ at $u=0$. Since $\dd\log X^s=-\Lambda\,\dd p$ and $\partial_{p_i}(z_i/y_i)=z_i/y_i^2$, differentiating twice gives
\[
 v=-\Lambda^{-1}\boldsymbol1,\qquad
 \dot v=-\Lambda^{-1} ZY^{-2}(v_i^2)_i .
\]
For a column $\nu$ put
$\mathsf D_\nu=\operatorname{diag}(\nu_i)$,
$B_\nu=\operatorname{diag}((C_s \nu)_i)$
and $A_\nu=B_\nu-\mathsf D_\nu C_s$. Define
\[
\begin{aligned}
 M_1(\nu)&=\tfrac12(B_\nu C_s-C_s A_\nu)W-\tfrac12 C_s W \mathsf D_\nu,\\
 M_2(\nu)&=\tfrac13(B_\nu^2 C_s-2B_\nu C_s A_\nu+C_s A_\nu^2)W\\
 &\qquad-\tfrac12(B_\nu C_s-C_s A_\nu)W \mathsf D_\nu+\tfrac16 C_s W \mathsf D_\nu^2 .
\end{aligned}
\]
Take $\nu=p^a-p^b$ for moving slot $a$ and fixed slot $b$. Then $y_i^a-y_i^b=-z_i^b(e^{\nu_i}-1)$. Factoring $e^{-B_\nu}$ out of~\eqref{eq:matrixJ} in the annulus formula~\eqref{eq:annmatrix} gives a negative log determinant of the matrix
\[
 I_2+\left(\int_0^1 e^{v'B_\nu} C_s e^{-v'A_\nu}\,\dd v'\right)
 W\,\frac{\mathsf D_\nu}{e^{\mathsf D_\nu}-I_2}.
\]
Here $W$ is evaluated in the fixed slot. The notation $O(\nu^3)$ below denotes terms of total degree at least three in the entries of $\nu$. The additive term outside the determinant is $-\sum_{i=1}^2(C_s)_{ii}p^b_i$. Expand the last matrix factor as $I_2-\mathsf D_\nu/2+\mathsf D_\nu^2/12+O(\nu^3)$. The entire matrix is $M+M_1(\nu)+M_2(\nu)/2+O(\nu^3)$. Substituting $\nu=uv+u^2\dot v/2+O(u^3)$ gives the first and second derivatives $M_1(v)$ and $M_1(\dot v)+M_2(v)$.

For matrices $E,G$ put
$\mathcal D(E,G)=\operatorname{tr}((M^{-1}E)^2-M^{-1}G)$.
As in~\eqref{eq:annsource} put $F=F^s_{0,2}$ and let $D_i$ act on the
common multiplier in slot $i$ by its Euler derivative.
Write $d_1,d_{11},d_{12}$ for the diagonal evaluations of
$D_1F,D_1^2F,D_1D_2F$, respectively. Then
\[
\begin{aligned}
 d_1&=-\operatorname{tr}(M^{-1}M_1(v)),\\
 d_{11}&=\mathcal D(M_1(v),M_1(\dot v)+M_2(v)),\\
 2(d_{11}+d_{12})&=\mathcal D\big(-C_s Z^{-1}\mathsf D_v,\,
                       C_s Z^{-1}(\mathsf D_v^2-\mathsf D_{\dot v})\big)
                       -\operatorname{tr}(C_s \mathsf D_{\dot v}).
\end{aligned}
\]
The last line differentiates both slots together twice. Here
$W=Z^{-1}-I_2$ varies, and the last trace differentiates the
additive term.

Use the two sources $R=d_{12}/2$ and $R=(d_{11}-d_1+d_1^2)/2$ of~\eqref{eq:annsource} for types $(1,1)$ and $(0,3)$, respectively. With $u_*=\delta/\beta$ and $d=3$, formula~\eqref{eq:discp} becomes
\[
 \Pi=\left[3u_*R+\tfrac32u_*^2\partial_s R+\tfrac16u_*^3\partial_s^2 R\right]_{s=0}.
\]
At either simple root $a$ of $\delta$, the contribution to~\eqref{eq:discres} is
\[
 -\frac12\left.\frac{\dd^2}{\dd\tau^2}
 \left(\frac{(\tau-a)^3\Pi(\tau)}{\tau(1-\tau)}\right)\right|_{\tau=a},
\]
since \eqref{eq:discprincipal} bounds the pole order there by three.
Substitution gives
\[
\begin{array}{c@{\qquad}rrr}
 \toprule
 & a=-2 & a=12/5 & \text{sum}\\
 \midrule
 B^C_{1,1} & 217627/3865224 & 141484381/1325771832 & 671/4116\\
 B^C_{0,3} & -72142/483153 & -7964232/55240493 & -302/1029\\
 \bottomrule
\end{array}
\]

\paragraph{A finite calculation from words.}
Allow $y_1=y_2=t$, so $X_1=X_2=X=t/(1-t)^6$.
Write $E=(1+5t)^3(1+t)^2$. We obtain
\begin{equation}\label{eq:twocolor}
\begin{aligned}
 B^C_{1,1}(t,t)&=\frac{t+114t^2+604t^3+1110t^4+475t^5}{12E},\\
 B^C_{0,3}(t,t)&=-\frac{84t^3+210t^4+150t^5}{E}.
\end{aligned}
\end{equation}
Their leading coefficients at the double pole $-1$ are $-3/16$ and
$-3/8$, respectively. Their sum is $-9/16$. By~\eqref{eq:allwave} the corresponding arguments of $P_C$ are $\xi_1=\xi_2=q^{-3/2}X$.

Fix $k\ge1$. For each coloring $c:[k]\to\{1,2\}$ let $\sigma$ run over permutations of $[k]$ with monochromatic cycles. Denote the number of cycles by $l(\sigma)$ and index the cycles by $\gamma$. For $j\in\{1,3\}$ and $r\ge0$ let $m_j(\sigma,c,r)$ be the sum of
$\prod_{\nu=1}^r C_{c(a_\nu)c(b_\nu)}$ over ordered lists of $r$
transpositions $\tau_\nu=(a_\nu\,b_\nu)$ with $a_\nu<b_\nu$, such
that $\tau_r\cdots\tau_1\sigma$ has $j$ cycles and
$\langle\sigma,\tau_1,\ldots,\tau_r\rangle$ is transitive. An empty
list has weight one. With $N$ counting final cycles put $c_{j,k}=[\h N^j X^k]\log\mathcal Z_C$ under $P_w=NX^{|w|}$. These are the coefficients of $X^k$ in $B^C_{1,1}$ and $B^C_{0,3}$ for $j=1,3$, respectively, by~\eqref{eq:matrixpolar}. We claim
\begin{equation}\label{eq:smallwalk}
 c_{j,k}=\frac1{k!}\sum_{c,\sigma}
 \frac{(-1)^{l(\sigma)}}{\prod_{\gamma}|\gamma|}
 \left(
 \frac{m_j(\sigma,c,l(\sigma)+1)}{(l(\sigma)+1)!}
 -\frac{\sum_\gamma|\gamma|^2}{24}\,
 \frac{m_j(\sigma,c,l(\sigma)-1)}{(l(\sigma)-1)!}
 \right).
\end{equation}
Indeed, in the labeled expansion each cycle of length $a$ has weight $\mathfrak b_a(\h)=-1/(a\h)+a\h/24+O(\h^3)$. The logarithm selects transitive lists. Such a list requires at least $l(\sigma)-1$ joins to connect the initial cycles. Using all leading terms at order $\h$ requires $l(\sigma)+1$ transpositions. Replacing one leading term by the next multiplies the weight by $-a^2\h^2/24$ and reduces the required length to $l(\sigma)-1$. No further replacements are possible. Dividing by $k!$ for the labels and by the length factorial from the exponential gives~\eqref{eq:smallwalk}.

To evaluate $m_j$, start with weight one at $(\sigma,\mathcal B)$,
where $\mathcal B$ partitions the labels into cycles of $\sigma$.
From each state $(\pi,\mathcal B)$ of weight $w$ and for each $1\le a<b\le k$, add $w C_{c(a)c(b)}$ to the next weight of $((a\,b)\pi,\mathcal B')$, where $\mathcal B'$ merges the blocks of $a,b$ if distinct. This maintains the orbit partition of the group generated so far. After $r$ steps sum over states with one block and $j$ permutation cycles.
The initial pairs $(c,\sigma)$ with prescribed counts $m_{i,a}$ of
cycles of color $i$ and length $a$ have multiplicity
$k!/\prod_{i,a}(a^{m_{i,a}}m_{i,a}!)$, with $i=1,2$ and $1\leq a\leq k$.
At later steps record the multiset of blocks, each carrying a multiset
of cyclic words. Equal records differ only by a simultaneous relabeling,
which preserves all outgoing weights. This gives
\[
\begin{array}{c@{\quad}rrrrrr}
 \toprule
 k&1&2&3&4&5&6\\
 \midrule
 12c_{1,k}&1&91&-2264&43703&-772737&13080616\\
 c_{3,k}&0&0&-84&2730&-63108&1268436\\
 \bottomrule
\end{array}
\]
Substitute $X=t/(1-t)^6$, using
$[t^r]X^k=\binom{5k+r-1}{r-k}$ for $r\geq k\geq1$.
Multiplication by $\Delta_C(t,t)^3=(1+5t)^3(1+t)^3$ gives, through
degree six, the two numerators in \eqref{eq:twocolor} multiplied by
$1+t$, with the additional divisor $12$ in the first row. By
Proposition~\ref{prop:jets} these polynomials have degree at most
six. The six positive-degree coefficients and the zero constant term
determine the entire rational functions. At $t=1/2$ they give
$671/4116$ and $-302/1029$, respectively, in agreement with the residues.

\clearpage
\section*{Index of notation}
\addcontentsline{toc}{section}{Index of notation}
\begingroup
\small
\renewcommand{\arraystretch}{1.36}
\noindent
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}llr@{}}
\toprule
Symbol & Meaning & Location\\
\midrule
$C,\boldsymbol d,P_C$ & Adjacency matrix, dimension vector and motivic DT series & \eqref{eq:dtall}\\
$\wt,\xx,M,N$ & Weights, DT variable, number of active vertices and $Mf$ & \eqref{eq:dt}\\
$R,Q,X,Z$ & Uniform curve and critical polynomial & \eqref{eq:curve}\\
$x,p$ & Local logarithms of $X,Z$ & \eqref{eq:du}\\
$\cA,r_b,L,\eta$ & Sites, local degrees, projection and recursion form & \eqref{eq:data}\\
$B,K_t$ & Standard bidifferential in a sphere coordinate & \eqref{eq:stdkernel}\\
$\cW_g,\mathcal K_b$ & Partition sum and primitive of the kernel & \eqref{eq:partition}\\
$\Om_{g,n},\widetilde\Om_{g,n}$ & Recursive forms and forms regularized for integration & \eqref{eq:unst}\\
$A,H_{g,n},\Psi_{\wt}$ & Integration from zero, diagonal primitives and wave & \eqref{eq:wave}\\
$E,K_{g,n},\Phi_{\wt}$ & Endpoint difference, normalized primitives and wave & \eqref{eq:inf}\\
$\bar S_3^{(m,f)}$ & Second stable coefficient for the wave from infinity & \eqref{eq:s3}\\
$b_{g,n},A_{g,n}$ & Denominator exponent and polynomial numerator & \eqref{eq:bound}\\
$\cS,\mathcal D_p,\mathcal I_{g,n}$ & Even series, differential operator and local form & \S\S\ref{sec:uniformstatements}--\ref{sec:rule}\\
$\epsilon_i,\delta_i,\kappa$ & Sign, extra loop and framing & \eqref{eq:sign}\\
$U,V,Q_0,d_\infty$ & Reduced factors, critical polynomial and degree difference & \eqref{eq:reduced}\\
$\shift^c,J$ & Dilation by $q^c$ and ordered multiplication and shift & \eqref{eq:oprat}\\
\midrule
$P_w,\mathfrak b_k,W(C),\mathcal Z_C$ & Word variable, initial coefficient, operator and series & \eqref{eq:words}\\
$F^C_{g,n},F_{g,n}$ & Independent vertex arguments and scalar specialization & \eqref{eq:polarize}\\
$\boldsymbol b,T$ & Scalar specialization $\boldsymbol X=\boldsymbol b T$ & \eqref{eq:polarize}\\
$f_{ij},H_C$ & Annulus coefficients and quartic obstruction & \eqref{eq:quartic}\\
$a_i,s_i,X_i,Z_i$ & Ordered entries, increments and successive coordinates & \eqref{eq:tower}\\
$\mathcal F_i$ & Level set at the $i$th step & \eqref{eq:clean}\\
$\boldsymbol P,\boldsymbol t,\tau$ & Power sums and Schur series & \eqref{eq:tau}\\
$\cand_{g,n}$ & Connected coefficient with the full annulus & \S\ref{sec:poly}\\
\midrule
$y_i,z_i,X_i$ & Vertex coordinates, $z_i=1-y_i$ and Nahm projection & \eqref{eq:nahm}\\
$Y,Z,\Delta_C$ & Diagonal matrices and discriminant & \eqref{eq:nahm}\\
$B^C_{g,n}$ & Diagonal primitive divided by $n!$ & \eqref{eq:nahm}\\
$\mathcal W_{\boldsymbol u},Q_\chi^{(4)}$ & Shifted wave and connected four-valent pairings & \eqref{eq:shiftpole}\\
$J_{ab}$ & Matrix for two independent arguments & \eqref{eq:matrixJ}\\
$\delta_s,\beta$ & Discriminant along a path and its variation & \eqref{eq:discpencil}\\
$\Pi_{g,n}$ & Source expression for polar parts & \eqref{eq:discp}\\
$A_{\boldsymbol k}^0$ & Unnormalized marked derivative at $s=0$ & \S\ref{sec:marks}\\
\bottomrule
\end{tabular*}
\endgroup

\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\medskip
\noindent\begin{minipage}{\textwidth}
\small\raggedright
\textbf{Yexu Xing}\\
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}
\end{document}